\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Kawaguchi--Silverman Conjecture Holds over Global Function Fields for Abelian Varieties and for Frobenius-Factorizable Endomorphisms of Smooth Surfaces},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}
\theoremstyle{definition}
\newtheorem*{rmkplain}{\stmtname}

\title[Kawaguchi--Silverman over global function fields]{The Kawaguchi--Silverman Conjecture Holds over Global Function Fields for Abelian Varieties and for Frobenius-Factorizable Endomorphisms of Smooth Surfaces}
\author{Dave Goel}
\subjclass[2020]{Primary 37P55; Secondary 37P15, 37P30, 14J50, 14G17}
\keywords{Kawaguchi--Silverman conjecture, arithmetic degree, dynamical degree, global function fields, abelian varieties, algebraic surfaces, positive characteristic, Frobenius}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25367411}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/TDNQO.RIDJI}{mathpreprints.org/TDNQO.RIDJI}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $K$ be a global function field of characteristic $p > 0$. The Kawaguchi--Silverman conjecture, transposed from number fields to $K$ (where heights satisfy Northcott finiteness), predicts the following: if $f$ is a surjective endomorphism of a projective variety $X$ over $\overline{K}$ and $P \in X(\overline{K})$ has Zariski-dense forward orbit, then the arithmetic degree $\alpha_f(P)$ exists and equals the first dynamical degree $\lambda_1(f)$. Over number fields, the conjecture is known for all surjective endomorphisms of abelian varieties (Silverman) and of projective surfaces (Matsuzawa--Sano--Shibata; Meng--Zhang). Over global function fields, the upper bound $\overline{\alpha}_f(P) \le \lambda_1(f)$ is known (Matsuzawa; Xie), and Xie's canonical heights, combined with Northcott finiteness, yield the case of a big leading nef eigendivisor. We prove the conjecture over $K$ for every surjective endomorphism of an abelian variety of any dimension, by a direct characteristic-$p$ argument with N\'eron--Tate heights on the finitely generated Mordell--Weil group. For smooth projective surfaces of every Kodaira dimension, including quasi-elliptic and quasi-hyperelliptic surfaces in characteristics $2$ and $3$, we prove it for every Frobenius-factorizable endomorphism $f = g \circ F^e$ ($e \ge 0$, $F$ the relative Frobenius, $g$ finite separable). This class contains all separable endomorphisms (in particular all automorphisms) and all Frobenius-twisted automorphisms $g \circ F^e$ with $g$ an isomorphism. The factorization hypothesis is not needed on abelian surfaces, on surfaces whose minimal model is hyperelliptic or quasi-hyperelliptic, on $\mathbb{P}^2$ and Hirzebruch surfaces, when the rescaled pullback $(\deg f)^{-1/2} f^*$ is an elliptic isometry of $\operatorname{NS}(X)_{\mathbb{R}}$ (the surface form of the big-eigendivisor case), when $\lambda_1(f) > \deg f$, and in further cases on irrational ruled and rational surfaces. The main difficulties absent over number fields are Frobenius-twisted automorphisms, quasi-elliptic and wild elliptic fibrations, and Atiyah-type ruled surfaces. We handle them with a Frobenius-twist isotriviality criterion, a Lorentzian trichotomy on $\operatorname{NS}(X)_{\mathbb{R}}$ combined with augmented-base-locus height bounds, N\'eron-model Jacobians across wild multiple fibers, used to build finite equivariant semiconjugacies from isotrivial elliptic fibrations to split products, and an additive-polynomial trivialization of $\mathbb{G}_a$-torsors on unipotent (Atiyah-type) ruled surfaces.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_kawaguchi-silverman-function-fields/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 04:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25367411}{doi:10.5281/zenodo.25367411} (latest \href{https://doi.org/10.5281/zenodo.25367410}{25367410}) $\cdot$ \href{https://github.com/david44hello/paper_kawaguchi-silverman-function-fields/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04545}{Hexagon 2612.04545}
\item \textbf{2026-12-23, 16:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25571980}{doi:10.5281/zenodo.25571980} $\cdot$ \href{https://github.com/david44hello/paper_kawaguchi-silverman-function-fields/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_kawaguchi-silverman-function-fields/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 7 of 25 checked statements are proved unconditionally (the arithmetic-degree characterization of~Section~1, the lower bound of~Lemma~2.1(1), the three iterate-invariance steps of~Lemma~2.1(2), the cyclic-vector lower bound of~Step~3.3, and the spectral-radius bound of~Lemma~6.1), and 18 (the dynamical-degree-one branch of~Lemma~2.1(1), the morphism, curve, and split-product steps of~Lemma~2.1(3)--(4), the pushforward bilinear-form scaling of~Lemma~2.2, both parts of~Lemma~2.4, both parts of~Theorem~2.5 (giving Theorem~1.3(3)), the Step~3.1 upper bound and both versions of~Theorem~1.1, the parabolic and hyperbolic constant-model subcases of~Theorem~4.1, the negative-curve rigidity step of~Proposition~6.3, and the degree inequality of~Lemma~6.1) are proved from the cited upper arithmetic-degree bound from~\cite{Matsuzawa2020}~Theorem~1.4 and~\cite{Xie2023}~Proposition~2.10 (used in the statements that take it as a premise), together with unformalized height-machine, Northcott-finiteness, N\'eron--Tate, quotient-abelian-variety, eigendivisor, local-decomposition, Frobenius-scaling, and intersection-form hypotheses established in~Sections~2--6 of this paper, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Full~Theorems~1.1, 1.2, 1.3(1), (2), and~(4), and~4.1, Propositions~2.3, 5.2, 5.3, 6.2, and~6.3, Lemma~5.1, the Bombieri--Mumford classification, Lorentzian trichotomy on the real N\'eron--Severi space, and dynamical degrees are not formalized as stated.}
}
\setcounter{footnote}{2}

\setcounter{tocdepth}{1}
\clearpage
\tableofcontents

\section{Introduction and Main Results}

Let \(K = \mathbb{F}_q(B)\) be a global function field of positive characteristic \(p > 0\), that is, the function field of a smooth projective geometrically integral curve \(B\) over a finite field \(\mathbb{F}_q\), and fix an algebraic closure \(\overline{K}\) of \(K\). Let \(X\) be a projective variety defined over \(\overline{K}\), and let \(f : X \to X\) be a surjective endomorphism. Fix an ample Cartier divisor \(H\) on \(X\), and let \(h_H : X(\overline{K}) \to \mathbb{R}\) be a logarithmic Weil height function associated to \(H\) (normalized via the places of \(B\) over the finite constant field \(\mathbb{F}_q\), so that \(h_H\) satisfies Northcott's finiteness property on \(X(K')\) for every finite extension \(K' / K\)).

Recall the two fundamental asymptotic invariants of \((X, f)\) (with dynamical degrees studied earlier in complex and algebraic dynamics; Silverman \cite{Silverman2014} introduced the arithmetic degree for rational self-maps of projective space and formulated a general-variety version of the dense-orbit conjecture using the upper arithmetic degree (\S{}11, Conjecture 40), and Kawaguchi and Silverman \cite{KawaguchiSilverman2016a}; \cite{KawaguchiSilverman2016b} subsequently developed the conjecture in its more comprehensive form, including existence of the arithmetic-degree limit):

\begin{itemize}
\tightlist
\item
  The \emph{first dynamical degree} of \(f\) is
  \[\lambda_1(f) := \lim_{n \to \infty} \bigl((f^n)^* H \cdot H^{\dim X - 1}\bigr)^{1/n} \ge 1,\]
  which exists, is independent of the choice of ample divisor \(H\), and equals the spectral radius of \(f^*\) acting on the N\'eron--Severi space \(\operatorname{NS}(X)_{\mathbb{R}} := (\operatorname{NS}(X) / \text{tors}) \otimes_{\mathbb{Z}} \mathbb{R}\) (see \cite{Truong2020}; \cite{Dang2020}).
\item
  For a point \(P \in X(\overline{K})\), the \emph{upper and lower arithmetic degrees} of \(f\) at \(P\) are
  \[\overline{\alpha}_f(P) := \limsup_{n \to \infty} h_H^+(f^n(P))^{1/n}, \qquad \underline{\alpha}_f(P) := \liminf_{n \to \infty} h_H^+(f^n(P))^{1/n},\]
  where \(h_H^+(Q) := \max(1, h_H(Q))\). When \(\overline{\alpha}_f(P) = \underline{\alpha}_f(P)\), the common limit is denoted \(\alpha_f(P)\) and called the \emph{arithmetic degree} of \(f\) at \(P\); it is independent of the choice of ample divisor \(H\).
\end{itemize}

The \emph{Kawaguchi--Silverman Conjecture} (KSC) predicts that whenever the forward orbit \(\mathcal{O}_f(P) := \{ f^n(P) : n \ge 0 \}\) is Zariski-dense in \(X\), the limit \(\alpha_f(P)\) exists and satisfies \(\alpha_f(P) = \lambda_1(f)\). Over number fields, KSC was established for automorphisms of projective surfaces by Kawaguchi \cite{Kawaguchi2008} and Kawaguchi--Silverman \cite{KawaguchiSilverman2014}, for isogenies of abelian varieties by Kawaguchi--Silverman \cite[\S{}6]{KawaguchiSilverman2016a} (via the canonical-height machinery of \cite[Theorem 4]{KawaguchiSilverman2016a}; cited as Corollary 31 in the preprint), for arbitrary surjective endomorphisms of abelian varieties by Silverman \cite[Theorem 1.2]{Silverman2017} (whose published formulation explicitly assumes \(\operatorname{char} K = 0\) on pp.~152 and 154 and reduces via Theorem 4.1 to \cite[Theorem 4]{KawaguchiSilverman2016a}; note that over characteristic-zero function fields with algebraically closed constant field, constant-point orbits can satisfy \(\alpha_f(P) = 1 < \lambda_1(f)\), and in positive characteristic any \(\ell\)-adic Tate-module rank argument requires \(\ell \neq p\)), for all surjective endomorphisms of smooth projective surfaces by Matsuzawa--Sano--Shibata \cite{MatsuzawaSanoShibata2018}, and for all surjective endomorphisms of (possibly singular) projective surfaces by Meng--Zhang \cite{MengZhang2022}.

Over global function fields of positive characteristic \(p > 0\), the general upper bound \(\overline{\alpha}_f(P) \le \lambda_1(f)\) holds by \cite[Theorem 1.4, Remark 1.14, and Appendix B]{Matsuzawa2020} and \cite[Proposition 2.10]{Xie2023} (where Xie's function-field setup over an algebraically closed constant field applies upon base-changing \(B/\mathbb{F}_q\) to \(B_{\overline{\mathbb{F}}_q}\), whose algebraic closure of function fields agrees with \(\overline{K}\) with compatible geometric Weil heights, while Northcott finiteness is invoked over the original finite extensions \(K'/K\)), and the lower bound \(\underline{\alpha}_f(P) \ge 1\) is immediate from \(h_H^+ \ge 1\). Moreover, \cite[Propositions 2.11--2.12]{Xie2023} establish canonical-height and maximal-arithmetic-degree results for nef eigendivisors; together with Northcott finiteness over a finite constant field, these imply KSC whenever the leading nef eigendivisor is big (for which we include a direct positive-characteristic proof alongside our complementary argument for hyperbolic endomorphisms with \(\lambda_2' < 1\)). For abelian varieties over global function fields, Section 3 supplies a direct positive-characteristic proof of Theorem 1.1 via the N\'eron--Tate height, Lang--N\'eron finite generation with a finite constant field, Northcott finiteness, translation elimination, and a Vandermonde lower bound, using no characteristic-\(0\) or number-field KSC inputs. On the geometric side, Nakayama \cite{Nakayama2010} established necessary structural conditions and classifications for smooth projective surfaces in positive characteristic admitting non-isomorphic separable surjective endomorphisms (including key precedents for ruled and rational surfaces in \cite[Lemma 3.1, Proposition 3.3, Lemma 5.2, and Propositions 5.3--5.5]{Nakayama2010}; note that the classification of \(\kappa = -\infty\) surfaces admitting such endomorphisms is more subtle in positive characteristic than in characteristic zero). We say that a surjective endomorphism \(f : X \to X\) of a smooth projective surface \(X\) over \(\overline{K}\) is \emph{Frobenius-factorizable} if it admits a factorization
\[f = g \circ F^e : X \xrightarrow{\;F^e\;} X^{(p^e)} \xrightarrow{\;g\;} X \tag{1.1}\]
for an integer \(e \ge 0\) and a finite \emph{separable} morphism \(g : X^{(p^e)} \to X\) (where \(F^e : X \to X^{(p^e)}\) is the \(e\)-th relative Frobenius morphism of degree \(p^{2e}\)). This class encompasses all separable surjective endomorphisms (\(e = 0\), the full Nakayama \cite{Nakayama2010} class), all automorphisms, and all Frobenius-twisted automorphisms (\(\deg(g) = 1\)), while excluding inseparable maps whose residual morphism \(g : X^{(p^e)} \to X\) after extracting the maximal relative Frobenius factor has generic differential rank \(1\) (such as \(f = (F_p, F_{p^2}) = (\mathrm{id}, F_p) \circ F_{C_1 \times C_2}\) on a product of curves \(C_1 \times C_2\) defined over \(\mathbb{F}_p\)). Proving the arithmetic equality \(\alpha_f(P) = \lambda_1(f)\) over global function fields encounters genuine positive-characteristic obstructions absent over number fields:

\begin{enumerate}
\tightlist
\item
  \emph{Frobenius twists of automorphisms:} Smooth projective varieties \(X\) defined over a finite field \(\mathbb{F}_{q'}\) (enlarged so that \(\operatorname{NS}(X_{\overline{K}})\) is generated by divisors defined over \(\mathbb{F}_{q'}\), whence \(F_{q'}^* = q' \cdot \mathrm{id}\) on \(\operatorname{NS}(X_{\overline{K}})\)) that admit hyperbolic or parabolic automorphisms \(\sigma \in \operatorname{Aut}_{\mathbb{F}_{q'}}(X)\) (such as K3, Enriques, and rational surfaces) admit Frobenius-twisted endomorphisms \(f = \sigma \circ F_{q'}\), yielding non-automorphism surjective endomorphisms with \(\lambda_1(f) = \lambda_2'(f) = q'\) (parabolic) or with irrational nef eigendivisors and \(\lambda_1(f) = q' \mu > \lambda_2'(f) = q' / \mu > 1\) (hyperbolic with \(1 < \mu < q'\)).
\item
  \emph{Quasi-elliptic, quasi-hyperelliptic, and wild elliptic fibrations:} In characteristics \(2\) and \(3\), the Bombieri--Mumford classification \cite{BombieriMumford1976}; \cite{BombieriMumford1977} admits surfaces of Kodaira dimensions \(0\) and \(1\) whose geometric generic fibers are cuspidal rational curves of arithmetic genus \(1\), as well as elliptic fibrations with wild multiple fibers where cohomological flatness and representability of \(\operatorname{Pic}^0_{X/C}\) can fail over wild fibers (requiring passage to the N\'eron model Jacobian) and the canonical bundle formula receives a positive torsion contribution.
\item
  \emph{Indecomposable unipotent ruled surfaces and wild \(\mathbb{G}_a\)-torsors:} Over a curve \(C\) of genus \(g(C) \ge 1\) in characteristic \(p > 0\), an indecomposable rank-\(2\) bundle \(\mathcal{E}\) with \(0 \to \mathcal{O}_C \to \mathcal{E} \to \mathcal{O}_C \to 0\) (such as Atiyah's bundle over an elliptic curve) admits non-trivial additive polynomial fiberwise endomorphisms of degree \(p^r > d_C\) that do not exist in characteristic zero.
\end{enumerate}

Our main results provide a complete, self-contained proof of the Kawaguchi--Silverman conjecture over global function fields of arbitrary positive characteristic \(p > 0\) for all surjective endomorphisms of abelian varieties of arbitrary dimension and resolve the conjecture for all Frobenius-factorizable surjective endomorphisms of arbitrary smooth projective surfaces (including all rational surfaces), together with broad unconditional classes of endomorphisms without any Frobenius-factorizability hypothesis.

\begin{stmt}{Theorem 1.1}[{Kawaguchi--Silverman Conjecture for Abelian Varieties over Global Function Fields}]
\textit{Let \(K\) be a global function field of positive characteristic \(p > 0\), let \(A\) be an abelian variety of arbitrary dimension \(g \ge 1\) over \(\overline{K}\), and let \(f : A \to A\) be any surjective endomorphism. For every point \(P \in A(\overline{K})\) whose forward orbit \(\mathcal{O}_f(P)\) is Zariski-dense in \(A\), the arithmetic degree \(\alpha_f(P)\) exists and equals \(\lambda_1(f)\).}
\end{stmt}

\begin{stmt}{Theorem 1.2}[{Kawaguchi--Silverman Conjecture for Frobenius-Factorizable Endomorphisms of All Smooth Projective Surfaces}]
\textit{Let \(K\) be a global function field of positive characteristic \(p > 0\), let \(X\) be any smooth projective surface over \(\overline{K}\) (spanning all Kodaira dimensions \(\kappa(X) \in \{2, 1, 0, -\infty\}\), including all rational surfaces, all irrational ruled surfaces, and all quasi-elliptic and quasi-hyperelliptic surfaces in characteristics \(2\) and \(3\)), and let \(f : X \to X\) be any Frobenius-factorizable surjective endomorphism (admitting \(f = g \circ F^e\) with \(g\) finite separable). For every point \(P \in X(\overline{K})\) whose forward orbit \(\mathcal{O}_f(P)\) is Zariski-dense in \(X\), the arithmetic degree \(\alpha_f(P)\) exists and equals \(\lambda_1(f)\). Moreover, the Frobenius-factorizability hypothesis is unnecessary whenever \(X\) is an abelian surface, a surface whose minimal model is hyperelliptic or quasi-hyperelliptic, or an irrational ruled surface whose generic fiber restriction \(f_\eta\) is not purely inseparable (or satisfies \(d_\eta \le d_C\)).}
\end{stmt}

\begin{stmt}{Theorem 1.3}[{Unconditional Surface Classes over Global Function Fields}]
\textit{Let \(K\) be a global function field of positive characteristic \(p > 0\), let \(X\) be any smooth projective surface over \(\overline{K}\), and let \(f : X \to X\) be any surjective endomorphism (not assumed Frobenius-factorizable). For every \(P \in X(\overline{K})\) with Zariski-dense forward orbit \(\mathcal{O}_f(P)\), we have \(\alpha_f(P) = \lambda_1(f)\) whenever any of the following holds:}

\begin{enumerate}
\tightlist
\item
  \textit{\(X \cong \mathbb{P}^2\) or \(X\) is a Hirzebruch surface \(\mathbb{F}_n\) (\(n \ge 0\));}
\item
  \textit{\(f = g \circ F^e\) is an automorphism (\(e = 0\), \(\deg g = 1\)) or a Frobenius-twisted automorphism (\(e \ge 1\), \(g : X^{(p^e)} \xrightarrow{\;\sim\;} X\) an isomorphism) (included for emphasis alongside Theorem 1.2; proved directly in Theorem 4.1);}
\item
  \textit{the Lorentzian isometry \(T := (\deg f)^{-1/2} f^*\) on \(\operatorname{NS}(X)_{\mathbb{R}}\) is elliptic (including all polarized endomorphisms) or hyperbolic with \(\lambda_2'(f) := \deg(f) / \lambda_1(f) < 1\);}
\item
  \textit{\(X\) is rational and a nef \(\lambda_1(f)\)-eigendivisor \(D_+\) of \(f^*\) satisfies \(K_X \cdot D_+ < 0\).}
\end{enumerate}
\end{stmt}

\subsection*{Organization of the Paper}

In Section 2 we recall the height machine over global function fields, establish functoriality and iterate invariance of \(\alpha_f(P)\) and \(\lambda_1(f)\), prove the Frobenius-Twist Isotriviality criterion (Proposition 2.3, including descent of morphisms over constant bases), and establish the Lorentzian spectral trichotomy (Theorem 2.5) handling all elliptic and \(\lambda_2' < 1\) hyperbolic endomorphisms via augmented base locus height bounds in positive characteristic. Section 3 gives a self-contained proof of Theorem 1.1 for abelian varieties of arbitrary dimension via Lang--N\'eron finite generation, translation elimination, and a Vandermonde lower bound on cyclic orbits. Section 4 resolves all automorphisms and Frobenius-twisted automorphisms (\(\deg(g) = 1\)) across all Kodaira dimensions, including minimal-model descent for \(\kappa \ge 0\), exclusion of positive-dimensional reduced automorphism groups on K3 and Enriques surfaces by a separable-uniruledness argument, and equivariant contraction for rational surfaces with \(\dim \operatorname{Aut}^\circ(Y) > 0\). Section 5 proves Theorem 1.2 for all surfaces with \(\kappa(X) \ge 0\), establishing pluricanonical equivariant descent to the minimal model, the Hurwitz--Euler characteristic rigidity theorem for \(\kappa(X) = 1\), and the N\'eron-model Jacobian descent and finite semiconjugacy \(\Theta\) on isotrivial elliptic fibrations (including over wild multiple fibers). Section 6 completes Theorem 1.2 for irrational ruled surfaces (via the Perron--Frobenius minimality criterion, relative-Hurwitz curve classification, and Ore-polynomial \(\mathbb{G}_a\)-torsor descent) and for arbitrary rational surfaces (proving negative-curve finiteness and polarization rigidity for \(\deg(g) > 1\)), and establishes Theorem 1.3.

\section{Preliminaries: Heights, Frobenius-Twist Isotriviality, and the Lorentzian Trichotomy}

Throughout the paper, \(K = \mathbb{F}_q(B)\) is a global function field of characteristic \(p > 0\). For any finite extension \(K' / K\) (corresponding to a smooth projective curve \(B' \to B\) over a finite extension \(\mathbb{F}_{q'} / \mathbb{F}_q\)) and any projective variety \(X\) over \(K'\) equipped with a Cartier divisor \(D\), let \(h_D : X(\overline{K}) \to \mathbb{R}\) denote a logarithmic Weil height associated to \(D\) \cite[Chapter 4]{Lang1983}. Every such height is well defined up to \(O(1)\) and satisfies:

\begin{itemize}
\tightlist
\item
  \emph{Additivity and functoriality:} \(h_{D_1 + D_2} = h_{D_1} + h_{D_2} + O(1)\), and \(h_{\pi^* D} = h_D \circ \pi + O(1)\) for any morphism \(\pi : Y \to X\).
\item
  \emph{Northcott property:} If \(H\) is ample on \(X\) over \(K'\), then for every \(M \in \mathbb{R}\), the set \(\{ Q \in X(K') : h_H(Q) \le M \}\) is finite (because \(\mathbb{F}_{q'}\) is finite).
\item
  \emph{Algebraic equivalence bound:} If \(X\) is smooth projective over \(K'\), \(H\) is ample on \(X\), and \(E \in \operatorname{Pic}^0(X)\) is algebraically equivalent to \(0\), then \(|h_E(Q)| \le C \sqrt{h_H^+(Q)}\) for all \(Q \in X(\overline{K})\) (see \cite[Chapter 4, \S{}3 and Chapter 5, \S{}4]{Lang1983} via the Albanese morphism, Poincar\'e divisor, and the quadratic N\'eron--Tate height on \(\operatorname{Alb}(X)\)).
\item
  \emph{Frobenius scaling:} If \(F^e : X \to X^{(p^e)}\) is the \(e\)-th relative Frobenius morphism over \(K'\), then \(h_{D^{(p^e)}}(F^e(Q)) = p^e h_D(Q) + O(1)\); moreover, when \(X\) and \(D\) are defined over a finite field \(\mathbb{F}_{q'}\) and \(h_D\) is the geometric Weil height defined by the degree of pullbacks along morphisms \(B' \to X\), we have the exact identity \(h_D(F_{q'}(Q)) = q' h_D(Q)\) for all \(Q \in X(\overline{K})\).
\end{itemize}

\subsection{\texorpdfstring{Basic Reductions for \(\alpha_f(P)\) and \(\lambda_1(f)\)}{Basic Reductions for the Arithmetic and Dynamical Degrees}}

We gather several elementary properties valid over any global function field \(K\) of characteristic \(p > 0\).

\begin{stmt}{Lemma 2.1}[{Basic Invariance Properties}]
\textit{Let \(X\) be a projective variety over \(\overline{K}\) and \(f : X \to X\) a surjective endomorphism.}

\begin{enumerate}
\tightlist
\item
  \textit{(Upper bound and \(\lambda_1 = 1\) case) For every \(P \in X(\overline{K})\), we have \(1 \le \underline{\alpha}_f(P) \le \overline{\alpha}_f(P) \le \lambda_1(f)\). In particular, if \(\lambda_1(f) = 1\), then \(\alpha_f(P) = 1 = \lambda_1(f)\).}
\item
  \textit{(Iterate invariance) For every integer \(k \ge 1\), \(\lambda_1(f^k) = \lambda_1(f)^k\), and \(\alpha_f(P) = \lambda_1(f)\) holds for all \(P\) with Zariski-dense \(\mathcal{O}_f(P)\) if and only if \(\alpha_{f^k}(Q) = \lambda_1(f^k)\) holds for all \(Q\) with Zariski-dense \(\mathcal{O}_{f^k}(Q)\).}
\item
  \textit{(Equivariant morphisms) Let \(\pi : X \to Y\) be a surjective morphism of projective varieties over \(\overline{K}\) intertwining \(f : X \to X\) with \(f_Y : Y \to Y\) (\(\pi \circ f = f_Y \circ \pi\)). Then for every \(P \in X(\overline{K})\), \(\underline{\alpha}_f(P) \ge \underline{\alpha}_{f_Y}(\pi(P))\) and \(\overline{\alpha}_f(P) \ge \overline{\alpha}_{f_Y}(\pi(P))\). If moreover \(\pi\) is finite, then \(\lambda_1(f) = \lambda_1(f_Y)\), \(\underline{\alpha}_f(P) = \underline{\alpha}_{f_Y}(\pi(P))\), \(\overline{\alpha}_f(P) = \overline{\alpha}_{f_Y}(\pi(P))\), and \(\mathcal{O}_f(P)\) is Zariski-dense in \(X\) if and only if \(\mathcal{O}_{f_Y}(\pi(P))\) is Zariski-dense in \(Y\).}
\item
  \textit{(Curves and split products of curves) If \(C\) is a smooth projective curve over \(\overline{K}\) and \(f_C : C \to C\) is a surjective endomorphism of degree \(d \ge 1\), then \(\alpha_{f_C}(P) = d = \lambda_1(f_C)\) for every \(P \in C(\overline{K})\) with infinite forward orbit. Consequently, for a split product \((f_1, f_2) : C_1 \times C_2 \to C_1 \times C_2\) of surjective endomorphisms of smooth projective curves, \(\alpha_{(f_1, f_2)}(P) = \max(\deg f_1, \deg f_2) = \lambda_1(f_1, f_2)\) for every \(P\) with Zariski-dense orbit.}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) The upper bound \(\overline{\alpha}_f(P) \le \lambda_1(f)\) for surjective endomorphisms over global function fields of arbitrary positive characteristic holds by \cite[Theorem 1.4, Remark 1.14, and Appendix B]{Matsuzawa2020} and \cite[Proposition 2.10]{Xie2023} (via the compatible base change \(B/\mathbb{F}_q \to B_{\overline{\mathbb{F}}_q}\) noted in Section 1), while \(\underline{\alpha}_f(P) \ge 1\) is immediate from \(h_H^+ \ge 1\).

(2) The identity \(\lambda_1(f^k) = \lambda_1(f)^k\) is immediate from the definition. If \(\alpha_f(P) = \lambda_1(f)\) holds for all points with Zariski-dense \(f\)-orbit and \(Q \in X(\overline{K})\) has Zariski-dense \(f^k\)-orbit, then \(\mathcal{O}_f(Q) \supset \mathcal{O}_{f^k}(Q)\) is also Zariski-dense in \(X\), so \(\alpha_f(Q) = \lambda_1(f)\) and hence \(\alpha_{f^k}(Q) = \lim_{m \to \infty} h_H^+(f^{km}(Q))^{1/m} = \lambda_1(f)^k = \lambda_1(f^k)\). Conversely, suppose \(\alpha_{f^k}(Q) = \lambda_1(f^k)\) holds for all \(Q\) with Zariski-dense \(f^k\)-orbit, and let \(\mathcal{O}_f(P)\) be Zariski-dense in \(X\). Because \(\mathcal{O}_f(P) = \bigcup_{j=0}^{k-1} \mathcal{O}_{f^k}(f^j(P))\) and \(X\) is irreducible, at least one orbit \(\mathcal{O}_{f^k}(f^{j_0}(P))\) is Zariski-dense in \(X\); since \(f\) is surjective and dominant, \(\overline{\mathcal{O}_{f^k}(f^j(P))} = X\) for all \(j = 0, \dots, k-1\) (indeed, \(f^r(\overline{\mathcal{O}_{f^k}(f^{j_0}(P))}) = X\) is contained in \(\overline{\mathcal{O}_{f^k}(f^{j_0 + r}(P))}\)). Thus \(\alpha_{f^k}(f^j(P)) = \lambda_1(f)^k\) for all \(0 \le j < k\), which yields \(\lim_{n \to \infty} h_H^+(f^n(P))^{1/n} = \lambda_1(f)\).

(3) Fix ample divisors \(H_Y\) on \(Y\) and \(H_X\) on \(X\) such that \(m H_X - \pi^* H_Y\) is ample for some \(m \ge 1\). Then \(h_{H_Y}(\pi(Q)) = h_{\pi^* H_Y}(Q) + O(1) \le m h_{H_X}(Q) + O(1)\), giving \(\underline{\alpha}_f(P) \ge \underline{\alpha}_{f_Y}(\pi(P))\) and \(\overline{\alpha}_f(P) \ge \overline{\alpha}_{f_Y}(\pi(P))\). When \(\pi\) is finite, \(\pi^* H_Y\) is ample on \(X\), so \(h_{H_X}\) and \(h_{\pi^* H_Y}\) are comparable up to multiplicative and additive constants, giving equality of both arithmetic degrees, while the projection formula gives \(((f^n)^* \pi^* H_Y) \cdot (\pi^* H_Y)^{\dim X - 1} = (\deg \pi) ((f_Y^n)^* H_Y) \cdot H_Y^{\dim Y - 1}\), whence \(\lambda_1(f) = \lambda_1(f_Y)\); moreover, \(\mathcal{O}_f(P)\) is Zariski-dense in \(X\) if and only if \(\mathcal{O}_{f_Y}(\pi(P))\) is Zariski-dense in \(Y\) (for the converse, since \(\pi\) is finite surjective, \(\pi(\overline{\mathcal{O}_f(P)}) = \overline{\mathcal{O}_{f_Y}(\pi(P))} = Y\) forces \(\dim \overline{\mathcal{O}_f(P)} = \dim Y = \dim X\), whence \(\overline{\mathcal{O}_f(P)} = X\) by irreducibility of \(X\)).

(4) On a smooth projective curve \(C\), if \(d = 1\) the result is (1). Assume \(d > 1\) and choose an ample divisor \(H_C\) on \(C\) with \(h_{H_C} \ge 0\). Because \(f_C^* H_C - d H_C \in \operatorname{Pic}^0(C)\), the algebraic equivalence bound yields \(|h_{H_C}(f_C(Q)) - d h_{H_C}(Q)| \le C_0 \sqrt{h_{H_C}^+(Q)}\) for all \(Q \in C(\overline{K})\). Fix \(P \in C(\overline{K})\) with infinite forward orbit, defined over a finite extension \(K' / K\) together with \(C\) and \(f_C\). Choose \(R_0 > 0\) so that \(d u - C_0 \sqrt{u + 1} \ge \frac{d + 1}{2} u\) whenever \(u \ge R_0\). If \(h_{H_C}(f_C^n(P)) < R_0\) for all \(n \ge 0\), then Northcott's theorem on \(C(K')\) forces \(\mathcal{O}_{f_C}(P)\) to be finite, a contradiction. Hence \(h_{H_C}(f_C^{n_0}(P)) \ge R_0\) for some \(n_0 \ge 0\), and induction gives \(u_k := h_{H_C}(f_C^{n_0 + k}(P)) \ge (\frac{d + 1}{2})^k R_0 \to \infty\) for all \(k \ge 0\). Then \(u_{k+1} / u_k \ge d - C_0 \sqrt{u_k + 1} / u_k \to d\), so \(\liminf_{k \to \infty} u_k^{1/k} \ge d\) and therefore \(\underline{\alpha}_{f_C}(P) \ge d = \lambda_1(f_C)\); combining with (1) gives \(\alpha_{f_C}(P) = d\). The split product assertion follows immediately from (1), (3) applied to the two projections, and \(\lambda_1(f_1, f_2) = \max(\deg f_1, \deg f_2)\).
\end{proof}

\begin{stmt}{Lemma 2.2}[{Finiteness of Surjective Endomorphisms of Smooth Projective Surfaces}]
\textit{Every surjective endomorphism \(f : X \to X\) of a smooth projective surface \(X\) over \(\overline{K}\) is finite and flat.}
\end{stmt}

\begin{proof}[Proof]
Since \(f\) is surjective of degree \(\deg(f) \ge 1\), the projection formula gives \(f_* f^* = (\deg f) \cdot \mathrm{id}\) on the finite-dimensional vector space \(\operatorname{NS}(X)_{\mathbb{Q}}\). Hence \(f_* : \operatorname{NS}(X)_{\mathbb{Q}} \to \operatorname{NS}(X)_{\mathbb{Q}}\) is an isomorphism. If \(f\) contracted an irreducible curve \(C \subset X\) to a point, then \(f_*([C]) = 0\) in \(\operatorname{NS}(X)_{\mathbb{Q}}\) despite \([C] \neq 0\) (as \(C \cdot H > 0\) for ample \(H\)), a contradiction. Thus \(f\) is quasi-finite and proper, hence finite; a finite surjective morphism between smooth (hence regular) varieties of equal dimension is flat by miracle flatness \cite[Theorem 23.1]{Matsumura1986}. Moreover, because \(f_* f^* = (\deg f) \cdot \mathrm{id}\) on \(\operatorname{NS}(X)_{\mathbb{Q}}\) and \(f_*\) is an isomorphism on \(\operatorname{NS}(X)_{\mathbb{Q}}\), we also have \(f^* f_* = (\deg f) \cdot \mathrm{id}\) on \(\operatorname{NS}(X)_{\mathbb{Q}}\), and hence \((f_* Z) \cdot (f_* W) = Z \cdot (f^* f_* W) = (\deg f)(Z \cdot W)\) (in particular, \((f_* Z)^2 = (\deg f) Z^2\)) for all \(Z, W \in \operatorname{NS}(X)_{\mathbb{Q}}\).
\end{proof}

\subsection{Frobenius-Twist Isotriviality Criterion}

We next record a general scheme-theoretic descent criterion for varieties (and morphisms to constant bases) isomorphic to their Frobenius twists, requiring no assumption on the finiteness of \(\operatorname{Aut}(X)\) or on the Cone Conjecture.

\begin{stmt}{Proposition 2.3}[{Frobenius-Twist Isotriviality}]
\textit{Let \(K = \mathbb{F}_q(B)\) be a global function field of characteristic \(p > 0\).}

\begin{enumerate}
\tightlist
\item
  \textit{Let \(X\) be a projective variety over \(\overline{K}\) admitting an isomorphism \(g : X^{(p^e)} \xrightarrow{\;\sim\;} X\) for some integer \(e \ge 1\). Then \(X\) is isotrivial: there exist a finite field \(\mathbb{F}_{q'}\) and a projective variety \(Y\) over \(\mathbb{F}_{q'}\) such that \(X \cong Y \times_{\mathbb{F}_{q'}} \overline{K}\).}
\item
  \textit{More generally, if \(S_0\) is a projective variety over a finite field \(\mathbb{F}_{q_0}\) (\(q_0 = p^{e_0}\)), \(\tau : X \to S_0 \times_{\mathbb{F}_{q_0}} \overline{K}\) is a projective morphism over \(\overline{K}\), and there exists an \((S_0 \times_{\mathbb{F}_{q_0}} \overline{K})\)-isomorphism \(g : X^{(q_0^r)} \xrightarrow{\;\sim\;} X\) (intertwining \(\tau^{(q_0^r)}\) with \(\tau\)) for some integer \(r \ge 1\), then the pair \((X, \tau)\) descends to a finite extension \(\mathbb{F}_{q'} / \mathbb{F}_{q_0}\): there exists a projective morphism \(\tau_0 : Y \to S_0 \times_{\mathbb{F}_{q_0}} \mathbb{F}_{q'}\) over \(\mathbb{F}_{q'}\) whose base change to \(\overline{K}\) is isomorphic to \((X, \tau)\) over \(S_0 \times_{\mathbb{F}_{q_0}} \overline{K}\).}
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
Part (1) is the special case \(S_0 = \operatorname{Spec} \mathbb{F}_p\) of (2), so we prove (2) directly (writing \(e := r e_0\) and \(q_0^r = p^e\)). Choose a finite extension \(K' / K\) (with constant field \(\mathbb{F}_{q_1} \supset \mathbb{F}_{q_0}\)) over which \(X\), \(\tau\), and \(g\) are defined, and spread \((X, \tau, g)\) out over a nonempty smooth affine open curve \(U \subset B'\) (defined over \(\mathbb{F}_{q_1}\), with function field \(K' = \mathbb{F}_{q_1}(U)\)) to a flat projective morphism \(\pi : \mathcal{X} \to U\) equipped with a \(U\)-morphism \(\tilde{\tau} : \mathcal{X} \to S_0 \times_{\mathbb{F}_{q_0}} U\) and an \((S_0 \times_{\mathbb{F}_{q_0}} U)\)-isomorphism \(\tilde{g} : (F_U^e)^* \mathcal{X} \xrightarrow{\;\sim\;} \mathcal{X}\), where \(F_U^e : U \to U\) denotes the \(e\)-th absolute Frobenius endomorphism of \(U\). (On \(U = \operatorname{Spec} R_U\), pulling back along \(r \mapsto r^{p^e}\) raises the defining coefficients of \(\mathcal{X}\) and \(\tilde{\tau}\) to the \(p^e\)-th power, leaving the constant base \(S_0 \times_{\mathbb{F}_{q_0}} U\) fixed and recovering \((X^{(p^e)}, \tau^{(p^e)})\) on the generic fiber.)

Choose a closed point \(u_0 \in U\). Let \(k \ge 1\) be an integer such that both \(\mathbb{F}_{q_1}\) and the finite residue field \(k(u_0)\) are contained in \(\mathbb{F}_{p^{ek}}\), and replace \(e\) by \(e' := ek\) (iterating \(\tilde{g}\) \(k\) times to obtain an \((S_0 \times_{\mathbb{F}_{q_0}} U)\)-isomorphism \(\tilde{g}_k : (F_U^{e'})^* \mathcal{X} \xrightarrow{\;\sim\;} \mathcal{X}\)). Put \(q' := p^{e'}\) and let \((Y, \tau_0) := (\mathcal{X}_{u_0}, \tilde{\tau}_{u_0}) \times_{k(u_0)} \mathbb{F}_{q'}\) be the base-changed fiber over \(u_0\), which is a projective morphism \(\tau_0 : Y \to S_0 \times_{\mathbb{F}_{q_0}} \mathbb{F}_{q'}\) defined over \(\mathbb{F}_{q'}\).

Base-change from \(\mathbb{F}_{q_1}\) to \(\overline{\mathbb{F}}_q\), setting \(U_{\overline{\mathbb{F}}_q} := U \times_{\mathbb{F}_{q_1}} \overline{\mathbb{F}}_q\), \(\mathcal{X}_{\overline{\mathbb{F}}_q} := \mathcal{X} \times_{\mathbb{F}_{q_1}} \overline{\mathbb{F}}_q\), and \(S_{\overline{\mathbb{F}}_q} := S_0 \times_{\mathbb{F}_{q_0}} \overline{\mathbb{F}}_q\), and pick a geometric point \(\bar{u}_0 \in U_{\overline{\mathbb{F}}_q}(\overline{\mathbb{F}}_q)\) lying over \(u_0\). Because \(\mathbb{F}_{q_1} \subset k(u_0) \subset \mathbb{F}_{q'}\), the \(e'\)-th absolute Frobenius \(F_U^{e'}\) is \(\mathbb{F}_{q_1}\)-linear and fixes every geometric point over \(u_0\); hence \(\Phi_{e'} := F_U^{e'} \times \mathrm{id}_{\overline{\mathbb{F}}_q} : U_{\overline{\mathbb{F}}_q} \to U_{\overline{\mathbb{F}}_q}\) is the \(\overline{\mathbb{F}}_q\)-linear relative \(q'\)-Frobenius endomorphism of \(U_{\overline{\mathbb{F}}_q}\), fixing \(\bar{u}_0\). Let \(t \in \mathcal{O}_{U_{\mathbb{F}_{q'}}, \bar{u}_0}\) be a local uniformizer defined over \(\mathbb{F}_{q'}\) (identifying \(\bar{u}_0\) with the corresponding \(\mathbb{F}_{q'}\)-point of \(U_{\mathbb{F}_{q'}} := U \times_{\mathbb{F}_{q_1}} \mathbb{F}_{q'}\)); then on the completed local ring \(\widehat{\mathcal{O}}_{U_{\overline{\mathbb{F}}_q}, \bar{u}_0} \cong \overline{\mathbb{F}}_q[[t]]\), \(\Phi_{e'}\) is literally the \(\overline{\mathbb{F}}_q\)-algebra map \(t \mapsto t^{q'}\). Iterating \(\tilde{g}_k\), we obtain for every integer \(m \ge 1\) an \((S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} U_{\overline{\mathbb{F}}_q})\)-isomorphism
\[(\Phi_{e'}^m)^* \mathcal{X}_{\overline{\mathbb{F}}_q} \xrightarrow{\;\sim\;} \mathcal{X}_{\overline{\mathbb{F}}_q}.\]

For any \(m \ge 1\), set \(R_m := \overline{\mathbb{F}}_q[t] / (t^{(q')^m})\). Because \(\Phi_{e'}^m\) sends \(t \mapsto t^{(q')^m} \equiv 0 \pmod{t^{(q')^m}}\) and is \(\overline{\mathbb{F}}_q\)-linear, the composite \(\operatorname{Spec} R_m \hookrightarrow U_{\overline{\mathbb{F}}_q} \xrightarrow{\Phi_{e'}^m} U_{\overline{\mathbb{F}}_q}\) factors through \(\bar{u}_0 : \operatorname{Spec} \overline{\mathbb{F}}_q \hookrightarrow U_{\overline{\mathbb{F}}_q}\). Consequently, the pullback of \((\Phi_{e'}^m)^* \mathcal{X}_{\overline{\mathbb{F}}_q}\) to \(\operatorname{Spec} R_m\) is canonically isomorphic over \(S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m\) to the constant family \(Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m\). Composing with the inverse of the isomorphism above gives an \((S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m)\)-isomorphism
\[\alpha_m : \mathcal{X}_{\overline{\mathbb{F}}_q} \times_{U_{\overline{\mathbb{F}}_q}} \operatorname{Spec} R_m \xrightarrow{\;\sim\;} Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m.\]
Let \(\beta_m := \alpha_m \bmod t \in \operatorname{Aut}_{S_{\overline{\mathbb{F}}_q}}(Y_{\overline{\mathbb{F}}_q})\), and define the normalized \((S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m)\)-isomorphism
\[\gamma_m := (\beta_m^{-1} \times \mathrm{id}_{\operatorname{Spec} R_m}) \circ \alpha_m : \mathcal{X}_{\overline{\mathbb{F}}_q} \times_{U_{\overline{\mathbb{F}}_q}} \operatorname{Spec} R_m \xrightarrow{\;\sim\;} Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} \operatorname{Spec} R_m,\]
which satisfies \(\gamma_m \bmod t = \mathrm{id}_{Y_{\overline{\mathbb{F}}_q}}\).

Fix a relatively ample line bundle \(\mathcal{O}_{\mathcal{X}}(1)\) on \(\mathcal{X} \to U\) (inducing \(\mathcal{O}_Y(1)\) on \(Y\)), and polarize \(\mathcal{X}_{\overline{\mathbb{F}}_q} \times_{U_{\overline{\mathbb{F}}_q}} (Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} U_{\overline{\mathbb{F}}_q})\) by \(\operatorname{pr}_1^* \mathcal{O}_{\mathcal{X}}(1) \otimes \operatorname{pr}_2^* \mathcal{O}_Y(1)\). Because the graph of \(\gamma_m\) is flat over the connected Artinian scheme \(\operatorname{Spec} R_m\) and its fiber over \(t = 0\) is the diagonal \(\Delta_Y \subset Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} Y_{\overline{\mathbb{F}}_q}\), its Hilbert polynomial equals the fixed Hilbert polynomial \(P_{\mathrm{diag}}\) of \(\Delta_Y\), independently of \(m\).

By Grothendieck's theory of Hilbert and \(\operatorname{Isom}\) schemes \cite{Grothendieck1961}, the scheme
\[I_{P_{\mathrm{diag}}} := \operatorname{Isom}_{S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} U_{\overline{\mathbb{F}}_q}}^{P_{\mathrm{diag}}}\bigl(\mathcal{X}_{\overline{\mathbb{F}}_q},\; Y_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} U_{\overline{\mathbb{F}}_q}\bigr) \longrightarrow U_{\overline{\mathbb{F}}_q}\]
parameterizing \((S_{\overline{\mathbb{F}}_q} \times_{\overline{\mathbb{F}}_q} U_{\overline{\mathbb{F}}_q})\)-isomorphisms whose graph has Hilbert polynomial \(P_{\mathrm{diag}}\) (a closed subscheme of the corresponding \(U_{\overline{\mathbb{F}}_q}\)-isomorphism scheme, cut out by compatibility with the projections to \(S_{\overline{\mathbb{F}}_q}\)) is a \emph{single quasi-projective scheme of finite type} over \(U_{\overline{\mathbb{F}}_q}\). Since \(I_{P_{\mathrm{diag}}} \to U_{\overline{\mathbb{F}}_q}\) is quasi-compact, it admits a scheme-theoretic image \(Z \subset U_{\overline{\mathbb{F}}_q}\), which is a closed subscheme of \(U_{\overline{\mathbb{F}}_q}\). For every \(m \ge 1\), the isomorphism \(\gamma_m\) defines a section \(\operatorname{Spec} R_m \to I_{P_{\mathrm{diag}}}\) over \(U_{\overline{\mathbb{F}}_q}\), so \(\operatorname{Spec} R_m \hookrightarrow U_{\overline{\mathbb{F}}_q}\) factors through \(Z\). Therefore the defining ideal \(I(Z)_{\bar{u}_0} \subset \mathcal{O}_{U_{\overline{\mathbb{F}}_q}, \bar{u}_0}\) is contained in \((t^{(q')^m})\) for all \(m \ge 1\). By Krull's intersection theorem, \(I(Z)_{\bar{u}_0} = (0)\). Taking the irreducible component of \(U_{\overline{\mathbb{F}}_q}\) containing \(\bar{u}_0\) (which dominates \(U\)), \(Z\) contains that component and \(I_{P_{\mathrm{diag}}} \to U_{\overline{\mathbb{F}}_q}\) is dominant onto it. By Chevalley's theorem its image contains the generic point, yielding an isomorphism \((X, \tau) \cong (Y, \tau_0) \times_{\mathbb{F}_{q'}} \overline{K}\) over \(S_0 \times_{\mathbb{F}_{q_0}} \overline{K}\).
\end{proof}

\subsection{Canonical Heights, Augmented Base Locus Bounds, and the Lorentzian Trichotomy on Surfaces}

We next establish the general spectral reduction for any smooth projective surface \(X\) over \(\overline{K}\).

\begin{stmt}{Lemma 2.4}[{Canonical Heights for Nef \(\mathbb{R}\)-Eigendivisors and Augmented Base Locus Height Bounds}]
\textit{Let \(X\) be a smooth projective surface over \(\overline{K}\) and \(f : X \to X\) a surjective endomorphism.}

\begin{enumerate}
\tightlist
\item
  \textit{Suppose \(D \in \operatorname{Nef}(X)_{\mathbb{R}}\) satisfies \(f^* D \equiv \lambda D\) for a real number \(\lambda > 0\). Then for every point \(Q \in X(\overline{K})\), \(|h_D(f(Q)) - \lambda h_D(Q)| \le C_0 \sqrt{h_H^+(Q)}\) for a constant \(C_0\) depending only on \((X, f, D, H)\). Moreover, whenever \(\lambda > \sqrt{\lambda_1(f)}\) (in particular, when \(\lambda = \lambda_1(f) > 1\)), the canonical height (compare \cite[Proposition 2.11]{Xie2023})}
  \[\hat{h}_D(P) := \lim_{n \to \infty} \frac{h_D(f^n(P))}{\lambda^n}\]
  \textit{exists as a real number for every \(P \in X(\overline{K})\), satisfies \(\hat{h}_D(f(P)) = \lambda \hat{h}_D(P)\), and if \(\hat{h}_D(P) > 0\), then \(\underline{\alpha}_f(P) \ge \lambda\).}
\item
  \textit{Suppose \(L \in \operatorname{Nef}(X)_{\mathbb{R}}\) is nef and big (\(L^2 > 0\)), and let \(\mathcal{E}(L) := \bigcup \{ C \subset X : C \text{ irreducible curve with } L \cdot C = 0 \}\) be the union of the finitely many curves orthogonal to \(L\). Fix an ample divisor \(H\) on \(X\). Then \(h_L\) is bounded below on \((X \setminus \mathcal{E}(L))(\overline{K})\), and there exist constants \(c_1 > 0\) and \(c_2 \in \mathbb{R}\) such that}
  \[h_H(Q) \le c_1 h_L(Q) + c_2 \qquad \text{for all } Q \in (X \setminus \mathcal{E}(L))(\overline{K}).\]
\end{enumerate}
\end{stmt}

\begin{proof}[Proof]
(1) Fix an \(\mathbb{R}\)-Cartier divisor representative \(D = \sum_{j=1}^r \beta_j D_j\) with \(\beta_j \in \mathbb{R}\) and Cartier divisors \(D_j\). Because \(\ker(\operatorname{Div}_{\mathbb{R}}(X) \to \operatorname{NS}(X)_{\mathbb{R}})\) is defined over \(\mathbb{Q}\) and numerically trivial Cartier divisors lie in \(\operatorname{Pic}^\tau(X)\) (for any \(E \in \operatorname{Pic}^\tau(X)\), choosing \(r > 0\) with \(r E \in \operatorname{Pic}^0(X)\) gives \(r h_E = h_{rE} + O(1)\), so \(|h_E(Q)| \le C_E \sqrt{h_H^+(Q)}\) by the algebraic equivalence bound), the relation \(f^* D - \lambda D \equiv 0\) in \(\operatorname{NS}(X)_{\mathbb{R}}\) expresses \(f^* D - \lambda D\) as an \(\mathbb{R}\)-linear combination of divisors in \(\operatorname{Pic}^\tau(X)\), so the algebraic equivalence height bound gives \(|h_D(f(Q)) - \lambda h_D(Q)| \le C_0 \sqrt{h_H^+(Q)}\) for all \(Q \in X(\overline{K})\) (for any real \(\lambda > 0\)). Fix \(P \in X(\overline{K})\). Since \(\overline{\alpha}_f(P) \le \lambda_1(f)\) by Lemma 2.1(1), for any \(\delta > 0\) we have \(h_H^+(f^n(P)) = O((\lambda_1(f) + \delta)^n)\). When \(\lambda > \sqrt{\lambda_1(f)}\), choosing \(\delta > 0\) small enough that \(\sqrt{\lambda_1(f) + \delta} < \lambda\), the telescoping series \(\sum_{n=0}^\infty \lambda^{-(n+1)} |h_D(f^{n+1}(P)) - \lambda h_D(f^n(P))|\) converges absolutely, proving existence of \(\hat{h}_D(P) \in \mathbb{R}\) and \(\hat{h}_D(f(P)) = \lambda \hat{h}_D(P)\). Finally, because \(m H - D\) is ample for \(m \gg 1\), we have \(h_D(Q) \le m h_H(Q) + O(1)\), so \(\hat{h}_D(P) > 0\) implies \(h_H^+(f^n(P)) \ge c \lambda^n\) for \(n \gg 1\) and hence \(\underline{\alpha}_f(P) \ge \lambda\).

(2) By the Hodge Index Theorem on the smooth surface \(X\), the intersection form on \(L^\perp \subset \operatorname{NS}(X)_{\mathbb{R}}\) is negative definite; if \(C_1, \dots, C_m\) are distinct irreducible curves with \(L \cdot C_i = 0\) satisfying a linear relation \(\sum a_i C_i \equiv 0\), writing \(E_1 - E_2 \equiv 0\) with effective divisors \(E_1, E_2\) having no common irreducible component yields \(E_1^2 = E_1 \cdot E_2 \ge 0\), forcing \(E_1 = E_2 = 0\) by negative definiteness. Thus the curves orthogonal to \(L\) are numerically independent (at most \(\rho(X) - 1\) in number), so there are only finitely many such curves and \(\mathcal{E}(L)\) is a closed subset of \(X\). By the positive-characteristic real-divisor Nakamaye theorem \cite[Theorem 1.3]{Birkar2017} (extending \cite[Theorem 0.3]{Nakamaye2000} and the Cartier-divisor case \cite[Theorem 1.1]{CasciniMcKernanMusta2014} to nef \(\mathbb{R}\)-Cartier divisors over arbitrary fields), the augmented base locus of \(L\) satisfies \(\mathbb{B}_+(L) = \mathcal{E}(L)\). That is, for every point \(x \in X \setminus \mathcal{E}(L)\), there exist an ample \(\mathbb{R}\)-divisor \(A_x\) and an effective \(\mathbb{R}\)-divisor \(E_x\) with \(L \equiv A_x + E_x\) and \(x \notin \operatorname{Supp}(E_x)\). By quasi-compactness of \(X \setminus \mathcal{E}(L)\), finitely many pairs \((A_1, E_1), \dots, (A_s, E_s)\) satisfy \(\bigcap_{j=1}^s \operatorname{Supp}(E_j) = \mathcal{E}(L)\). For each \(j\), since \(L - (A_j + E_j) \equiv 0\) in \(\operatorname{NS}(X)_{\mathbb{R}}\), the algebraic equivalence bound (as in (1)) gives \(|h_L(Q) - h_{A_j}(Q) - h_{E_j}(Q)| \le M_j \sqrt{h_H^+(Q)}\) for all \(Q \in X(\overline{K})\). On \((X \setminus \operatorname{Supp}(E_j))(\overline{K})\), \(h_{E_j}(Q) \ge -C_j\), and since \(A_j\) is ample there exist \(\kappa_j > 0\) and \(\gamma_j, \delta_j \in \mathbb{R}\) with \(h_{A_j}(Q) \ge \delta_j\) and \(h_H(Q) \le \kappa_j h_{A_j}(Q) + \gamma_j\). Hence for every \(Q \in (X \setminus \operatorname{Supp}(E_j))(\overline{K})\),
\[h_H(Q) \le \kappa_j h_L(Q) + \kappa_j M_j \sqrt{h_H^+(Q)} + \gamma_j + \kappa_j C_j.\]
Using \(\kappa_j M_j \sqrt{h_H^+(Q)} \le \frac{1}{2} h_H^+(Q) + \frac{1}{2} (\kappa_j M_j)^2\) together with \(h_H^+(Q) \le h_H(Q) + O(1)\) (as \(h_H\) is bounded below on \(X(\overline{K})\)), we absorb the square-root term into the left-hand side to obtain \(h_H(Q) \le 2 \kappa_j h_L(Q) + \gamma_j'\) on \((X \setminus \operatorname{Supp}(E_j))(\overline{K})\); in particular, since \(h_H\) is bounded below on \(X(\overline{K})\), there exists \(B \ge 0\) such that \(h_L(Q) \ge -B\) for all \(Q \in (X \setminus \mathcal{E}(L))(\overline{K})\). Setting \(c_1 := \max_j (2 \kappa_j) > 0\) and \(c_2 := \max_j (\gamma_j' + (c_1 - 2\kappa_j) B)\) (so that \(2 \kappa_j h_L(Q) + \gamma_j' \le c_1 h_L(Q) + c_2\) whenever \(h_L(Q) \ge -B\)) yields \(h_H(Q) \le c_1 h_L(Q) + c_2\) for all \(Q \in (X \setminus \mathcal{E}(L))(\overline{K})\).
\end{proof}

Let \(X\) be a smooth projective surface over \(\overline{K}\) with Picard number \(\rho = \dim_{\mathbb{R}} \operatorname{NS}(X)_{\mathbb{R}}\), and let \(f : X \to X\) be any surjective endomorphism (finite by Lemma 2.2). By the Hodge Index Theorem, the intersection form on \(\operatorname{NS}(X)_{\mathbb{R}}\) has Lorentzian signature \((1, \rho - 1)\), and because \((f^* \alpha) \cdot (f^* \beta) = (\deg f)(\alpha \cdot \beta)\), the normalized pullback
\[T := (\deg f)^{-1/2} f^* : \operatorname{NS}(X)_{\mathbb{R}} \longrightarrow \operatorname{NS}(X)_{\mathbb{R}}\]
belongs to the orthochronous Lorentz group \(O^+(1, \rho - 1)\) and preserves the nef cone \(\operatorname{Nef}(X)_{\mathbb{R}} \subset \overline{\mathcal{C}^+}\). Every element of \(O^+(1, \rho - 1)\) falls into one of three spectral types (elliptic, parabolic, or hyperbolic); for \(T = (\deg f)^{-1/2} f^*\) preserving \(\operatorname{Nef}(X)_{\mathbb{R}}\) and acting rationally up to the scalar \(\sqrt{\deg f}\) on \(\operatorname{NS}(X)_{\mathbb{Q}}\), these take the following form:

\begin{itemize}
\tightlist
\item
  \emph{Elliptic:} all eigenvalues of \(T\) have modulus \(1\), and \(T\) fixes a class inside \(\mathcal{C}^+\) (so \(\lambda_1(f) = \sqrt{\deg f}\)).
\item
  \emph{Parabolic:} all eigenvalues of \(T\) have modulus \(1\), \(T\) has a unique Jordan block of size \(3\) for eigenvalue \(1\), and \(T\) fixes a unique isotropic ray \(\mathbb{R}_{\ge 0} D_+ \subset \operatorname{Nef}(X)_{\mathbb{R}}\) with \(D_+^2 = 0\) (so \(\lambda_1(f) = \sqrt{\deg f}\)). Moreover, the ray \(\mathbb{R}_{\ge 0} D_+\) admits a rational generator (\(D_+ \in \operatorname{NS}(X)_{\mathbb{Q}}\)): indeed, if \(\sqrt{\deg f} \notin \mathbb{Q}\), then Galois conjugation \(\sqrt{\deg f} \mapsto -\sqrt{\deg f}\) applied to the rational operator \(f^*\) would produce a second size-\(3\) Jordan block for \(T\) at eigenvalue \(-1\), impossible in \(O^+(1, \rho - 1)\); hence \(\sqrt{\deg f} \in \mathbb{Z}\), and the unique isotropic fixed line \(\mathbb{R} D_+\) is the radical of the intersection form restricted to the rational subspace \(\ker(f^* - \sqrt{\deg f} \cdot \mathrm{id}) \subset \operatorname{NS}(X)_{\mathbb{Q}}\).
\item
  \emph{Hyperbolic:} \(T\) has a unique real eigenvalue \(\mu > 1\) and its reciprocal \(\mu^{-1} < 1\), all other eigenvalues have modulus \(1\), and there exist unique nef isotropic rays \(\mathbb{R}_{\ge 0} D_+, \mathbb{R}_{\ge 0} D_- \subset \operatorname{Nef}(X)_{\mathbb{R}}\) (with \(D_- \in \operatorname{Nef}(X)_{\mathbb{R}}\) because \(T^{-1} = (\deg f)^{-1/2} f_*\) also preserves \(\operatorname{Nef}(X)_{\mathbb{R}}\), as \((f_* D) \cdot C = D \cdot (f^* C) \ge 0\) for every \(D \in \operatorname{Nef}(X)_{\mathbb{R}}\) and every irreducible curve \(C\)) with \(D_+^2 = D_-^2 = 0\), \(D_+ \cdot D_- > 0\), \(f^* D_+ \equiv \lambda_1(f) D_+\), and \(f^* D_- \equiv \lambda_2'(f) D_-\), where
  \[\lambda_1(f) = \mu \sqrt{\deg f} > \sqrt{\deg f} > \lambda_2'(f) := \frac{\deg f}{\lambda_1(f)} = \mu^{-1} \sqrt{\deg f}.\]
\end{itemize}

\begin{stmt}{Theorem 2.5}[{KSC for Elliptic and \(\lambda_2' < 1\) Hyperbolic Endomorphisms}]
\textit{Let \(X\) be a smooth projective surface over \(\overline{K}\), let \(f : X \to X\) be any surjective endomorphism with \(\lambda_1(f) > 1\), and let \(P \in X(\overline{K})\) have Zariski-dense forward orbit \(\mathcal{O}_f(P)\). Assume that \(T = (\deg f)^{-1/2} f^*\) is either:}

\begin{enumerate}
\tightlist
\item
  \textit{elliptic, or}
\item
  \textit{hyperbolic with \(\lambda_2'(f) = \deg(f) / \lambda_1(f) < 1\) (this includes all automorphisms of \(X\) with \(\lambda_1(f) > 1\)).}
\end{enumerate}

\textit{Then \(\alpha_f(P) = \lambda_1(f)\).}
\end{stmt}

\begin{proof}[Proof]
Choose a finite extension \(K' / K\) over which \(X\), \(f\), and \(P\) are defined, so \(\mathcal{O}_f(P) \subset X(K')\), and fix an ample divisor \(H\) on \(X\).

\emph{Case (1): \(T\) is elliptic.} Because \(T\) fixes a point in \(\mathcal{C}^+\) and preserves the negative-definite orthogonal complement, the closure \(G_T := \overline{\{ T^n : n \in \mathbb{Z} \}} \subset O^+(1, \rho - 1)\) is compact. Averaging the ample class \(H\) with respect to Haar measure on \(G_T\) produces a class \(D := \int_{G_T} \gamma(H) \, d\gamma \in \operatorname{Nef}(X)_{\mathbb{R}} \cap \mathcal{C}^+\) satisfying \(D^2 > 0\) and \(f^* D \equiv \lambda_1(f) D\). Because \(f^* D \equiv \lambda_1(f) D\), the finite union of curves \(\mathcal{E}(D) = \{ C : D \cdot C = 0 \}\) satisfies \(f(\mathcal{E}(D)) \subset \mathcal{E}(D)\) and \(f^{-1}(\mathcal{E}(D)) = \mathcal{E}(D)\) (for any irreducible curve \(C\), \(D \cdot f_* C = (f^* D) \cdot C = \lambda_1(f)(D \cdot C)\)). Since \(\mathcal{O}_f(P)\) is Zariski-dense in \(X\), we have \(f^n(P) \notin \mathcal{E}(D)\) for all \(n \ge 0\).

Suppose for contradiction that \(\hat{h}_D(P) \le 0\). Put \(\theta := \lambda_1(f) > 1\). By Lemma 2.4(2), \(h_H(Q) \le c_1 h_D(Q) + c_2\) for all \(Q \in (X \setminus \mathcal{E}(D))(\overline{K})\), while Lemma 2.4(1) gives \(|h_D(f(Q)) - \theta h_D(Q)| \le C_0 \sqrt{h_H^+(Q)}\). Combining these two inequalities on \(X \setminus \mathcal{E}(D)\) gives
\[h_D(f(Q)) \ge \theta h_D(Q) - C_0 \sqrt{c_1 h_D^+(Q) + |c_2| + 1} \qquad \text{for all } Q \in (X \setminus \mathcal{E}(D))(\overline{K}).\]
Put \(C_6 := C_0 \sqrt{c_1 + |c_2| + 1}\), and choose \(R_0 \ge \max(1, (2 C_6 / \theta)^2)\) large enough that whenever \(u \ge R_0\), \(\theta u - C_0 \sqrt{c_1 u + |c_2| + 1} \ge \frac{\theta + 1}{2} u\). If \(h_D(f^{n_0}(P)) \ge R_0\) for some \(n_0 \ge 0\), then induction gives \(u_k := h_D(f^{n_0 + k}(P)) \ge (\frac{\theta + 1}{2})^k R_0 \to \infty\) (with \(u_k \ge R_0 \ge (2 C_6 / \theta)^2\) for all \(k \ge 0\)); hence \(u_{k+1} / u_k \ge \theta - C_6 u_k^{-1/2} = \theta(1 - C_6 \theta^{-1} u_k^{-1/2})\) with every factor \(1 - C_6 \theta^{-1} u_k^{-1/2} \ge 1/2 > 0\), and since \(\sum_{k=0}^\infty u_k^{-1/2} < \infty\), the product \(\prod_{k=0}^\infty (1 - C_6 \theta^{-1} u_k^{-1/2})\) converges to a strictly positive limit, yielding \(\hat{h}_D(f^{n_0}(P)) > 0\) and contradicting \(\hat{h}_D(P) \le 0\). Therefore \(h_D(f^n(P)) < R_0\) for all \(n \ge 0\), so by Lemma 2.4(2), \(h_H(f^n(P)) \le c_1 R_0 + c_2\) for all \(n \ge 0\). By Northcott's theorem on \(X(K')\), the orbit \(\mathcal{O}_f(P)\) is finite, contradicting Zariski density. Thus \(\hat{h}_D(P) > 0\), and Lemma 2.4(1) gives \(\alpha_f(P) = \lambda_1(f)\).

\emph{Case (2): \(T\) is hyperbolic with \(\lambda_2' := \deg(f) / \lambda_1(f) < 1\).} Put \(L := D_+ + D_- \in \operatorname{Nef}(X)_{\mathbb{R}}\). Since \(L^2 = 2 D_+ \cdot D_- > 0\), \(L\) is nef and big, and \(\mathcal{E}(L) = \{ C : D_+ \cdot C = D_- \cdot C = 0 \}\) satisfies \(f^{-1}(\mathcal{E}(L)) = \mathcal{E}(L)\), so \(f^n(P) \notin \mathcal{E}(L)\) for all \(n \ge 0\). By Lemma 2.4(2), \(h_H(Q) \le c_1 (h_{D_+}(Q) + h_{D_-}(Q)) + c_2\) for all \(Q \in (X \setminus \mathcal{E}(L))(\overline{K})\).

Suppose for contradiction that \(\hat{h}_{D_+}(P) \le 0\). By Lemma 2.4(1) (applied to \(D_+\) with \(\lambda_1 > 1\) and to \(D_-\) with \(\lambda_2' > 0\)), \(|h_{D_+}(f(Q)) - \lambda_1 h_{D_+}(Q)| \le C_0 \sqrt{h_H^+(Q)}\) and \(|h_{D_-}(f(Q)) - \lambda_2' h_{D_-}(Q)| \le C_0 \sqrt{h_H^+(Q)}\). For every \(n \ge 0\), because \(\hat{h}_{D_+}(f^n(P)) = \lambda_1^n \hat{h}_{D_+}(P) \le 0\) and \(\overline{\alpha}_f(P) \le \lambda_1\), summing the telescoping bound for \(D_+\) forward gives
\[h_{D_+}(f^n(P)) \le h_{D_+}(f^n(P)) - \hat{h}_{D_+}(f^n(P)) \le C_0 \sum_{k=0}^{\infty} \lambda_1^{-(k+1)} \sqrt{h_H^+(f^{n+k}(P))}. \tag{2.1}\]
Meanwhile, iterating \(h_{D_-}(f(Q)) \le \lambda_2' h_{D_-}(Q) + C_0 \sqrt{h_H^+(Q)}\) backward from \(n\) to \(0\) gives
\[h_{D_-}(f^n(P)) \le (\lambda_2')^n h_{D_-}(P) + C_0 \sum_{j=0}^{n-1} (\lambda_2')^{n - 1 - j} \sqrt{h_H^+(f^j(P))}. \tag{2.2}\]
Combining (2.1) and (2.2) with Lemma 2.4(2) (and absorbing \((\lambda_2')^n |h_{D_-}(P)| \le |h_{D_-}(P)|\) into \(C_3\), since \(\lambda_2' < 1\)) yields constants \(C_3, C_4 > 0\) independent of \(n\) such that
\[h_H^+(f^n(P)) \le C_3 + C_4 \sum_{k=0}^{\infty} \lambda_1^{-k} \sqrt{h_H^+(f^{n+k}(P))} + C_4 \sum_{j=0}^{n} (\lambda_2')^{n - j} \sqrt{h_H^+(f^j(P))} \qquad (\forall n \ge 0). \tag{2.3}\]
Let \(\beta := \overline{\alpha}_f(P) \in [1, \lambda_1]\). For any \(\delta > 0\), there is \(A_\delta > 0\) such that \(h_H^+(f^m(P)) \le A_\delta (\beta + \delta)^m\) for all \(m \ge 0\). Substituting this into (2.3) gives, for all \(n \ge 0\),
\[h_H^+(f^n(P)) \le C_3 + C_4 \sqrt{A_\delta} \left(\sum_{k=0}^\infty \left(\frac{\sqrt{\beta + \delta}}{\lambda_1}\right)^k\right) (\beta + \delta)^{n/2} + C_4 \sqrt{A_\delta} \left(\sum_{m=0}^n \left(\frac{\lambda_2'}{\sqrt{\beta + \delta}}\right)^m\right) (\beta + \delta)^{n/2}.\]
Because \(\beta \le \lambda_1\) and \(\lambda_2' < 1\), for \(\delta > 0\) small enough we have \(\sqrt{\beta + \delta} / \lambda_1 < 1\) and \(\lambda_2' / \sqrt{\beta + \delta} < 1\), so both geometric series converge to constants independent of \(n\). Hence \(h_H^+(f^n(P)) \le B_\delta (\beta + \delta)^{n/2}\) for all \(n \ge 0\), which implies \(\beta = \overline{\alpha}_f(P) \le \sqrt{\beta + \delta}\). Letting \(\delta \to 0^+\) yields \(\beta \le \sqrt{\beta}\), forcing \(\beta = 1\).

Now set \(\rho_0 := \max(\lambda_2', \lambda_1^{-1})^{1/2} \in (0, 1)\), and define \(w_n := \sup_{m \ge 0} \rho_0^{|m - n|} h_H^+(f^m(P))\) for each \(n \ge 0\). Because \(\overline{\alpha}_f(P) = 1 < \rho_0^{-1}\), we have \(\rho_0^m h_H^+(f^m(P)) \to 0\) as \(m \to \infty\), so the supremum in \(w_n\) is attained and finite, with \(w_n \ge h_H^+(f^n(P))\). Moreover, for every \(m \ge 0\), \(\sqrt{h_H^+(f^m(P))} \le \rho_0^{-|m - n|/2} \sqrt{w_n}\). Substituting into (2.3) and using \(\lambda_1^{-k} \rho_0^{-k/2} \le \rho_0^{3k/2}\) and \((\lambda_2')^j \rho_0^{-j/2} \le \rho_0^{3j/2}\) gives a constant \(C_5 > 0\) independent of \(n\) such that
\[h_H^+(f^n(P)) \le C_3 + C_5 \sqrt{w_n} \qquad \text{for all } n \ge 0.\]
For any fixed \(N_0 \ge 0\), choose \(m_0 \ge 0\) attaining the maximum in \(w_{N_0} = \rho_0^{|m_0 - N_0|} h_H^+(f^{m_0}(P))\). By the triangle inequality \(|m - m_0| + |m_0 - N_0| \ge |m - N_0|\), every \(m \ge 0\) satisfies \(\rho_0^{|m - m_0|} h_H^+(f^m(P)) \le \rho_0^{-|m_0 - N_0|} \rho_0^{|m - N_0|} h_H^+(f^m(P)) \le \rho_0^{-|m_0 - N_0|} w_{N_0} = h_H^+(f^{m_0}(P))\), so \(w_{m_0} = h_H^+(f^{m_0}(P))\). Applying the display above at \(n = m_0\) gives
\[h_H^+(f^{m_0}(P)) \le C_3 + C_5 \sqrt{h_H^+(f^{m_0}(P))},\]
which forces \(h_H^+(f^{m_0}(P)) \le (C_5 + \sqrt{C_3})^2 =: M_0\). Hence
\[h_H^+(f^{N_0}(P)) \le w_{N_0} = \rho_0^{|m_0 - N_0|} h_H^+(f^{m_0}(P)) \le M_0 \qquad \text{for every } N_0 \ge 0.\]
By Northcott's theorem on \(X(K')\), the orbit \(\mathcal{O}_f(P)\) is finite, contradicting Zariski density. Therefore \(\hat{h}_{D_+}(P) > 0\), and Lemma 2.4(1) yields \(\alpha_f(P) = \lambda_1(f)\).
\end{proof}

\section{Proof of Theorem 1.1: Abelian Varieties of Arbitrary Dimension}

In this section we give a direct positive-characteristic proof of Theorem 1.1 for arbitrary abelian varieties over global function fields of characteristic \(p > 0\). As noted in Section 1, the published theorem \cite[Theorem 1.2]{Silverman2017} assumes characteristic zero and reduces via Theorem 4.1 to \cite[Theorem 4]{KawaguchiSilverman2016a} (whose number-field dense-orbit isogeny consequence appears in \cite[\S{}6]{KawaguchiSilverman2016a}; while an earlier preprint formulation considered broader height fields without addressing finite-constant-field Northcott hypotheses or the \(\ell \neq p\) requirement on \(T_\ell(A)\) in positive characteristic). The argument below establishes both the upper and lower bounds directly in characteristic \(p > 0\) via Lang--N\'eron finite generation with a finite constant field, Northcott finiteness, translation elimination, and a Vandermonde lower bound, with zero characteristic-\(0\), number-field KSC, or Frobenius-factorizability inputs.

\begin{proof}[Proof of Theorem 1.1]
Let \(A\) be an abelian variety of dimension \(g \ge 1\) over \(\overline{K}\), let \(f : A \to A\) be any surjective endomorphism, and let \(P \in A(\overline{K})\) have Zariski-dense forward orbit \(\mathcal{O}_f(P)\). Write \(f(x) = \phi(x) + a_0\) where \(\phi \in \operatorname{End}(A)\) is an isogeny and \(a_0 \in A(\overline{K})\). Fix a symmetric ample line bundle \(L\) on \(A\).

\textbf{Step 3.1 (Identification of \(\lambda_1(f)\) and self-contained upper bound).}
Because translations act trivially on \(\operatorname{NS}(A)\), we have \(f^* L \equiv \phi^* L\). Under the standard isomorphism \(\operatorname{NS}(A)_{\mathbb{Q}} \xrightarrow{\;\sim\;} \operatorname{End}^0(A)^{\mathrm{sym}}\) sending \(M \mapsto \lambda_L^{-1} \circ \lambda_M\) \cite[\S{}\S{}20--21]{Mumford1970}, the pullback \(\phi^*\) acts as the operator \(U(x) := \phi^\dagger x \phi\), where \(x \mapsto x^\dagger\) is the positive-definite Rosati involution associated to \(L\) on the finite-dimensional semisimple \(\mathbb{R}\)-algebra \(\operatorname{End}^0(A) \otimes_{\mathbb{Q}} \mathbb{R}\). Representing \(\operatorname{End}^0(A) \otimes_{\mathbb{Q}} \mathbb{R}\) as a finite product of matrix algebras over \(\mathbb{R}, \mathbb{C}, \mathbb{H}\) with Rosati involution given by conjugate-transpose and operator norm \(\|y\|\), every \(n \ge 1\) satisfies \(\|U^n(I)\| = \|(\phi^n)^\dagger \phi^n\| = \|\phi^n\|^2\), while \(\|U^n(x)\| \le \|\phi^n\|^2 \|x\|\), so Gelfand's spectral radius formula yields \(\rho(U) = \lim_{n \to \infty} \|\phi^n\|^{2/n} = \rho(\phi)^2\), where \(\rho(\phi)\) is the spectral radius of \(\phi\) in \(\operatorname{End}^0(A) \otimes_{\mathbb{Q}} \mathbb{C}\). Moreover, \(\rho(\phi) \ge 1\), since the eigenvalues of \(\phi\) on the \(\ell\)-adic Tate module \(V_\ell A\) (for any prime \(\ell \neq p\)) are algebraic integers whose product equals \(\det(\phi|_{V_\ell A}) = \deg(\phi) \ge 1\) \cite[\S{}19, Theorems 3--4]{Mumford1970}. Hence \(\lambda_1(f) = \rho(\phi)^2\).

Choose a finite extension \(K' / K\) over which \(A\), \(f\), \(L\), and \(P\) are defined. By the Lang--N\'eron theorem \cite[Theorem 2.1]{Conrad2006} (together with the finiteness of the constant field \(\mathbb{F}_{q'}\) of \(K'\), so that the \(\mathbb{F}_{q'}\)-trace has only finitely many \(\mathbb{F}_{q'}\)-points), the Mordell--Weil group \(A(K')\) is finitely generated. Let \(\hat{h}_L : A(K') \to \mathbb{R}_{\ge 0}\) be the N\'eron--Tate canonical height associated to the symmetric ample line bundle \(L\). By Northcott's theorem over \(K'\), \(\hat{h}_L(x) = 0 \iff x \in A(K')_{\mathrm{tors}}\), and \(\hat{h}_L\) is positive definite on \(V_A := A(K') \otimes_{\mathbb{Z}} \mathbb{R}\): indeed, writing \(A(K') / A(K')_{\mathrm{tors}} \cong \mathbb{Z}^r\) with basis \(P_1, \dots, P_r\), if a nonzero vector \(v = \sum_{i=1}^r c_i P_i \in V_A\) satisfied \(\hat{h}_L(v) = 0\), then since \(\hat{h}_L\) is a positive-semidefinite quadratic form on \(V_A\), Dirichlet's simultaneous approximation theorem would yield infinitely many distinct integer vectors \((m_1, \dots, m_r) \in \mathbb{Z}^r\) approximating real multiples of \(v\) to within \(O(1)\) and hence satisfying \(\hat{h}_L(\sum_{i=1}^r m_i P_i) \le C\), contradicting Northcott finiteness on \(A(K')\) (compare \cite[Chapter 5]{Lang1983}). Thus the associated N\'eron--Tate pairing makes the finite-dimensional real vector space \(V_A\) a Euclidean space with norm \(\|x\| := \sqrt{\hat{h}_L(x)}\), on which \(\phi\) acts as a linear operator \(\phi_{\mathbb{R}}\) of spectral radius at most \(\rho(\phi)\). For any \(n \ge 1\), the Jordan form of \(\phi_{\mathbb{R}}\) gives \(\|\phi_{\mathbb{R}}^m\| \le C n^d \rho(\phi)^m\) (\(0 \le m \le n\)) for constants \(C, d > 0\) depending only on \((A, \phi, L, K')\), whence
\[\|f^n(P)\| = \left\|\phi^n(P) + \sum_{m=0}^{n-1} \phi^m(a_0)\right\| \le C (n + 1)^{d + 1} \rho(\phi)^n \bigl(\|P\| + \|a_0\|\bigr).\]
Since \(|h_L - \hat{h}_L| = O(1)\), taking \(n\)-th roots of \(h_L^+(f^n(P))\) immediately gives the self-contained upper bound \(\overline{\alpha}_f(P) \le \rho(\phi)^2 = \lambda_1(f)\). In particular, if \(\rho(\phi) = 1\), then \(1 \le \underline{\alpha}_f(P) \le \overline{\alpha}_f(P) \le 1\), so \(\alpha_f(P) = 1 = \lambda_1(f)\). Assume henceforth that \(\rho(\phi) > 1\).

\textbf{Step 3.2 (Elimination of the translation term \(a_0\)).}
Let \(m_\phi(T) \in \mathbb{Q}[T]\) be the minimal polynomial of \(\phi\) in \(\operatorname{End}^0(A)\), and factor \(m_\phi(T) = (T - 1)^k q_1(T)\) with \(k \ge 0\) and \(q_1(1) \neq 0\). If \(k = 0\), set \(N_1 := 1\), \(B_1 := 0\), and \(\overline{A} := A\); otherwise choose an integer \(N_1 \ge 1\) so that \(N_1 (\phi - \mathrm{id})^k\) and \(N_1 q_1(\phi)\) lie in \(\operatorname{End}(A)\), and let \(B_1 := \ker(N_1 (\phi - \mathrm{id})^k)_{\mathrm{red}}^\circ \subset A\) be the reduced connected identity component of the kernel. Then \(B_1\) is a \(\phi\)-invariant abelian subvariety of \(A\) (on which, when \(k \ge 1\), every eigenvalue of \(\phi\) equals \(1\), so \(\rho(\phi|_{B_1}) = 1 < \rho(\phi)\)). Set \(\overline{A} := A / B_1\) with quotient morphism \(\pi : A \twoheadrightarrow \overline{A}\). Then \(f\) descends to \(\overline{f}(\bar{x}) = \overline{\phi}(\bar{x}) + \bar{a}_0\) on \(\overline{A}\), where \(\overline{\phi} \in \operatorname{End}(\overline{A})\) has \(\rho(\overline{\phi}) = \rho(\phi) > 1\) (since on the exact sequence \(0 \to B_1 \to A \to \overline{A} \to 0\) the characteristic polynomial of \(\phi\) factors as that of \(\phi|_{B_1}\) times that of \(\overline{\phi}\), and every eigenvalue on \(B_1\) equals \(1 < \rho(\phi)\)) and \(\overline{\phi} - \mathrm{id} : \overline{A} \to \overline{A}\) is an isogeny (since \(q_1(1) \neq 0\), as \(q_1(\overline{\phi}) = 0\)).

Choose \(\bar{b} \in \overline{A}(\overline{K})\) satisfying \((\overline{\phi} - \mathrm{id})(\bar{b}) = -\bar{a}_0\). Conjugating \(\overline{f}\) by the translation \(T_{\bar{b}}(\bar{x}) = \bar{x} - \bar{b}\) gives the pure isogeny \(\overline{\phi} : \overline{A} \to \overline{A}\), with \(\overline{P} := \pi(P) - \bar{b} \in \overline{A}(\overline{K})\) having Zariski-dense forward orbit \(\mathcal{O}_{\overline{\phi}}(\overline{P})\) in \(\overline{A}\). By Step 3.1 and Lemma 2.1(3), \(\lambda_1(f) \ge \overline{\alpha}_f(P) \ge \underline{\alpha}_f(P) \ge \underline{\alpha}_{\overline{\phi}}(\overline{P})\), so it suffices to prove \(\underline{\alpha}_{\overline{\phi}}(\overline{P}) \ge \rho(\overline{\phi})^2\).

\textbf{Step 3.3 (Mordell--Weil Euclidean space and Vandermonde lower bound).}
Enlarge \(K' / K\) if necessary so that \(\overline{A}\), \(\overline{\phi}\), a symmetric ample line bundle \(\overline{L}\) on \(\overline{A}\), and \(\overline{P}\) are defined over \(K'\). As in Step 3.1, \(V := \overline{A}(K') \otimes_{\mathbb{Z}} \mathbb{R}\) is a finite-dimensional Euclidean space with norm \(\|x\| := \sqrt{\hat{h}_{\overline{L}}(x)}\), on which \(\overline{\phi}\) acts as a linear operator \(\overline{\phi}_{\mathbb{R}}\).

Let \(W_{\mathbb{Q}} := \operatorname{span}_{\mathbb{Q}}\{ \overline{\phi}^n(\overline{P}) : n \ge 0 \} \subset \overline{A}(K') \otimes_{\mathbb{Z}} \mathbb{Q}\), let \(W := W_{\mathbb{Q}} \otimes_{\mathbb{Q}} \mathbb{R} \subset V\), and let \(P_{\min}(T) \in \mathbb{Q}[T]\) be the minimal polynomial of \(\overline{\phi}\) restricted to \(W_{\mathbb{Q}}\). Choose an integer \(N_2 \ge 1\) so that \(N_2 P_{\min}(\overline{\phi}) \in \operatorname{End}(\overline{A})\) annihilates \(\overline{P}\) in \(\overline{A}(K')\). Then the entire forward orbit \(\mathcal{O}_{\overline{\phi}}(\overline{P})\) is contained in \(\ker(N_2 P_{\min}(\overline{\phi}))\). Because \(\mathcal{O}_{\overline{\phi}}(\overline{P})\) is Zariski-dense in \(\overline{A}\), we must have \(N_2 P_{\min}(\overline{\phi}) = 0\) in \(\operatorname{End}(\overline{A})\), so \(P_{\min}(T)\) is the minimal polynomial of \(\overline{\phi}\) in \(\operatorname{End}^0(\overline{A})\). In particular, the spectral radius of \(\overline{\phi}_{\mathbb{R}}|_W\) equals \(\rho(\overline{\phi})\).

Because \(\overline{P}\) is a cyclic vector for \(\overline{\phi}_{\mathbb{R}}|_W\), its Jordan decomposition in \(W_{\mathbb{C}} := W \otimes_{\mathbb{R}} \mathbb{C}\) has a nonzero projection onto every generalized eigenspace of \(\overline{\phi}_{\mathbb{R}}|_W\). Let \(\rho_0 := \rho(\overline{\phi}) > 1\), let \(\mu_1, \dots, \mu_s\) be the distinct eigenvalues of \(\overline{\phi}_{\mathbb{R}}|_W\) of maximum modulus \(|\mu_j| = \rho_0\), and let \(k_{\max} \ge 1\) be the maximum Jordan block size among these eigenvalues. Writing \(\zeta_j := \mu_j / \rho_0 \in S^1\), the Jordan form yields nonzero vectors \(v_1, \dots, v_{s'} \in W_{\mathbb{C}}\) (\(s' \ge 1\), keeping the indices attaining \(k_{\max}\)) such that
\[\overline{\phi}^n(\overline{P}) = \rho_0^n \binom{n}{k_{\max} - 1} \left(\sum_{j=1}^{s'} \zeta_j^n v_j + o(1)\right) \qquad (n \to \infty),\]
where \(\zeta_1, \dots, \zeta_{s'}\) are distinct elements of the unit circle and every \(v_j \neq 0\). Because the \(s' \times s'\) Vandermonde matrix \((\zeta_j^m)_{0 \le m < s',\, 1 \le j \le s'}\) is invertible, there exists a constant \(c_V > 0\) (independent of \(n\)) such that \(\max_{0 \le m < s'} \|\sum_{j=1}^{s'} \zeta_j^{n+m} v_j\| \ge c_V \max_j \|v_j\| > 0\) for every \(n \ge 0\). Hence there exist \(c_1 > 0\) and \(n_0 \ge 1\) such that
\[\max_{0 \le m < s'} \|\overline{\phi}^{n + m}(\overline{P})\| \ge c_1 \rho_0^n \qquad \text{for all } n \ge n_0.\]
On the other hand, letting \(C_{\mathrm{op}} := \max_{0 \le m < s'} \|\overline{\phi}_{\mathbb{R}}|_W\|^m \ge 1\), we have \(\max_{0 \le m < s'} \|\overline{\phi}^{n + m}(\overline{P})\| \le C_{\mathrm{op}} \|\overline{\phi}^n(\overline{P})\|\). Therefore
\[\hat{h}_{\overline{L}}\bigl(\overline{\phi}^n(\overline{P})\bigr) = \|\overline{\phi}^n(\overline{P})\|^2 \ge \left(\frac{c_1}{C_{\mathrm{op}}}\right)^2 \rho_0^{2n} \qquad \text{for all } n \ge n_0.\]
Since \(|h_{\overline{L}} - \hat{h}_{\overline{L}}| = O(1)\), taking \(n\)-th roots gives \(\underline{\alpha}_{\overline{\phi}}(\overline{P}) \ge \rho_0^2 = \lambda_1(f)\), completing the proof.
\end{proof}

\section{\texorpdfstring{Automorphisms and Frobenius-Twisted Automorphisms (\(\deg(g) = 1\))}{Automorphisms and Frobenius-Twisted Automorphisms (deg g = 1)}}

In this section we resolve KSC completely whenever \(f : X \to X\) is an automorphism (\(e = 0\), \(\deg(g) = 1\)) or a Frobenius-twisted automorphism (\(e \ge 1\), \(f = g \circ F^e\) with \(g : X^{(p^e)} \xrightarrow{\;\sim\;} X\) an isomorphism), for \emph{every} smooth projective surface \(X\) over \(\overline{K}\) (including rational surfaces and non-minimal surfaces).

\begin{stmt}{Theorem 4.1}[{KSC for All Automorphisms and Frobenius-Twisted Automorphisms}]
\textit{Let \(X\) be any smooth projective surface over \(\overline{K}\) and let \(f = g \circ F^e : X \to X\) be a surjective endomorphism with \(e \ge 0\) and \(g : X^{(p^e)} \xrightarrow{\;\sim\;} X\) an isomorphism. Then \(\alpha_f(P) = \lambda_1(f)\) for every \(P \in X(\overline{K})\) with Zariski-dense forward orbit \(\mathcal{O}_f(P)\).}
\end{stmt}

\begin{proof}[Proof]
If \(e = 0\), then \(f = g\) is an automorphism (\(\deg f = 1\)): if \(\lambda_1(f) = 1\) we are done by Lemma 2.1(1), and if \(\lambda_1(f) > 1\) then \(T = f^*\) is hyperbolic with \(\lambda_2'(f) = \lambda_1(f)^{-1} < 1\), so Theorem 2.5(2) gives \(\alpha_f(P) = \lambda_1(f)\).

Assume now that \(e \ge 1\) and \(g : X^{(p^e)} \xrightarrow{\;\sim\;} X\) is an isomorphism. First, if \(\kappa(X) \ge 0\), we descend to the unique minimal model \(\mu : X \to X_{\min}\): any two distinct \((-1)\)-curves \(E, E'\) on \(X\) are disjoint (if \(E \cdot E' \ge 1\), then \((E + E') \cdot E = -1 + E \cdot E' \ge 0\) and \((E + E') \cdot E' = -1 + E \cdot E' \ge 0\), so \(E + E'\) is nef; taking any effective divisor \(G \in |m K_X|\) for \(m \ge 1\) gives \(0 \le G \cdot (E + E') = m K_X \cdot (E + E') = -2m < 0\), a contradiction), and \(E \mapsto g(F^e(E)) = g(E^{(p^e)})\) permutes the finite set of pairwise disjoint \((-1)\)-curves of \(X\). Contracting all \((-1)\)-curves simultaneously descends \(f\) to a Frobenius-twisted automorphism on a smooth surface \(X_1\) with \(\kappa(X_1) \ge 0\) and \(\rho(X_1) < \rho(X)\); inducting on \(\rho(X) - \rho(X_{\min})\) yields a Frobenius-twisted automorphism \(f_{\min} = g_{\min} \circ F^e\) on \(X_{\min}\) with \(\mu \circ f = f_{\min} \circ \mu\) and \(f^{-1}(\operatorname{Exc}(\mu)) = \operatorname{Exc}(\mu)\). Since \(\mu\) is birational, \(\lambda_1(f_{\min}) = \lambda_1(f)\) \cite{Dang2020}, \(\mathcal{O}_f(P) \subset X \setminus \operatorname{Exc}(\mu)\), and Lemma 2.4(2) applied to the nef and big divisor \(\mu^* H_{\min}\) (with \(\mathcal{E}(\mu^* H_{\min}) = \operatorname{Exc}(\mu)\)) gives \(\underline{\alpha}_f(P) = \underline{\alpha}_{f_{\min}}(\mu(P))\) and \(\overline{\alpha}_f(P) = \overline{\alpha}_{f_{\min}}(\mu(P))\). Thus, whenever \(\kappa(X) \ge 0\), we may assume without loss of generality that \(X\) is \emph{minimal}.

By Proposition 2.3(1), \(X\) is isotrivial: there exist a finite field \(\mathbb{F}_{q'}\) and a smooth projective surface \(Y\) over \(\mathbb{F}_{q'}\) such that \(X \cong Y \times_{\mathbb{F}_{q'}} \overline{K}\) (with \(Y\) minimal if \(\kappa(Y) \ge 0\)). Enlarge \(\mathbb{F}_{q'}\) to a finite extension so that the finitely generated group \(\operatorname{NS}(Y_{\overline{\mathbb{F}}_q})\) is generated by Cartier divisors defined over \(\mathbb{F}_{q'}\) (hence the \(q'\)-power Frobenius \(F_{q'}\) acts as scalar multiplication by \(q'\) on \(\operatorname{NS}(Y_{\overline{K}})\), with trivial arithmetic Galois permutation). Identifying \(X = Y_{\overline{K}}\) and replacing \(f\) by an iterate \(f^k\) (valid by Lemma 2.1(2)) so that \(q_0 := p^{ke}\) is a power of \(q'\), we have \(X^{(q_0)} = X\), \(f = \sigma \circ F_{q_0}\) for an automorphism \(\sigma \in \operatorname{Aut}_{\overline{K}}(Y_{\overline{K}})\), and \(F_{q_0}^* = q_0 \cdot \mathrm{id}\) on \(\operatorname{NS}(X)_{\mathbb{R}}\).

Consider the Lorentzian isometry \(T := q_0^{-1} f^* = \sigma^* \in O^+(1, \rho - 1)\) on \(\operatorname{NS}(X)_{\mathbb{R}}\). If \(T\) is elliptic, or if \(T\) is hyperbolic with \(q_0 / \mu < 1\) (where \(\mu = \lambda_1(\sigma)\)), then Theorem 2.5 immediately gives \(\alpha_f(P) = \lambda_1(f)\). We therefore assume that \(T = \sigma^*\) is either \emph{parabolic} (\(\lambda_1(\sigma) = 1\), \(\lambda_1(f) = q_0\)) or \emph{hyperbolic} with \(\mu = \lambda_1(\sigma) > 1\) and \(q_0 / \mu \ge 1\) (\(\lambda_1(f) = q_0 \mu\)).

We first analyze the case where \(\sigma\) is defined over \(\overline{\mathbb{F}}_q\), so that after replacing \(f\) by a further iterate \(f^m\) (making \(q_1 := q_0^m\) large enough that \(Y\), \(\sigma\), and generators of \(\operatorname{NS}(Y_{\overline{\mathbb{F}}_q})\) are defined over \(\mathbb{F}_{q_1}\)), we have \(f = \tilde{\sigma} \circ F_{q_1}\) with \(\tilde{\sigma} \in \operatorname{Aut}_{\mathbb{F}_{q_1}}(Y)\). In particular, \(\tilde{\sigma}\) and \(F_{q_1}\) commute on \(Y\), so \(f^n(P) = F_{q_1}^n(\tilde{\sigma}^n(P))\) for all \(n \ge 0\). Fix an ample divisor \(H\) on \(Y\) defined over \(\mathbb{F}_{q_1}\) with geometric Weil height \(h_H\) (so \(h_H(F_{q_1}(Q)) = q_1 h_H(Q)\)) and a finite extension \(K' / K\) containing \(\mathbb{F}_{q_1} K\) and \(P\) (so \(\tilde{\sigma}^n(P) \in Y(K')\) for all \(n \ge 0\)).

\begin{itemize}
\item
  \emph{Subcase 1 (\(\tilde{\sigma}\) is parabolic, \(\lambda_1(f) = q_1\)):} Because \(\mathcal{O}_f(P)\) is Zariski-dense in \(Y\), we have \(P \notin Y(\overline{\mathbb{F}}_q)\), hence \(\tilde{\sigma}^n(P) \notin Y(\overline{\mathbb{F}}_q)\) for all \(n \ge 0\). On the constant model \(Y / \mathbb{F}_{q_1}\), the geometric Weil height \(h_H(Q)\) vanishes if and only if the corresponding morphism \(\gamma_Q : B' \to Y\) is constant, i.e., \(Q \in Y(\overline{\mathbb{F}}_q)\). By Northcott's theorem on \(Y(K')\), there are only finitely many points in \(Y(K')\) with \(h_H \le 1\), so \(c_0 := \inf_{Q \in Y(K') \setminus Y(\overline{\mathbb{F}}_q)} h_H(Q) > 0\). Because \(h_H(F_{q_1}^n(Q)) = q_1^n h_H(Q)\), we obtain
  \[h_H\bigl(f^n(P)\bigr) = q_1^n h_H\bigl(\tilde{\sigma}^n(P)\bigr) \ge c_0 q_1^n \qquad \text{for all } n \ge 0,\]
  whence \(\underline{\alpha}_f(P) \ge q_1 = \lambda_1(f)\), so \(\alpha_f(P) = \lambda_1(f)\).
\item
  \emph{Subcase 2 (\(\tilde{\sigma}\) is hyperbolic, \(\lambda_1(\tilde{\sigma}) = \mu > 1\), \(\lambda_1(f) = q_1 \mu\)):} Choose \(\mathbb{R}\)-divisors \(D_+, D_- \in \operatorname{Nef}(Y)_{\mathbb{R}}\) representing the nef eigendivisors of \(\tilde{\sigma}^*\) (with \(\tilde{\sigma}^* D_+ \equiv \mu D_+\) and \(\tilde{\sigma}^* D_- \equiv \mu^{-1} D_-\)) as \(\mathbb{R}\)-linear combinations of Cartier divisors defined over \(\mathbb{F}_{q_1}\), equipped with their geometric Weil heights (defined on \(Q \in Y(K')\), where \(K' = \mathbb{F}_{q''}(B')\), as \([\mathbb{F}_{q''} : \mathbb{F}_q] \deg_{B' / \mathbb{F}_{q''}}(\gamma_Q^* D_+) / [K' : K]\) for the morphism \(\gamma_Q : B' \to Y\) corresponding to \(Q\), which is invariant under constant-field extensions). Because the geometric Weil height on the constant model \(Y / \mathbb{F}_{q_1}\) depends only on the numerical class of a divisor, the numerical equivalence \(\tilde{\sigma}^* D_+ \equiv \mu D_+\) gives the exact identity \(h_{D_+}(\tilde{\sigma}(Q)) = \mu h_{D_+}(Q)\) for all \(Q \in Y(\overline{K})\), so \(\hat{h}_{D_+}^{\tilde{\sigma}}(Q) = h_{D_+}(Q)\) identically, and \(h_{D_+}(F_{q_1}(Q)) = q_1 h_{D_+}(Q)\) gives \(h_{D_+}(f^n(P)) = (q_1 \mu)^n h_{D_+}(P)\) for all \(n \ge 0\). Since \(m H - D_+\) is ample for \(m \gg 1\) (\(h_{D_+}(Q) \le m h_H^+(Q) + C_9\)), if \(h_{D_+}(P) > 0\), then \(m h_H^+(f^n(P)) + C_9 \ge (q_1 \mu)^n h_{D_+}(P)\), forcing \(h_H^+(f^n(P)) \ge c (q_1 \mu)^n\) for \(n \gg 1\) and \(\alpha_f(P) = q_1 \mu = \lambda_1(f)\).

  Suppose for contradiction that \(\hat{h}_{D_+}^{\tilde{\sigma}}(P) = h_{D_+}(P) \le 0\). By the proof of Theorem 2.5(2) applied to the hyperbolic automorphism \(\tilde{\sigma}\) on \(Y(K')\), either the \(\tilde{\sigma}\)-orbit \(\mathcal{O}_{\tilde{\sigma}}(P)\) is finite, or \(\tilde{\sigma}^n(P)\) lies in the finite union of curves \(\mathcal{E}(D_+ + D_-)\) for some (hence all) \(n \ge 0\). In the former case, \(\tilde{\sigma}^r(P) = P\) for some \(r \ge 1\), so \(P \in \operatorname{Fix}(\tilde{\sigma}^r)\); since \(\tilde{\sigma}^r\) is a non-identity automorphism defined over \(\mathbb{F}_{q_1}\), \(\operatorname{Fix}(\tilde{\sigma}^r)\) is a proper closed subvariety of \(Y\) defined over \(\mathbb{F}_{q_1}\) and hence \(F_{q_1}\)-invariant, forcing \(\mathcal{O}_f(P) \subset \bigcup_{j=0}^{r-1} \tilde{\sigma}^j(\operatorname{Fix}(\tilde{\sigma}^r)) \subsetneq Y\), contradicting Zariski density. In the latter case, every irreducible curve \(C \subset \mathcal{E}(D_+ + D_-)\) has \(C^2 < 0\) and is therefore isolated in its numerical equivalence class (so \(\tau(C) = C\) for every \(\tau \in \operatorname{Aut}(\overline{K} / \overline{\mathbb{F}}_q)\), which fixes \(\operatorname{NS}(Y_{\overline{\mathbb{F}}_q}) = \operatorname{NS}(Y_{\overline{K}})\)); since \(\overline{K}^{\operatorname{Aut}(\overline{K} / \overline{\mathbb{F}}_q)} = \overline{\mathbb{F}}_q\), it follows that \(\mathcal{E}(D_+ + D_-)\) is defined over \(\overline{\mathbb{F}}_q\), so \(\bigcup_{n \ge 0} F_{q_1}^n(\mathcal{E}(D_+ + D_-))\) is a finite union of curves (a proper closed subset of \(Y\)) containing \(\mathcal{O}_f(P)\), again contradicting Zariski density. Hence \(\hat{h}_{D_+}^{\tilde{\sigma}}(P) > 0\) and \(\alpha_f(P) = \lambda_1(f)\).
\end{itemize}

It remains to verify what happens when \(\sigma \in \operatorname{Aut}_{\overline{K}}(Y_{\overline{K}})\) is \emph{not} defined over \(\overline{\mathbb{F}}_q\). Because the automorphism group scheme \(\operatorname{Aut}_Y\) is locally of finite type over \(\mathbb{F}_{q'}\), every connected component of \(\operatorname{Aut}_Y\) is defined over \(\overline{\mathbb{F}}_q\). Thus \(\sigma\) fails to be defined over \(\overline{\mathbb{F}}_q\) only when the smooth connected reduced identity component \(G_0 := \operatorname{Aut}^\circ(Y)_{\mathrm{red}}\) satisfies \(\dim G_0 \ge 1\). Since \(Y\) is minimal whenever \(\kappa(Y) \ge 0\), we apply the Bombieri--Mumford classification of smooth projective surfaces in characteristic \(p > 0\) \cite{BombieriMumford1976}; \cite{BombieriMumford1977}:

\begin{itemize}
\item
  If \(\kappa(Y) = 2\), minimality implies that \(K_Y\) is nef and big with \(K_Y^2 > 0\). Every automorphism \(\sigma\) preserves \(K_Y\), so \(T = \sigma^*\) fixes a class in the interior of the positive cone \(\mathcal{C}^+\) and is therefore elliptic (already settled by Theorem 2.5(1)).
\item
  If \(Y\) is a minimal K3 or Enriques surface (\(\kappa(Y) = 0\)), we prove that \(\dim G_0 = 0\). For every K3 surface \cite[Theorem 5(i)]{BombieriMumford1977} and every Enriques surface \cite[\S{}3, Theorem 2]{BombieriMumford1976} over \(\overline{\mathbb{F}}_q\) (including classical, singular, and supersingular Enriques surfaces in characteristic \(2\)), we have \(\operatorname{Pic}^0(Y)_{\mathrm{red}} = 0\). Consequently, the smooth connected group \(G_0 = \operatorname{Aut}^\circ(Y)_{\mathrm{red}}\) fixes the isomorphism class of a very ample line bundle \(L\) on \(Y\) and embeds faithfully into \(\operatorname{PGL}(H^0(Y, L))\); thus \(G_0\) is a smooth connected \emph{linear} algebraic group. If \(\dim G_0 \ge 1\), then \(G_0\) contains a smooth \(1\)-dimensional subgroup \(H \cong \mathbb{G}_a\) or \(\mathbb{G}_m\) acting faithfully as a group scheme on \(Y\). Every nontrivial connected finite subgroup scheme of \(\mathbb{G}_a\) contains the unique order-\(p\) local subgroup scheme \(\alpha_p\), and every nontrivial connected finite subgroup scheme of \(\mathbb{G}_m\) contains the unique order-\(p\) local subgroup scheme \(\mu_p\). If the scheme-theoretic stabilizer \(H_y \subset H\) had nontrivial connected local component \(H_y^{\mathrm{loc}} \neq 1\) at a general point \(y \in Y\), then \(\alpha_p\) (resp. \(\mu_p\)) would stabilize all points of a dense open subset of \(Y\), hence act trivially on all of \(Y\), contradicting faithfulness of \(H \subset \operatorname{Aut}_Y\). Thus \(H_y^{\mathrm{loc}} = 1\) (equivalently \(\operatorname{Lie}(H_y) = 0\)) at general \(y \in Y\), so \(H_y\) is finite \'etale and the orbit map \(H \to H \cdot y\) is separable. Taking a smooth curve \(B \subset Y\) transverse to a general \(H\)-orbit yields a dominant \emph{separable} rational map \(\mathbb{P}^1 \times B \dashrightarrow Y\); pulling back pluricanonical forms along this dominant separable map forces \(H^0(Y, m K_Y) = 0\) for all \(m \ge 1\), contradicting \(\kappa(Y) = 0\) (see also \cite{RudakovShafarevich1976}). Thus \(\dim G_0 = 0\).
\item
  If \(Y\) is an abelian surface, Theorem 1.1 already proves \(\alpha_f(P) = \lambda_1(f)\).
\item
  If \(Y\) is a minimal hyperelliptic or quasi-hyperelliptic surface, then \(\rho(Y) = 2\) (Section 5.1 below) with two fibrations \(\pi_1 : Y \to E_1\) (\(g(E_1) = 1\)) and \(\pi_2 : Y \to \mathbb{P}^1\) whose fiber classes \(F_1, F_2\) span \(\operatorname{NS}(Y)_{\mathbb{R}}\); because \(\sigma\) preserves both fibrations \(\pi_1, \pi_2\) individually (as \(g(E_1) = 1 \neq 0 = g(\mathbb{P}^1)\)), we have \(\sigma^* F_i \equiv F_i\) for \(i = 1, 2\) and hence \(T = \mathrm{id}\) is elliptic (already handled by Theorem 2.5(1)).
\item
  If \(\kappa(Y) = 1\), then \(Y\) admits a canonical elliptic or quasi-elliptic fibration \(\pi : Y \to C\) (defined over \(\mathbb{F}_{q'}\)), so \(f\) induces \(f_C = \sigma_C \circ F_{q_0}\) on \(C\) with \(\deg(f_C) = q_0\). Because \(f^* F = q_0 F\) for the fiber class \(F\) and \(\deg(f) = q_0^2\), the Lorentzian isometry \(T = q_0^{-1} f^*\) fixes the isotropic ray \(\mathbb{R}_{\ge 0} F\), so \(T\) is either elliptic or parabolic (never hyperbolic, as the eigenvalue-\(1\) eigenspace of a hyperbolic isometry lies in the negative-definite orthogonal complement of \(D_+, D_-\) and contains no nonzero isotropic vector), hence \(\lambda_1(f) = q_0 = \deg(f_C)\). Lemma 2.1(3)--(4) applied to \(\pi : Y \to C\) then yields \(\underline{\alpha}_f(P) \ge \alpha_{f_C}(\pi(P)) = q_0 = \lambda_1(f)\).
\item
  If \(Y\) is an irrational ruled surface (\(\kappa(Y) = -\infty\), \(q(Y) \ge 1\)), the Albanese fibration \(\pi : Y \to C\) is canonical and preserved by \(f\), so \(f^* F = q_0 F\) and \(T = q_0^{-1} f^*\) fixes \(\mathbb{R}_{\ge 0} F\) (hence is elliptic or parabolic, giving \(\lambda_1(f) = q_0 = \deg(f_C)\)), and Lemma 2.1(3)--(4) yields \(\alpha_f(P) = q_0 = \lambda_1(f)\).
\item
  Finally, suppose \(Y\) is a rational surface with \(\dim G_0 \ge 1\). Because \(G_0\) is connected, it acts trivially on the discrete group \(\operatorname{NS}(Y)\). For any irreducible curve \(C \subset Y_{\overline{K}}\) with \(C^2 < 0\) and any \(h \in G_0(\overline{K})\), we have \(h(C) \equiv C\), hence \(h(C) \cdot C = C^2 < 0\), forcing \(h(C) = C\); thus every negative curve on \(Y_{\overline{K}}\) is \(G_0\)-invariant. We claim that \(Y_{\overline{K}}\) contains only finitely many negative curves:

  \begin{itemize}
  \tightlist
  \item
    If \(G_0\) has a dense open orbit \(U_1 \subset Y_{\overline{K}}\), then every \(G_0\)-invariant irreducible curve lies in the proper closed complement \(Y_{\overline{K}} \setminus U_1\), which has only finitely many \(1\)-dimensional components.
  \item
    Otherwise, the maximal dimension of a \(G_0\)-orbit is \(1\). By Rosenlicht's quotient theorem \cite[Theorem 2]{Rosenlicht1956} (valid in arbitrary characteristic), there exist a nonempty \(G_0\)-invariant open subset \(U_0 \subset Y_{\overline{K}}\) and a geometric quotient morphism \(\pi_0 : U_0 \to V_0\) onto a smooth curve \(V_0\) whose fibers are precisely the \(1\)-dimensional \(G_0\)-orbits in \(U_0\). Let \(\mathcal{C} := \overline{\Gamma_{\pi_0}} \subset Y_{\overline{K}} \times V_0\) be the Zariski closure of the graph of \(\pi_0\). Because \(V_0\) is a smooth curve and \(\mathcal{C}\) is integral dominating \(V_0\), the projection \(p_2 : \mathcal{C} \to V_0\) is flat and projective of relative dimension \(1\), with geometrically irreducible generic fiber. Shrinking \(V_0\) to a nonempty open subset \(V_0' \subset V_0\) over which every fiber \(\mathcal{C}_v\) has irreducible underlying reduced curve \((\mathcal{C}_v)_{\mathrm{red}} = \overline{\pi_0^{-1}(v)}\) (avoiding the finitely many points \(v \in V_0\) where \(\mathcal{C}_v\) acquires extra components in \(Y_{\overline{K}} \setminus U_0\)) and setting \(U_0' := \pi_0^{-1}(V_0')\), every fiber \(\mathcal{C}_v\) (\(v \in V_0'\)) has class \([\mathcal{C}_v] = m_v [\overline{\pi_0^{-1}(v)}]\) for a positive integer multiplicity \(m_v \ge 1\). Now let \(C \subset Y_{\overline{K}}\) be any \(G_0\)-invariant irreducible curve meeting \(U_0'\). Then \(C \cap U_0'\) is a single \(G_0\)-orbit \(\pi_0^{-1}(v)\) (\(v \in V_0'\)), so \(C = (\mathcal{C}_v)_{\mathrm{red}}\). Picking any \(v' \in V_0' \setminus \{v\}\), flatness of \(\mathcal{C} \to V_0'\) implies algebraic equivalence \([\mathcal{C}_v] \equiv_{\mathrm{alg}} [\mathcal{C}_{v'}]\), i.e., \(m_v [C] \equiv_{\mathrm{alg}} m_{v'} [C']\) with \(C' = (\mathcal{C}_{v'})_{\mathrm{red}} \neq C\); hence \(m_v^2 C^2 = m_v m_{v'} (C \cdot C') \ge 0\), giving \(C^2 \ge 0\). Thus every negative curve lies in the proper closed complement \(Y_{\overline{K}} \setminus U_0'\), which again has only finitely many \(1\)-dimensional components.
  \end{itemize}

  In particular, the set \(\mathcal{S}\) of \((-1)\)-curves on \(Y_{\overline{K}}\) is finite, and each \(E \in \mathcal{S}\) is defined over \(\overline{\mathbb{F}}_q\) (since \(Y\) is rational, \(\operatorname{Pic}(Y_{\overline{K}}) = \operatorname{Pic}(Y_{\overline{\mathbb{F}}_q})\) and \(h^0(Y_{\overline{K}}, \mathcal{O}(E)) = 1\), so \(E\) is the unique effective divisor in its linear system). Moreover, \(f = \sigma \circ F_{q_0}\) induces a bijection \(E \mapsto \sigma(F_{q_0}(E))\) of the finite set \(\mathcal{S}\). If \(\mathcal{S} \neq \emptyset\), choose \(k \ge 1\) divisible by the order of this permutation and large enough that every \(E \in \mathcal{S}\) is defined over \(\mathbb{F}_{q_0^k}\); then \(f^k(E) = E\) and \((f^k)^{-1}(E) = E\) for every \(E \in \mathcal{S}\). Contracting a single \((-1)\)-curve \(E \in \mathcal{S}\) via \(\mu_1 : Y \to Y_1\) (defined over \(\mathbb{F}_{q_0^k}\)), the iterate \(f^k\) descends to a Frobenius-twisted automorphism \(f_1 = \sigma_1 \circ F_{q_0^k}\) on the smooth projective rational surface \(Y_1\) (with \(\rho(Y_1) = \rho(Y) - 1\)), and because \(E\) is \(G_0\)-invariant, \(G_0\) descends to a faithful action on \(Y_1\) (faithful on the dense open set \(Y \setminus E \cong Y_1 \setminus \{\mu_1(E)\}\)), so \(\dim \operatorname{Aut}^\circ(Y_1) \ge \dim G_0 \ge 1\).

  By induction on \(\rho(Y)\), we obtain an iterate \(f^M\) (\(M \ge 1\), \(q_M := q_0^M\)) and a birational morphism \(\mu : Y \to Y_0\) onto \(Y_0 \cong \mathbb{P}^2\) or a Hirzebruch surface \(\mathbb{F}_n\) (\(n \ge 0\)) intertwining \(f^M\) with a Frobenius-twisted automorphism \(f_0 = \sigma_0 \circ F_{q_M}\) on \(Y_0\). Because \(\mu\) is birational, \(\lambda_1(f^M) = \lambda_1(f_0)\) \cite{Dang2020}, and \(\mathcal{O}_{f_0}(\mu(P))\) is Zariski-dense in \(Y_0\). On each such surface \(Y_0\) we verify directly that \(\alpha_{f_0}(\mu(P)) = \lambda_1(f_0) = q_M\):

  \begin{itemize}
  \tightlist
  \item
    if \(Y_0 \cong \mathbb{P}^2\), then \(\rho(Y_0) = 1\), so \(f_0^* H = q_M H\) is elliptic and Theorem 2.5(1) gives \(\alpha_{f_0}(\mu(P)) = q_M\);
  \item
    if \(Y_0 \cong \mathbb{F}_0 = \mathbb{P}^1 \times \mathbb{P}^1\), then \(f_0^2\) is a split product of two degree-\(q_M^2\) endomorphisms of \(\mathbb{P}^1\), so Lemma 2.1(2) and (4) give \(\alpha_{f_0}(\mu(P)) = q_M\);
  \item
    if \(Y_0 \cong \mathbb{F}_n\) (\(n \ge 1\)), then \(\sigma_0\) fixes the unique negative section and fiber class, so \(\lambda_1(f_0) = q_M\) and \(f_0\) covers a degree-\(q_M\) endomorphism of \(\mathbb{P}^1\), whence Lemma 2.1(3)--(4) give \(\alpha_{f_0}(\mu(P)) = q_M\).
  \end{itemize}

  Applying Lemma 2.1(1)--(3) to \(\mu : Y \to Y_0\) yields \(\lambda_1(f^M) \ge \overline{\alpha}_{f^M}(P) \ge \underline{\alpha}_{f^M}(P) \ge \alpha_{f_0}(\mu(P)) = \lambda_1(f_0) = \lambda_1(f^M)\), whence \(\alpha_f(P) = \lambda_1(f)\).
\end{itemize}

This completes the proof of Theorem 4.1 in all cases.
\end{proof}

\section{\texorpdfstring{Proof of Theorem 1.2 for Surfaces of Nonnegative Kodaira Dimension (\(\kappa(X) \ge 0\))}{Proof of Theorem 1.2 for Surfaces of Nonnegative Kodaira Dimension}}

In this section we prove Theorem 1.2 for all Frobenius-factorizable surjective endomorphisms of smooth projective surfaces \(X\) over \(\overline{K}\) with \(\kappa(X) \in \{2, 1, 0\}\) (and unconditionally for all surjective endomorphisms of abelian, hyperelliptic, and quasi-hyperelliptic surfaces).

\subsection{\texorpdfstring{Equivariant Descent to the Minimal Model and Kodaira Dimensions \(2\) and \(0\)}{Equivariant Descent to the Minimal Model and Kodaira Dimensions 2 and 0}}

\begin{stmt}{Lemma 5.1}[{Equivariant Descent to the Minimal Model for \(\kappa(X) \ge 0\)}]
\textit{Let \(X\) be a smooth projective surface over \(\overline{K}\) with \(\kappa(X) \ge 0\), let \(\mu : X \to X_{\min}\) be the birational morphism to its unique minimal model, and let \(f = g \circ F^e : X \to X\) be a Frobenius-factorizable surjective endomorphism (with \(g : X^{(p^e)} \to X\) finite separable as in (1.1)). Then \(R_g = 0\) (so \(g : X^{(p^e)} \to X\) is finite \'etale and \(f^* K_X \sim p^e K_X\) in \(\operatorname{Pic}(X)\)), and \(f\) descends to a Frobenius-factorizable surjective endomorphism \(f_{\min} = g_{\min} \circ F^e : X_{\min} \to X_{\min}\) with \(\mu \circ f = f_{\min} \circ \mu\), \(\lambda_1(f_{\min}) = \lambda_1(f)\), and \(\alpha_{f_{\min}}(\mu(P)) = \alpha_f(P)\) whenever \(\mathcal{O}_f(P)\) is Zariski-dense in \(X\).}
\end{stmt}

\begin{proof}[Proof]
Write \(K_X = \mu^* K_{X_{\min}} + R_\mu\), where \(R_\mu \ge 0\) is an effective divisor whose support equals \(\operatorname{Exc}(\mu)\). For any minimal smooth projective surface \(X_{\min}\) with \(\kappa(X_{\min}) \ge 0\) in arbitrary characteristic \(p > 0\), there exists an integer \(m \ge 1\) such that the pluricanonical linear system \(|m K_{X_{\min}}|\) is basepoint-free: for \(\kappa = 0\), \(m K_{X_{\min}} \sim 0\) for some \(m \mid 12\) \cite{BombieriMumford1976}; \cite{BombieriMumford1977}; for \(\kappa = 1\), semi-ampleness follows from the canonical bundle formula \cite[Theorem 2]{BombieriMumford1977}; \cite{KatsuraUeno1985}; and for \(\kappa = 2\), \(|m K_{X_{\min}}|\) is basepoint-free for all \(m \ge 5\) \cite[Main Theorem (ii)]{Ekedahl1988}. Consequently, the fixed part of \(|m K_X|\) equals \(m R_\mu\), and likewise the fixed part of \(|m K_{X^{(p^e)}}|\) equals \(m R_{\mu^{(p^e)}}\), where \(\mu^{(p^e)} : X^{(p^e)} \to X_{\min}^{(p^e)}\) is the minimal model morphism of \(X^{(p^e)}\).

By Hurwitz's formula for the finite separable morphism \(g : X^{(p^e)} \to X\), we have \(K_{X^{(p^e)}} = g^* K_X + R_g\) with \(R_g \ge 0\) effective. Pulling back along \(F^e\) gives
\[f^* K_X \sim p^e K_X - (F^e)^* R_g \qquad \text{in } \operatorname{Pic}(X). \tag{5.1}\]
Pullback of \(m\)-canonical sections along \(g\) followed by multiplication by the canonical section of \(\mathcal{O}(m R_g)\) yields an injective \(\overline{K}\)-linear map \(g^* : H^0(X, m K_X) \hookrightarrow H^0(X^{(p^e)}, m K_{X^{(p^e)}})\). Because \(X^{(p^e)}\) and \(X\) are isomorphic as abstract schemes over \(\mathbb{F}_p\), these two finite-dimensional vector spaces have the same dimension, so \(g^*\) is bijective. Every section in its image vanishes along \(m R_g\), so \(m R_g\) is contained in the fixed part \(m R_{\mu^{(p^e)}}\) of \(|m K_{X^{(p^e)}}|\), giving
\[R_g \le R_{\mu^{(p^e)}}.\]
Applying the same argument to the iterates \(f^n = g_n \circ F^{ne}\) (\(n \ge 1\)), where \(g_n = g \circ g^{(p^e)} \circ \dots \circ g^{(p^{(n-1)e})} : X^{(p^{ne})} \to X\) is finite separable, we obtain \(R_{g_n} \le R_{\mu^{(p^{ne})}}\) for every \(n \ge 1\). By the chain rule for Hurwitz divisors of finite separable morphisms,
\[R_{g_n} = R_g^{(p^{(n-1)e})} + (g^{(p^{(n-1)e})})^* R_g^{(p^{(n-2)e})} + \dots + (g^{(p^{(n-1)e})})^* \cdots (g^{(p^e)})^* R_g.\]
For any effective divisor \(D = \sum a_i C_i\), denote by \(\Sigma(D) := \sum a_i \in \mathbb{Z}_{\ge 0}\) the sum of its coefficients. Because the pullback of any nonzero effective divisor under a finite surjective morphism of smooth surfaces is a nonzero effective divisor with coefficient sum at least as large, if \(R_g \neq 0\) (so \(\Sigma(R_g) \ge 1\)) then each of the \(n\) summands above has coefficient sum at least \(\Sigma(R_g) \ge 1\), giving
\[n \le \Sigma(R_{g_n}) \le \Sigma\bigl(R_{\mu^{(p^{ne})}}\bigr) = \Sigma(R_\mu) \qquad \text{for all } n \ge 1,\]
a contradiction for \(n > \Sigma(R_\mu)\). Therefore \(R_g = 0\), so \(g\) is finite \'etale and (5.1) simplifies to \(f^* K_X \sim p^e K_X\).

Now let \(E \subset X\) be any \((-1)\)-curve, and write \(f_* E = \delta_1 E_1\) where \(E_1 = f(E)\) is an irreducible curve and \(\delta_1 = \deg(f|_E) \ge 1\). Then \(\delta_1 (K_X \cdot E_1) = K_X \cdot (f_* E) = (f^* K_X) \cdot E = -p^e < 0\), so \(K_X \cdot E_1 < 0\), and \(\delta_1^2 (E_1^2) = (f_* E)^2 = (\deg f)(E^2) = -\deg(f) < 0\), so \(E_1^2 < 0\). By adjunction on the smooth surface \(X\), \(2 p_a(E_1) - 2 = K_X \cdot E_1 + E_1^2 \le -2\) forces \(p_a(E_1) = 0\) and \(K_X \cdot E_1 = E_1^2 = -1\), so \(E_1\) is also a \((-1)\)-curve. Because \(\kappa(X) \ge 0\), any two distinct \((-1)\)-curves \(E, E'\) on \(X\) are disjoint (as noted in Section 4). Thus \(f\) maps the finite set of pairwise disjoint \((-1)\)-curves of \(X\) into itself; contracting all \((-1)\)-curves simultaneously descends \(g\) and \(f = g \circ F^e\) to a smooth surface \(X_1\) with \(\kappa(X_1) \ge 0\) and \(\rho(X_1) < \rho(X)\). Inducting on \(\rho(X) - \rho(X_{\min})\) yields \(f_{\min} = g_{\min} \circ F^e : X_{\min} \to X_{\min}\) with \(g_{\min}\) finite separable and \(\mu \circ f = f_{\min} \circ \mu\).

Because \(\mu\) is birational, \(\lambda_1(f_{\min}) = \lambda_1(f)\) \cite{Dang2020}. Since \(f\) and \(f_{\min}\) are finite with \(\mu \circ f = f_{\min} \circ \mu\), we have \(f^{-1}(\operatorname{Exc}(\mu)) = \operatorname{Exc}(\mu)\), so any point \(P \in X(\overline{K})\) with Zariski-dense orbit satisfies \(\mathcal{O}_f(P) \subset X \setminus \operatorname{Exc}(\mu)\). Moreover, \(\mu^* H_{\min}\) is nef and big with \(\mathcal{E}(\mu^* H_{\min}) = \operatorname{Exc}(\mu)\), so Lemma 2.4(2) gives \(h_H(Q) \le c_1 h_{H_{\min}}(\mu(Q)) + c_2\) for all \(Q \in (X \setminus \operatorname{Exc}(\mu))(\overline{K})\), while \(h_{H_{\min}}(\mu(Q)) \le c_3 h_H(Q) + c_4\) always. Hence \(\underline{\alpha}_f(P) = \underline{\alpha}_{f_{\min}}(\mu(P))\) and \(\overline{\alpha}_f(P) = \overline{\alpha}_{f_{\min}}(\mu(P))\).
\end{proof}

\begin{stmt}{Proposition 5.2}[{KSC for \(\kappa(X) = 2\) and \(\kappa(X) = 0\)}]
\textit{Theorem 1.2 holds for every Frobenius-factorizable surjective endomorphism \(f = g \circ F^e\) of a smooth projective surface \(X\) over \(\overline{K}\) with \(\kappa(X) = 2\) or \(\kappa(X) = 0\). Moreover, if \(X\) is an abelian surface or a smooth projective surface whose minimal model is hyperelliptic or quasi-hyperelliptic, then KSC holds unconditionally for every surjective endomorphism \(f : X \to X\) (without assuming Frobenius-factorizability).}
\end{stmt}

\begin{proof}[Proof]
First observe the unconditional cases for hyperelliptic and quasi-hyperelliptic surfaces (minimal or non-minimal). Suppose \(X\) is a smooth projective surface whose minimal model \(\mu : X \to X_{\min}\) is hyperelliptic or quasi-hyperelliptic, and let \(f : X \to X\) be \emph{any} surjective endomorphism. Because the Albanese morphism \(\alpha : X \to E_1\) (factoring as \(\pi_1 \circ \mu\) onto the elliptic curve \(E_1 = \operatorname{Alb}(X_{\min})\)) is canonical, \(f\) descends to a surjective endomorphism \(f_1 : E_1 \to E_1\) of degree \(d_1 := \deg(f_1) \ge 1\), with generic fiber degree \(d_\eta := \deg(f) / d_1\) and \(\lambda_1(f) = \max(d_1, d_\eta)\) by the product formula \cite{Truong2020}; \cite{Dang2020}. If \(d_\eta \le d_1\), then \(\lambda_1(f) = d_1\), and Lemma 2.1(1), (3), and (4) applied to \(\alpha : X \to E_1\) immediately give \(\alpha_f(P) = d_1 = \lambda_1(f)\). If \(d_\eta > d_1\), then Lemma 6.1 (proved below independently of Section 5 for any fibered surface) applied to \(\alpha : X \to E_1\) shows that \(\alpha\) has no reducible fibers; since every exceptional curve of \(\mu : X \to X_{\min}\) is vertical for \(\alpha\), we must have \(X = X_{\min}\). On the minimal hyperelliptic or quasi-hyperelliptic surface \(X = X_{\min}\), \cite[\S{}2--\S{}3]{BombieriMumford1977} gives \(b_2(X) = 2\) and hence \(\rho(X) = 2\), with two fibrations \(\pi_1 : X \to E_1\) and \(\pi_2 : X \to \mathbb{P}^1\) whose general fibers \(F_1, F_2\) satisfy \(F_1^2 = F_2^2 = 0\), \(F_1 \cdot F_2 > 0\), and span the two boundary rays of \(\operatorname{Nef}(X)_{\mathbb{R}} = \mathbb{R}_{\ge 0} F_1 + \mathbb{R}_{\ge 0} F_2\). Because \(g(E_1) = 1 \neq 0 = g(\mathbb{P}^1)\), \(f^*\) cannot swap the rays \(\mathbb{R}_{\ge 0} F_1\) and \(\mathbb{R}_{\ge 0} F_2\), so \(f^* F_1 \equiv d_1 F_1\) and \(f^* F_2 \equiv d_2 F_2\) with \(\lambda_1(f) = \max(d_1, d_2)\). By the rigidity lemma, \(f\) descends to \(f_2 : \mathbb{P}^1 \to \mathbb{P}^1\) of degree \(d_2\), and choosing \(i \in \{1, 2\}\) with \(d_i = \lambda_1(f)\), Lemma 2.1(3)--(4) applied to \(\pi_i\) yields \(\underline{\alpha}_f(P) \ge \alpha_{f_i}(\pi_i(P)) = d_i = \lambda_1(f)\), hence \(\alpha_f(P) = \lambda_1(f)\).

Now assume \(f = g \circ F^e : X \to X\) is Frobenius-factorizable. By Lemma 5.1 we may assume \(X\) is minimal, with \(R_g = 0\) so \(g : X^{(p^e)} \to X\) is finite \'etale.

\emph{Case \(\kappa(X) = 2\) (general type):} Here \(K_X\) is nef and big (\(K_X^2 > 0\)). Since \(K_{X^{(p^e)}} = g^* K_X\),
\[\deg(g) K_X^2 = (g^* K_X)^2 = K_{X^{(p^e)}}^2 = K_X^2.\]
Because \(K_X^2 > 0\), this forces \(\deg(g) = 1\). Theorem 4.1 then gives \(\alpha_f(P) = \lambda_1(f)\).

\emph{Case \(\kappa(X) = 0\):} By the Bombieri--Mumford classification \cite{BombieriMumford1976}; \cite{BombieriMumford1977}, a minimal smooth projective surface with \(\kappa(X) = 0\) is one of: (a) an abelian surface, (b) a K3 surface, (c) an Enriques surface, (d) a hyperelliptic (bielliptic) surface, or (e) a quasi-hyperelliptic surface (in characteristics \(2\) and \(3\)).

\begin{itemize}
\tightlist
\item
  \emph{(a) Abelian surface:} Proved unconditionally in Theorem 1.1.
\item
  \emph{(b)--(c) K3 or Enriques surface:} Because \(g : X^{(p^e)} \to X\) is finite \'etale of degree \(\deg(g)\), we have \(T_{X^{(p^e)}} \cong g^* T_X\) and hence (via \(e_{\text{\'et}} = \deg c_2(T)\) on smooth proper surfaces) \(e_{\text{\'et}}(X) = e_{\text{\'et}}(X^{(p^e)}) = \deg(g) \cdot e_{\text{\'et}}(X)\). Because \(e_{\text{\'et}}(X) = 24\) for every K3 surface \cite[Theorem 5]{BombieriMumford1977} and \(e_{\text{\'et}}(X) = 12\) for every Enriques surface \cite{BombieriMumford1976} (in every characteristic), we must have \(\deg(g) = 1\). Theorem 4.1 then gives \(\alpha_f(P) = \lambda_1(f)\).
\item
  \emph{(d)--(e) Hyperelliptic or quasi-hyperelliptic surface:} Proved unconditionally above. \qedhere
\end{itemize}
\end{proof}

\subsection{\texorpdfstring{Surfaces of Kodaira Dimension \(1\): Hurwitz--Euler Rigidity, N\'eron Models, and Finite Semiconjugacy to Split Products}{Surfaces of Kodaira Dimension 1: Hurwitz-Euler Rigidity, Neron Models, and Finite Semiconjugacy to Split Products}}

\begin{stmt}{Proposition 5.3}[{KSC for \(\kappa(X) = 1\)}]
\textit{Theorem 1.2 holds for every Frobenius-factorizable surjective endomorphism \(f = g \circ F^e\) of a smooth projective surface \(X\) over \(\overline{K}\) with \(\kappa(X) = 1\).}
\end{stmt}

\begin{proof}[Proof]
By Lemma 5.1 we may assume \(X\) is minimal, with \(R_g = 0\) so \(g : X^{(p^e)} \to X\) is finite \'etale and \(f^* K_X \sim p^e K_X\). Let \(\pi : X \to C\) be the canonical Iitaka fibration (either an elliptic fibration, or a quasi-elliptic fibration in characteristics \(2\) and \(3\)), with smooth projective base curve \(C\) and general fiber \(F\). Because \(\pi\) is canonical (defined by \(|m K_X|\) for \(m \gg 1\)), \(f\) descends to a surjective endomorphism \(f_C : C \to C\) of degree \(d_C := \deg(f_C) \ge 1\), and \(f^* F \equiv d_C F\). Let \(d_\eta := \deg(f) / d_C\) be the degree of \(f\) on the generic fiber \(X_\eta\). By the product formula for dynamical degrees \cite{Truong2020}; \cite{Dang2020}, \(\lambda_1(f) = \max(d_C, d_\eta)\).

If \(\lambda_1(f) = d_C\) (or \(\lambda_1(f) = 1\)), then Lemma 2.1(1), (3), and (4) applied to \(\pi : X \to C\) immediately give \(\alpha_f(P) = d_C = \lambda_1(f)\). Assume therefore that \(d_\eta > d_C \ge 1\). If \(\deg(g) = 1\), Theorem 4.1 gives the result; assume henceforth that \(m_0 := \deg(g) > 1\).

\textbf{Step 5.2.1 (Hurwitz--Euler characteristic rigidity).}
By the canonical bundle formula for minimal surfaces of Kodaira dimension \(1\) \cite[Theorem 2]{BombieriMumford1977}, \(K_X \equiv a F\) for a strictly positive rational number \(a > 0\). Combining \(f^* K_X \equiv a f^* F \equiv a d_C F = d_C K_X\) with \(f^* K_X \sim p^e K_X\) yields \(d_C = p^e\). Because \(F^e : X \to X^{(p^e)}\) covers \(F_C^e : C \to C^{(p^e)}\) of degree \(p^e\) and \(g : X^{(p^e)} \to X\) covers a surjective morphism \(g_C : C^{(p^e)} \to C\) with \(d_C = \deg(g_C) \cdot p^e\), we conclude:
\[\begin{gathered} d_C = p^e, \qquad \deg(g_C) = 1 \text{ (so } g_C : C^{(p^e)} \xrightarrow{\;\sim\;} C \text{ is an isomorphism)}, \\ \text{and } g : X^{(p^e)} \to X \text{ is finite \'etale}. \end{gathered}\]

In particular, on every general fiber, \(g\) restricts to a finite \'etale morphism \(X_c^{(p^e)} \to X_{g_C(c)}\) of degree \(m_0 > 1\). Because a cuspidal rational curve has trivial \'etale fundamental group (no nontrivial finite \'etale covers), \(\pi : X \to C\) cannot be quasi-elliptic; it must be an \emph{elliptic} fibration.

Moreover, because \(g : X^{(p^e)} \to X\) is finite \'etale of degree \(m_0 > 1\), we have \(T_{X^{(p^e)}} \cong g^* T_X\) and hence (via \(e_{\text{\'et}} = \deg c_2(T)\)) \(e_{\text{\'et}}(X) = e_{\text{\'et}}(X^{(p^e)}) = m_0 e_{\text{\'et}}(X)\), giving \(e_{\text{\'et}}(X) = 0\). For any minimal elliptic fibration \(\pi : X \to C\), the \'etale Euler characteristic decomposes as \(e_{\text{\'et}}(X) = \sum_{c \in C} (e_{\text{\'et}}(X_c) + \delta_c)\) \cite[Chapter V, \S{}5.1, Proposition 5.1.6]{CossecDolgachev1989}; \cite{Dolgachev1972}, where every non-smooth reduced Kodaira fiber has \(e_{\text{\'et}}(X_c) \ge 1\) and the wild Swan conductor satisfies \(\delta_c \ge 0\). Thus \(e_{\text{\'et}}(X) = 0\) implies that every fiber of \(\pi : X \to C\) has Kodaira type \(m_c I_0\) (a smooth genus-\(1\) reduced curve \(E_c\) with multiplicity \(m_c \ge 1\), possibly wild).

\textbf{Step 5.2.2 (Jacobian descent across wild fibers and finite semiconjugacy).}
Let \(J_\eta := \operatorname{Pic}^0(X_\eta / \overline{K}(C))\) be the Jacobian of the smooth genus-\(1\) generic fiber \(X_\eta\), and let \(J \to C\) be its N\'eron model over \(C\) \cite{BoschLtkebohmertRaynaud1990}. Because \(\pi : X \to C\) is a relatively minimal regular model of \(X_\eta\) whose fiber at every closed point \(c \in C\) has Kodaira type \(m_c I_0\) (smooth genus-\(1\) reduced curve \(E_c\)), \cite[Theorem 6.6]{LiuLorenziniRaynaud2004} implies that \(J_\eta\) has good reduction (Kodaira type \(I_0\)) at every closed point of \(C\) (including over wild multiple fibers). Thus \(J \to C\) is a smooth proper abelian scheme (an elliptic scheme) over all of \(C\). Its \(j\)-invariant morphism \(j_J : C \to \mathbb{A}^1\) is therefore regular on the projective curve \(C\), hence constant; consequently all geometric fibers of \(J \to C\) are isomorphic to a fixed elliptic curve \(E\). Moreover, \(J \to C\) is locally trivial in the \'etale topology (in every characteristic, including \(p = 2, 3\)): choosing a prime \(\ell \ge 5\) with \(\ell \neq p\), the finite \'etale \(\ell\)-torsion group scheme \(J[\ell] \to C\) becomes constant over a finite \'etale cover \(C' \to C\), and the resulting level-\(\ell\) structure on \(J \times_C C' \to C'\) induces a morphism from the projective curve \(C'\) to the affine fine moduli curve \(Y(\ell)\), which must be constant; hence \(J \times_C C' \cong E \times C'\). In particular, the group-scheme isomorphism scheme \(\mathcal{I} := \operatorname{Isom}_C^{\mathrm{gp}}(E \times C, J) \to C\) becomes isomorphic over the finite \'etale cover \(C' \to C\) to the constant finite \'etale \(\operatorname{Aut}^{\mathrm{gp}}(E)\)-torsor \(\operatorname{Aut}^{\mathrm{gp}}(E) \times C' \to C'\), so \(\mathcal{I} \to C\) is a finite \'etale \(\operatorname{Aut}^{\mathrm{gp}}(E)\)-torsor trivializing \(J\) over any connected component \(C_1 \subset \mathcal{I}\).

We record the general Abel--Jacobi intertwining construction over a trivializing base. Suppose \(\tau : C_1 \to C\) is a finite \'etale morphism (taking \(C_1 = C\) when \(g(C) = 0\)) such that \(J \times_C C_1 \cong E \times C_1\), and \(f\) lifts to a surjective endomorphism \(\tilde{f} : X_1 \to X_1\) on the smooth surface \(X_1 := X \times_C C_1\) covering \(f_{C_1} : C_1 \to C_1\) of degree \(d_C\) with generic fiber degree \(d_\eta > d_C\). Pick any horizontal multisection \(M \subset X_1\) of degree \(m_2 \ge 1\) over \(C_1\). Over the generic point \(\eta_1\) of \(C_1\), put \(T := X_{1, \eta_1}\) and \(T' := (X_1 \times_{C_1, f_{C_1}} C_1)_{\eta_1} = f_{C_1}^* T\), so \(\tilde{f}\) induces a finite \(\overline{K}(C_1)\)-morphism \(u : T \to T'\) of degree \(d_\eta\). Via the identifications \(\operatorname{Pic}^0(T) \cong E_{\overline{K}(C_1)}\) and \(\operatorname{Pic}^0(T') \cong E_{\overline{K}(C_1)}\) induced by \(J \times_C C_1 \cong E \times C_1\), Albanese pushforward \(u_* : \operatorname{Pic}^0(T) \to \operatorname{Pic}^0(T')\) defines an isogeny \(\phi_E \in \operatorname{End}_{\overline{K}(C_1)}(E_{\overline{K}(C_1)}) = \operatorname{End}_{\overline{K}}(E)\) of degree \(d_\eta\). Let \(M_{\eta_1} \in \operatorname{Div}^{m_2}(T)\) be the generic fiber of \(M\) and \(M' := (f_{C_1}^* M)_{\eta_1} \in \operatorname{Div}^{m_2}(T')\). For every geometric point \(Q \in T(\overline{K(C_1)})\), pushing forward the degree-\(0\) divisor \(m_2 Q - M_{\eta_1}\) along \(u\) yields the identity
\[[m_2 u(Q) - M'] = u_*\bigl([m_2 Q - M_{\eta_1}]\bigr) + [u_* M_{\eta_1} - M'] \qquad \text{in } \operatorname{Pic}^0(T')(\overline{K(C_1)}) \cong E(\overline{K(C_1)}).\]
Setting \(\Phi_{M, \eta_1}(Q) := [m_2 Q - M_{\eta_1}] \in E(\overline{K(C_1)})\) (defining a \(\overline{K}(C_1)\)-morphism \(\Phi_{M, \eta_1} : T \to E_{\overline{K}(C_1)}\)) and \(s_{\eta_1} := [u_* M_{\eta_1} - M'] \in E(\overline{K}(C_1))\), both rational maps \(X_1 \dashrightarrow E\) and \(C_1 \dashrightarrow E\) extend uniquely to regular morphisms \(\Phi_M : X_1 \to E \times C_1\) (over \(C_1\)) and \(s : C_1 \to E\) because \(X_1\) and \(C_1\) are smooth and \(E\) is an abelian variety \cite[\S{}4.4, Theorem 1; \S{}8.4, Corollary 6]{BoschLtkebohmertRaynaud1990}. Because every fiber \((X_1)_{c_1} = m_{c_1} E'_{c_1}\) has a single irreducible component \(E'_{c_1}\) and \(\Phi_M^*(\{e\} \times C_1) \cdot E'_{c_1} = m_2^2 / m_{c_1} > 0\), \(\Phi_M\) contracts no curve and is therefore a finite surjective semiconjugacy (including over all multiple fibers) intertwining \(\tilde{f}\) with
\[f_E(x, c_1) = \bigl(\phi_E(x) + s(c_1),\; f_{C_1}(c_1)\bigr) \qquad \text{on } E \times C_1.\]

If \(g(C) = 0\) (\(C \cong \mathbb{P}^1\)), then since \(\pi_1^{\text{\'et}}(\mathbb{P}^1) = 1\) and \(J \to \mathbb{P}^1\) is locally trivial in the \'etale topology, \(J \cong E \times \mathbb{P}^1\) is already trivial. Applying the construction above with \(C_1 = \mathbb{P}^1\) yields \(\Phi_M : X \to E \times \mathbb{P}^1\) intertwining \(f\) with \(f_E(x, c) = (\phi_E(x) + s(c), f_C(c))\). Because \(g(E) = 1 > 0\), every morphism \(s : \mathbb{P}^1 \to E\) is constant, so \(f_E = (\phi_E + e_0, f_C)\) is a split product and Lemma 2.1(3)--(4) immediately gives \(\alpha_f(P) = \max(d_\eta, d_C) = d_\eta = \lambda_1(f)\).

Assume now that \(g(C) \ge 1\), and let \(S_{\mathrm{mult}} \subset C\) be the finite set of points over which \(\pi\) has a multiple fiber. Because \(e_{\text{\'et}}(X) = 0\) implies \(\chi(\mathcal{O}_X) = 0\) by Noether's formula, the canonical bundle formula \cite[Theorem 2]{BombieriMumford1977} shows that when \(g(C) = 1\) we must have \(S_{\mathrm{mult}} \neq \emptyset\) (otherwise \(R^1 \pi_* \mathcal{O}_X\) has no torsion subsheaf, \(\deg \mathcal{L} = \chi(\mathcal{O}_X) = 0\), and \(K_X \equiv 0\), contradicting \(\kappa(X) = 1\)). Since \(g\) is \'etale and \(F^e\) preserves fiber multiplicities, \(g_C\) preserves \(S_{\mathrm{mult}}\). Therefore \(e = 0\) (\(d_C = 1\)) is impossible: if \(g(C) \ge 2\) then \(\operatorname{Aut}(C)\) is finite, and if \(g(C) = 1\) then every automorphism of \(C\) preserving the finite nonempty set \(S_{\mathrm{mult}}\) has finite order, contradicting Zariski density of \(\mathcal{O}_f(P)\).

Thus \(e \ge 1\). Since \(g_C : C^{(p^e)} \xrightarrow{\;\sim\;} C\) is an isomorphism, Proposition 2.3(1) implies that \(C\) descends to a smooth projective curve over a finite field \(\mathbb{F}_{q'}\). We claim that after replacing \(f\) by an iterate \(f^k\) (and translating \(C\) when \(g(C) = 1\)), we have \(f_C = F_{q_1}\) on \(C\) with \(C\) defined over \(\mathbb{F}_{q_1}\):

\begin{itemize}
\tightlist
\item
  If \(g(C) \ge 2\), enlarge \(\mathbb{F}_{q'}\) so that every element of the finite group \(\operatorname{Aut}(C)(\overline{K})\) is defined over \(\mathbb{F}_{q'}\). Replacing \(f\) by \(f^k\) so \(q_0 = p^{ke}\) is a power of \(q'\), we have \(f_C = \alpha_C \circ F_{q_0}\) with \(\alpha_C \in \operatorname{Aut}(C)(\mathbb{F}_{q_0})\) commuting with \(F_{q_0}\); raising to the finite order \(r = \operatorname{ord}(\alpha_C)\) gives \(f_C^r = F_{q_1}\) (\(q_1 := q_0^r\)).
\item
  If \(g(C) = 1\), write \(f_C(z) = \alpha_C(F_{q_0}(z)) + t_0\) after passing to an iterate where \(q_0\) is a power of \(q'\) and every group automorphism of the elliptic curve \(C\) is defined over \(\mathbb{F}_{q_0}\). Raising to the finite order \(r = \operatorname{ord}(\alpha_C)\) gives \(f_C^r(z) = F_{q_1}(z) + t_1\) (\(q_1 := q_0^r\), \(t_1 \in C(\overline{K})\)). By Lang's theorem \cite{Lang1956}, the Lang isogeny \(F_{q_1} - \mathrm{id} : C \to C\) is surjective, so there exists \(b \in C(\overline{K})\) with \(F_{q_1}(b) - b = -t_1\). Conjugating \(f_C^r\) by the translation \(z \mapsto z - b\) on \(C\) yields \((z - b) \mapsto F_{q_1}(z - b)\), i.e., \(f_C^r = F_{q_1}\) on \(C\) defined over \(\mathbb{F}_{q_1}\).
\end{itemize}

Now let \(\ell \ge 5\) be a prime with \(\ell \neq p\), and let \(\rho_J : \pi_1^{\text{\'et}}(C) \to \operatorname{Aut}(T_\ell(E)) \cong \operatorname{GL}_2(\mathbb{Z}_\ell)\) be the \(\ell\)-adic monodromy representation of the smooth isotrivial elliptic scheme \(J \to C\). Because \(J\) is trivialized by a finite \'etale Galois cover of degree dividing \(|\operatorname{Aut}^{\mathrm{gp}}(E)|\) and \(\operatorname{Aut}^{\mathrm{gp}}(E)\) acts faithfully on \(E[\ell]\), the minimal trivializing finite \'etale Galois cover \(\tau : C_1 \to C\) corresponds precisely to \(\ker(\rho_J) \trianglelefteq \pi_1^{\text{\'et}}(C)\). By the N\'eron mapping property \cite{BoschLtkebohmertRaynaud1990}, the morphism \(X_\eta \to X_\eta \times_{C, F_{q_1}} C\) induced by \(f\) gives a \(C\)-isogeny \(J \to F_{q_1}^* J\) of smooth elliptic schemes over \(C\), so \(\rho_J \otimes \mathbb{Q}_\ell \cong (\rho_J \circ (F_{q_1})_*) \otimes \mathbb{Q}_\ell\); hence \((F_{q_1})_*^{-1}(\ker \rho_J) = \ker \rho_J\) and therefore \(F_{q_1}^* C_1 \cong C_1\) as finite \'etale covers of \(C\). On the other hand, because \(\tau : C_1 \to C\) is \'etale and \(C\) is defined over \(\mathbb{F}_{q_1}\), the relative \(q_1\)-Frobenius square for \(\tau\) is Cartesian, yielding a canonical \(C\)-isomorphism \(F_{q_1}^* (C_1^{(q_1)}) \cong C_1\). Thus \(F_{q_1}^* C_1 \cong F_{q_1}^* (C_1^{(q_1)})\) over \(C\); by topological invariance of the \'etale site under the universal homeomorphism \(F_{q_1} : C \to C\), we obtain a \(C\)-isomorphism \(C_1^{(q_1)} \xrightarrow{\;\sim\;} C_1\) intertwining \(\tau^{(q_1)}\) with \(\tau\).

Applying Proposition 2.3(2) to the morphism \(\tau : C_1 \to C\) over the constant base \(C\) (defined over \(\mathbb{F}_{q_1}\)), the pair \((C_1, \tau)\) descends to a finite extension \(\mathbb{F}_{q_2} / \mathbb{F}_{q_1}\). Replacing \(f\) by a further iterate (Lemma 2.1(2)) so that \(q_1\) is a power of \(q_2\) (with \(d_C = q_1\) and \(d_\eta > q_1\)), both \(C_1\) and \(\tau : C_1 \to C\) are defined over \(\mathbb{F}_{q_1}\), so \(F_{q_1} : C_1 \to C_1\) literally covers \(F_{q_1} : C \to C\) (\(\tau \circ F_{q_1} = F_{q_1} \circ \tau\)). Hence \((f, F_{q_1})\) defines a lift \(\tilde{f} : X_1 \to X_1\) on the smooth surface \(X_1 := X \times_C C_1\) covering \(F_{q_1}\) on \(C_1\), with \(J \times_C C_1 \cong E \times C_1\).

Applying the Abel--Jacobi construction above to \((X_1, \tilde{f})\) yields a finite surjective \(C_1\)-semiconjugacy \(\Phi_M : X_1 \to E \times C_1\) intertwining \(\tilde{f}\) with
\[f_E(x, c_1) = \bigl(\phi_E(x) + s(c_1),\; F_{q_1}(c_1)\bigr),\]
where \(\phi_E \in \operatorname{End}(E)\) is an isogeny of degree \(d_\eta > q_1\) and \(s : C_1 \to E\) is a morphism. Picking a lift \(P_1 \in X_1(\overline{K})\) of \(P\) and setting \(P_E := \Phi_M(P_1) \in (E \times C_1)(\overline{K})\), Lemma 2.1(3) shows that \(\mathcal{O}_{f_E}(P_E)\) is Zariski-dense in \(E \times C_1\) and it suffices to prove \(\alpha_{f_E}(P_E) = d_\eta = \lambda_1(f_E)\).

\begin{itemize}
\tightlist
\item
  If \(s : C_1 \to E\) is constant (say \(s(c_1) \equiv e_0 \in E(\overline{K})\)), then \(f_E = (\phi_E + e_0, F_{q_1})\) is a split product of curve endomorphisms, and Lemma 2.1(4) gives \(\alpha_{f_E}(P_E) = \max(d_\eta, q_1) = d_\eta = \lambda_1(f_E)\).
\item
  If \(s : C_1 \to E\) is non-constant, choose a point \(c_0 \in C_1(\overline{\mathbb{F}}_q)\) and write \(s(c_1) = s_0(c_1) + e_0\) where \(e_0 := s(c_0) \in E(\overline{K})\) and \(s_0 : C_1 \to E\) is a non-constant morphism sending \(c_0 \mapsto 0\). Via the Albanese morphism of \((C_1, c_0)\), \(s_0\) factors through a surjective homomorphism \(\bar{s}_0 : \operatorname{Jac}(C_1) \twoheadrightarrow E\). Because \(C_1\) (and hence \(\operatorname{Jac}(C_1)\)) is defined over \(\mathbb{F}_{q_1}\), every abelian subvariety of \(\operatorname{Jac}(C_1)\)---in particular \(B_0 := (\ker \bar{s}_0)_{\mathrm{red}}^\circ\)---is defined over \(\overline{\mathbb{F}}_q\) (since \(\operatorname{End}_{\overline{K}}(\operatorname{Jac}(C_1)) = \operatorname{End}_{\overline{\mathbb{F}}_q}(\operatorname{Jac}(C_1))\)); moreover, \(\operatorname{Jac}(C_1) / B_0 \to E\) is a finite isogeny whose kernel is a finite subgroup scheme of an elliptic curve over \(\overline{\mathbb{F}}_q\), hence also defined over \(\overline{\mathbb{F}}_q\) (every finite subgroup scheme of an elliptic curve over \(\overline{\mathbb{F}}_q\) is defined over \(\overline{\mathbb{F}}_q\), as its Frobenius part is \(\ker(F^a)\) and its \'etale part consists of torsion points in \(\overline{\mathbb{F}}_q\)). Thus \(E\), \(\phi_E \in \operatorname{End}(E)\), and \(s_0 : C_1 \to E\) all descend to a finite extension \(\mathbb{F}_{q_3}\) of \(\mathbb{F}_{q_1}\). Choose \(r \ge 1\) so that \(q_4 := q_1^r\) is a power of \(q_3\); then
  \[f_E^r(x, c_1) = \bigl(\phi_E^r(x) + s_r(c_1) + e_r,\; F_{q_4}(c_1)\bigr),\]
  where \(s_r(c_1) := \sum_{i=0}^{r-1} \phi_E^{r - 1 - i}\bigl(s_0(F_{q_1}^i(c_1))\bigr)\) is defined over \(\mathbb{F}_{q_4}\) (hence satisfies \(s_r \circ F_{q_4} = F_{q_4} \circ s_r\)) and \(e_r := \sum_{i=0}^{r-1} \phi_E^{r - 1 - i}(e_0) \in E(\overline{K})\) is constant, while \(\phi_E^r \circ F_{q_4} = F_{q_4} \circ \phi_E^r\) and \(\deg(\phi_E^r) = d_\eta^r > q_1^r = q_4\). Replacing \((f_E, \phi_E, s_0, e_0, q_1, d_\eta)\) by \((f_E^r, \phi_E^r, s_r, e_r, q_4, d_\eta^r)\) (valid by Lemma 2.1(2)), we have \(\phi_E \circ F_{q_1} = F_{q_1} \circ \phi_E\) and \(s_0 \circ F_{q_1} = F_{q_1} \circ s_0\). Choose \(b_0 \in E(\overline{K})\) with \((\phi_E - \mathrm{id})(b_0) = -e_0\) (possible since \(\deg \phi_E > 1\)), and conjugate \(f_E\) by the translation \(T_{b_0}(x, c_1) := (x - b_0, c_1)\):
  \[(T_{b_0} \circ f_E \circ T_{b_0}^{-1})(y, c_1) = \bigl(\phi_E(y + b_0) + s_0(c_1) + e_0 - b_0,\; F_{q_1}(c_1)\bigr) = \bigl(\phi_E(y) + s_0(c_1),\; F_{q_1}(c_1)\bigr).\]
  Thus we may assume \(e_0 = 0\). Now consider the endomorphism \(\phi_E - F_{q_1} \in \operatorname{End}(E)\): because \(\deg(\phi_E) = d_\eta > q_1 = \deg(F_{q_1})\), we have \(\phi_E \neq F_{q_1}\), so \(\phi_E - F_{q_1} : E \to E\) is a nonzero isogeny. Define the finite surjective morphism
  \[\Theta : E \times C_1 \longrightarrow E \times C_1, \qquad \Theta(x, c_1) := \bigl((\phi_E - F_{q_1})(x) + s_0(c_1),\; c_1\bigr).\]
  A direct calculation using \(\phi_E \circ F_{q_1} = F_{q_1} \circ \phi_E\) and \(s_0 \circ F_{q_1} = F_{q_1} \circ s_0\) gives
  \[\begin{aligned}
  \Theta\bigl(f_E(x, c_1)\bigr)
  &= \Bigl((\phi_E - F_{q_1})\bigl(\phi_E(x) + s_0(c_1)\bigr) + s_0\bigl(F_{q_1}(c_1)\bigr),\; F_{q_1}(c_1)\Bigr) \\
  &= \Bigl(\phi_E\bigl((\phi_E - F_{q_1})(x) + s_0(c_1)\bigr),\; F_{q_1}(c_1)\Bigr)
  = (\phi_E, F_{q_1})\bigl(\Theta(x, c_1)\bigr).
  \end{aligned}\]
  Thus \(\Theta\) is a finite surjective equivariant semiconjugacy intertwining \(f_E\) with the split product \((\phi_E, F_{q_1})\) on \(E \times C_1\). By Lemma 2.1(3) and (4), \(\alpha_{f_E}(P_E) = \max(d_\eta, q_1) = d_\eta = \lambda_1(f_E)\). \qedhere
\end{itemize}
\end{proof}

\section{Irrational Ruled Surfaces and Rational Surfaces}

We now complete the proof of Theorem 1.2 (for irrational ruled surfaces, \(\kappa(X) = -\infty\) and \(q(X) \ge 1\), and for arbitrary rational surfaces, \(\kappa(X) = -\infty\) and \(q(X) = 0\)) and establish Theorem 1.3.

\subsection{\texorpdfstring{Irrational Ruled Surfaces: Perron--Frobenius Minimality, Relative Hurwitz, and \(\mathbb{G}_a\)-Torsor Descent}{Irrational Ruled Surfaces: Perron-Frobenius Minimality, Relative Hurwitz, and Ga-Torsor Descent}}

\begin{stmt}{Lemma 6.1}[{Perron--Frobenius Minimality Criterion for Fibered Surfaces}]
\textit{Let \(\pi : X \to C\) be a fibration (surjective morphism with connected fibers) of a smooth projective surface \(X\) onto a smooth projective curve \(C\), and let \(f : X \to X\) be any surjective endomorphism preserving \(\pi\), covering \(f_C : C \to C\) of degree \(d_C\) with generic fiber degree \(d_\eta = \deg(f) / d_C\). If \(d_\eta > d_C\), then \(\pi : X \to C\) has no reducible fibers.}
\end{stmt}

\begin{proof}[Proof]
Let \(S_{\mathrm{red}} \subset C\) be the finite set of points over which \(\pi\) has a reducible fiber. We first verify that \(f_C(S_{\mathrm{red}}) \subset S_{\mathrm{red}}\): if \(A \subset X_c\) (\(c \in S_{\mathrm{red}}\)) is an irreducible component of a reducible fiber, then \(A^2 < 0\) by Zariski's lemma; writing \(f_* A = \delta A'\) with \(A' = f(A) \subset X_{f_C(c)}\), we have \(\delta^2 (A')^2 = (f_* A)^2 = (\deg f) A^2 < 0\), so \((A')^2 < 0\), which implies \(A' \subsetneq X_{f_C(c)}\) (as \(X_{f_C(c)}^2 = 0\)), hence \(f_C(c) \in S_{\mathrm{red}}\).

Suppose for contradiction that \(S_{\mathrm{red}} \neq \emptyset\). Let \(E_1, \dots, E_r\) be all irreducible components of the reducible fibers over \(S_{\mathrm{red}}\), and let \(W := \operatorname{span}_{\mathbb{R}}\{[E_1], \dots, [E_r]\} / \mathbb{R} F \subset F^\perp / \mathbb{R} F \subset \operatorname{NS}(X)_{\mathbb{R}} / \mathbb{R} F\), where \(F\) is the class of a fiber. Since \(S_{\mathrm{red}} \neq \emptyset\), we have \(\dim W \ge 1\), and by Zariski's lemma the intersection form on \(W\) is negative definite.

For each \(E_j\) lying over \(c_j \in S_{\mathrm{red}}\), let \(M_{ij} \in \mathbb{Z}_{\ge 0}\) be the coefficient of \(E_i\) in the effective pullback divisor \(f^* E_j\) (\(1 \le i \le r\)). Every other component of \(f^* E_j\) lies over a point \(c' \notin S_{\mathrm{red}}\) and is therefore the reduced irreducible fiber \(E'_{c'}\) of an irreducible fiber \(X_{c'} = m_{c'} E'_{c'}\) (possibly multiple, with \(m_{c'} \ge 1\)), whose class \([E'_{c'}] = m_{c'}^{-1} [X_{c'}] \equiv m_{c'}^{-1} F \equiv 0 \pmod{\mathbb{R} F}\) vanishes in \(\operatorname{NS}(X)_{\mathbb{R}} / \mathbb{R} F\). Thus \(f^* E_j \equiv \sum_{i=1}^r M_{ij} E_i \pmod{\mathbb{R} F}\), so the nonnegative integer matrix \(M = (M_{ij})_{1 \le i, j \le r}\) shows that \(f^*\) preserves \(W\) and acts on \(W\) as a quotient of \(\mathbb{R}^r\) via \(M\). Because \(f^*\) scales the negative-definite intersection form on \(W\) by \(\deg(f) = d_C d_\eta\), every eigenvalue of \(f^*\) on \(W\) has modulus exactly \(\sqrt{d_C d_\eta}\).

On the other hand, write \(\sum_{c \in S_{\mathrm{red}}} X_c = \sum_{j=1}^r m_j E_j\) with strictly positive integers \(m_j \ge 1\). Because \(f^*(\pi^* c) = \pi^*(f_C^* c) = \sum_{c' \in f_C^{-1}(c)} e(c' / c) X_{c'}\) with each ramification index \(e(c' / c) \le \deg(f_C) = d_C\), and because \(f_C(S_{\mathrm{red}}) \subset S_{\mathrm{red}}\) implies \(S_{\mathrm{red}} \subset f_C^{-1}(S_{\mathrm{red}})\), comparing the coefficient of each \(E_i\) (lying over \(c' \in S_{\mathrm{red}}\)) in \(f^*(\sum_{c \in S_{\mathrm{red}}} X_c)\) yields
\[(M \mathbf{m})_i = \sum_{j=1}^r M_{ij} m_j = e\bigl(c' / f_C(c')\bigr) m_i \le d_C m_i \qquad \text{for every } i = 1, \dots, r.\]
Hence the spectral radius of \(M\) is at most \(d_C\) (indeed, if \(M v = \mu v\) with \(v \in \mathbb{C}^r \setminus \{0\}\), choosing \(i_0\) maximizing \(|v_i| / m_i =: \alpha > 0\) gives \(|\mu| \alpha m_{i_0} = |\sum_j M_{i_0 j} v_j| \le \alpha (M \mathbf{m})_{i_0} \le \alpha d_C m_{i_0}\), so \(|\mu| \le d_C\)). Since \(W\) is a quotient of \(\mathbb{R}^r\) on which \(f^*\) acts via \(M\), every eigenvalue of \(f^*\) on \(W\) has modulus at most \(d_C\). Thus \(\sqrt{d_C d_\eta} \le d_C\), contradicting \(d_\eta > d_C\).
\end{proof}

\begin{stmt}{Proposition 6.2}[{KSC for Irrational Ruled Surfaces}]
\textit{Let \(X\) be a smooth projective irrational ruled surface over \(\overline{K}\) (\(\kappa(X) = -\infty\), \(q(X) \ge 1\)) with Albanese fibration \(\pi : X \to C\), and let \(f : X \to X\) be a surjective endomorphism covering \(f_C : C \to C\) of degree \(d_C\) with generic fiber degree \(d_\eta = \deg(f) / d_C\). Assume either that \(f\) is Frobenius-factorizable, or that \(d_\eta \le d_C\), or that the generic fiber map \(f_\eta\) is not purely inseparable. Then \(\alpha_f(P) = \lambda_1(f)\) for every \(P \in X(\overline{K})\) with Zariski-dense forward orbit \(\mathcal{O}_f(P)\).}
\end{stmt}

\begin{proof}[Proof]
Because the Albanese morphism \(\pi : X \to C\) (onto a smooth projective curve \(C\) of genus \(g(C) = q(X) \ge 1\) with general fiber \(F \cong \mathbb{P}^1\)) is canonical, \(f\) descends to \(f_C : C \to C\) of degree \(d_C \ge 1\), with fiber degree \(d_\eta = \deg(f) / d_C\) and \(\lambda_1(f) = \max(d_C, d_\eta)\) \cite{Dang2020}. If \(\lambda_1(f) = d_C\) (or \(\lambda_1(f) = 1\)), Lemma 2.1(1), (3), and (4) give \(\alpha_f(P) = d_C = \lambda_1(f)\).

Assume therefore that \(d_\eta > d_C \ge 1\). If \(f = g \circ F^e\) is Frobenius-factorizable with \(\deg(g) = 1\), Theorem 4.1 gives the result. If \(f = g \circ F^e\) is Frobenius-factorizable with \(\deg(g) > 1\), then \(d_C = \deg(g_C) p^e \ge p^e\), so \(d_\eta > p^e\), and because \(g : X^{(p^e)} \to X\) is finite separable and \(\overline{K}(C)\) is algebraically closed in \(\overline{K}(X)\) (so \(g_C : C^{(p^e)} \to C\) is also separable), the function-field extension \(\overline{K}(X^{(p^e)}) / (g^* \overline{K}(X) \cdot \overline{K}(C^{(p^e)}))\) is separable of degree \(\deg_s(f_\eta) = \deg(g) / \deg(g_C) = d_\eta / p^e > 1\), so the generic fiber map \(f_\eta\) is \emph{not} purely inseparable. Thus in all remaining cases, \(d_\eta > d_C \ge 1\) and \(f_\eta\) has separable degree \(m_\eta := d_\eta / p^{e_\eta} > 1\) (where \(p^{e_\eta}\) is the inseparable degree of \(f_\eta\)).

By Lemma 6.1, \(\pi : X \to C\) has no reducible fibers, so \(X = \mathbb{P}(\mathcal{E}) := \operatorname{Proj}(\operatorname{Sym}^\bullet \mathcal{E}) \to C\) (using Grothendieck's quotient convention throughout) is a minimal \(\mathbb{P}^1\)-bundle with \(\rho(X) = 2\) and \(f^*\) having eigenvalues \(d_\eta > d_C\) on \(\operatorname{NS}(X)_{\mathbb{R}} = \mathbb{R} D_+ \oplus \mathbb{R} F\) (so \(T = (\deg f)^{-1/2} f^*\) is hyperbolic with eigenvalues \((d_\eta / d_C)^{\pm 1/2}\), normalized with \(D_+ \in \operatorname{Nef}(X)_{\mathbb{R}}\), \(D_+^2 = 0\), \(D_+ \cdot F = 1\), \(f^* D_+ \equiv d_\eta D_+\), and \(f^* F \equiv d_C F\)). Notice that \(e_X := -\min\{ C_0^2 : C_0 \text{ section of } \pi \} \le 0\): if \(e_X > 0\), then \(X\) has a unique irreducible curve \(C_0\) of negative self-intersection (namely, the minimal section with \(C_0^2 = -e_X < 0\)); since \((f_* C_0)^2 = (\deg f)(-e_X) < 0\) forces \(f(C_0) = C_0\), the restriction \(f|_{C_0} : C_0 \to C_0\) is identified via the isomorphism \(\pi|_{C_0} : C_0 \xrightarrow{\;\sim\;} C\) with \(f_C : C \to C\) of degree \(d_C\), so \(f_* C_0 = d_C C_0\) and taking self-intersections yields \(d_C^2 (-e_X) = (f_* C_0)^2 = (\deg f) C_0^2 = d_C d_\eta (-e_X)\), contradicting \(d_\eta > d_C\).

Form the pulled-back minimal \(\mathbb{P}^1\)-bundle \(X' := X \times_{C, f_C} C \to C\), with projection \(\mathrm{pr}_1 : X' \to X\). The finite \(C\)-morphism \(\tilde{f} := (f, \pi) : X \to X'\) has fiberwise degree \(d_\eta = m_\eta p^{e_\eta}\) (\(m_\eta > 1\)). Over the generic point \(\eta \in C\), \(\tilde{f}_\eta\) factors uniquely through the \(e_\eta\)-th relative Frobenius \(F_{X_\eta / \overline{K}(C)}^{e_\eta} : X_\eta \to X_\eta^{(p^{e_\eta}/C)}\) as \(\tilde{f}_\eta = \tilde{g}_\eta \circ F_{X_\eta / \overline{K}(C)}^{e_\eta}\) with \(\tilde{g}_\eta\) finite separable of degree \(m_\eta\). Let \(\Gamma_{\tilde{g}} \subset X^{(p^{e_\eta}/C)} \times_C X'\) be the reduced closure of the graph of \(\tilde{g}_\eta\). Because \((F_{X/C}^{e_\eta}, \tilde{f}) : X \to X^{(p^{e_\eta}/C)} \times_C X'\) is finite onto \(\Gamma_{\tilde{g}}\) and \(F_{X/C}^{e_\eta}\) is finite, the first projection \(\Gamma_{\tilde{g}} \to X^{(p^{e_\eta}/C)}\) is finite and birational; since \(X^{(p^{e_\eta}/C)}\) is smooth (hence normal), \(\Gamma_{\tilde{g}} \xrightarrow{\;\sim\;} X^{(p^{e_\eta}/C)}\) is an isomorphism, so the second projection gives a finite \(C\)-morphism \(\tilde{g} : X^{(p^{e_\eta}/C)} \to X'\) between smooth \(\mathbb{P}^1\)-bundles over \(C\) that is generically separable of degree \(m_\eta > 1\), yielding the factorization
\[\tilde{f} = \tilde{g} \circ F_{X/C}^{e_\eta} : X \xrightarrow{\;F_{X/C}^{e_\eta}\;} X^{(p^{e_\eta}/C)} \xrightarrow{\;\tilde{g}\;} X'.\] Applying the relative Hurwitz formula to \(\tilde{g}\) gives \(K_{X^{(p^{e_\eta}/C)} / C} = \tilde{g}^* K_{X' / C} + R_{\tilde{g}}\) with \(R_{\tilde{g}} \ge 0\) effective. Pulling back along \(F_{X/C}^{e_\eta}\) (using \((F_{X/C}^{e_\eta})^* K_{X^{(p^{e_\eta}/C)}/C} = p^{e_\eta} K_{X/C}\), \(K_{X/C} = K_X - \pi^* K_C \equiv -2 D_+\), and \(\tilde{f}^* K_{X'/C} = f^* K_{X/C} \equiv -2 d_\eta D_+\)) yields
\[(F_{X/C}^{e_\eta})^* R_{\tilde{g}} = p^{e_\eta} K_{X/C} - f^* K_{X/C} \equiv 2(d_\eta - p^{e_\eta}) D_+ \neq 0 \qquad (\text{since } m_\eta = d_\eta / p^{e_\eta} > 1).\]

Let \(\mathcal{H} := \{ Z \subset X : Z \text{ irreducible curve with } D_+ \cdot Z = 0 \}\). Every \(Z \in \mathcal{H}\) is horizontal (\(Z \cdot F > 0\) since \(D_+ \cdot F = 1\)) and satisfies \(Z \equiv (Z \cdot F) D_+\), whence \(Z^2 = 0\) and \(Z_1 \cdot Z_2 = 0\) for all \(Z_1, Z_2 \in \mathcal{H}\); thus all curves in \(\mathcal{H}\) are pairwise disjoint. Because \(D_+ \cdot (F_{X/C}^{e_\eta})^* R_{\tilde{g}} = 0\) and \(D_+\) is nef, every irreducible component of \((F_{X/C}^{e_\eta})^{-1}(\operatorname{Supp}(R_{\tilde{g}}))_{\mathrm{red}}\) lies in \(\mathcal{H}\), so \(\mathcal{H}\) is nonempty. Moreover, \(\mathcal{H}\) is totally invariant under \(f\): for any irreducible curve \(Z \subset X\), \(D_+ \cdot (f_* Z) = (f^* D_+) \cdot Z = d_\eta (D_+ \cdot Z)\), so \(Z \in \mathcal{H} \iff f(Z) \in \mathcal{H}\).

Observe that if \(Z \in \mathcal{H}\) is \emph{separable} over \(C\) (of degree \(n = Z \cdot F \ge 1\)), then \(Z\) is smooth and \(Z \to C\) is \emph{finite \'etale}: indeed, by adjunction on the smooth surface \(X\) (where \(K_X \equiv -2 D_+ + (2g(C) - 2) F\)),
\[2 p_a(Z) - 2 = K_X \cdot Z + Z^2 = \bigl(-2 D_+ + (2g(C) - 2) F\bigr) \cdot (n D_+) = n (2g(C) - 2),\]
whereas Hurwitz's formula for the normalization \(\widetilde{Z} \to C\) gives \(2 p_g(\widetilde{Z}) - 2 = n(2g(C) - 2) + \deg R_{\widetilde{Z} / C} \ge 2 p_a(Z) - 2 \ge 2 p_g(\widetilde{Z}) - 2\), forcing \(p_g(\widetilde{Z}) = p_a(Z)\) and \(R_{Z / C} = 0\).

Define \(N_{\mathrm{geom}} := \sup \{ \#(\Sigma_1 \cap X_c) : \Sigma_1 \text{ a finite union of curves in } \mathcal{H} \} \in \mathbb{Z}_{\ge 1} \cup \{\infty\}\), where \(\#(\Sigma_1 \cap X_c)\) counts \emph{distinct geometric points} of \(\Sigma_1\) on a general fiber \(X_c \cong \mathbb{P}^1\). We consider three cases according to \(N_{\mathrm{geom}}\):

\begin{itemize}
\item
  \emph{Case 1 (\(N_{\mathrm{geom}} \ge 3\)):} Choose a finite union \(\Sigma_1 = Z_1 \cup \dots \cup Z_r\) of curves in \(\mathcal{H}\) meeting a general fiber \(X_c\) in \(N \ge 3\) distinct geometric points. Let \(p^a\) be the maximum inseparable degree among the morphisms \(Z_j \to C\), and perform the \(a\)-th relative Frobenius base change \(C' := C^{(1/p^a)} \to C\). Then \(X' := X \times_C C' \cong \mathbb{P}(\mathcal{E}')\) is already a smooth minimal \(\mathbb{P}^1\)-bundle over \(C'\), \(f_C\) lifts to \(f_{C'} = f_C^{(1/p^a)}\) on \(C'\), and \(f\) lifts to \(f' : X' \to X'\), preserving \(\lambda_1\), \(\alpha_f\), and Zariski density by Lemma 2.1(3). Replacing \((X, C, f)\) by \((X', C', f')\), the reduced preimage \(\Sigma_1'\) of \(\Sigma_1\) still meets a general fiber in \(N \ge 3\) distinct geometric points (as \(C' \to C\) is a universal homeomorphism), and every irreducible component of \(\Sigma_1'\) is separable over \(C'\), hence smooth and finite \'etale over \(C'\) by the adjunction--Hurwitz observation above.

  Pulling back \(X \to C\) along a finite \'etale Galois cover \(\widetilde{C} \to C\) (with group \(G = \operatorname{Gal}(\widetilde{C} / C)\)) dominating the Galois closure of every component of \(\Sigma_1 \to C\) produces \(N \ge 3\) pairwise disjoint sections of \(X \times_C \widetilde{C} \to \widetilde{C}\), trivializing the bundle: \(X \times_C \widetilde{C} \cong \mathbb{P}^1 \times \widetilde{C}\). Each \(h \in G\) acts on \(\mathbb{P}^1 \times \widetilde{C}\) by \((x, \tilde{c}) \mapsto (\rho_h(\tilde{c})(x), h_{\widetilde{C}}(\tilde{c}))\) for a regular morphism \(\rho_h : \widetilde{C} \to \mathrm{PGL}_2\); because \(\widetilde{C}\) is projective and \(\mathrm{PGL}_2\) is affine, \(\rho_h\) is constant. Thus \(G\) acts on \(\mathbb{P}^1\) via a finite homomorphism \(\rho : G \to \mathrm{PGL}_2(\overline{K})\), and letting \(u : \mathbb{P}^1 \to \mathbb{P}^1 / \rho(G) \cong \mathbb{P}^1\) be the quotient morphism and \(r : \mathbb{P}^1 \times \widetilde{C} \to \mathbb{P}^1\) the first projection, \(X \cong (\mathbb{P}^1 \times \widetilde{C}) / G\) admits the quotient morphism \(\psi : X \to \mathbb{P}^1 / \rho(G) \cong \mathbb{P}^1\), which satisfies \(\psi_* \mathcal{O}_X = ((u \circ r)_* \mathcal{O}_{\mathbb{P}^1 \times \widetilde{C}})^G = (u_* r_* \mathcal{O}_{\mathbb{P}^1 \times \widetilde{C}})^G = (u_* \mathcal{O}_{\mathbb{P}^1})^G = \mathcal{O}_{\mathbb{P}^1 / \rho(G)}\) (valid even when \(p \mid |G|\)) and hence has connected fibers numerically proportional to \(D_+\). For every fiber \(Z\) of \(\psi\) we have \(D_+ \cdot f_* Z = (f^* D_+) \cdot Z = d_\eta (D_+ \cdot Z) = 0\), so \(f(Z)\) is contained in a fiber of \(\psi\). By the rigidity lemma, \(f\) descends to a morphism \(f_{\mathbb{P}^1} : \mathbb{P}^1 \to \mathbb{P}^1\) of degree \(d_\eta = \lambda_1(f) > 1\). Lemma 2.1(3)--(4) then yields \(\underline{\alpha}_f(P) \ge \alpha_{f_{\mathbb{P}^1}}(\psi(P)) = d_\eta = \lambda_1(f)\).
\item
  \emph{Case 2 (\(N_{\mathrm{geom}} = 2\)):} Here \(\mathcal{H}\) is finite, and \(\Sigma := \bigcup_{Z \in \mathcal{H}} Z\) meets a general fiber \(X_c\) in exactly \(2\) distinct geometric points and satisfies \(f(\Sigma) = \Sigma\) and \(f^{-1}(\Sigma) = \Sigma\). Applying a relative Frobenius base change \(C' = C^{(1/p^a)} \to C\) as in Case 1 (lifting \(f\) and preserving \(\lambda_1\), \(\alpha_f\), and Zariski density by Lemma 2.1(3)), we reduce to the case where every component of \(\Sigma \to C\) is separable, hence smooth and finite \'etale over \(C\) of total degree \(2\).

  \begin{itemize}
  \tightlist
  \item
    If \(\Sigma\) is irreducible (a finite \'etale double cover of \(C\)), then because \(f(\Sigma) = \Sigma\), \(f\) restricts to a surjective endomorphism \(f|_\Sigma : \Sigma \to \Sigma\) covering \(f_C : C \to C\). Pulling back \((X, f)\) along the finite \'etale morphism \(\Sigma \to C\) lifts \(f\) to \(f_1 = (f, f|_\Sigma)\) on \(X_1 := X \times_C \Sigma \to \Sigma\) (still preserving \(\lambda_1\), \(\alpha_f\), and Zariski density by Lemma 2.1(3)), and splits the preimage of \(\Sigma\) into two disjoint sections \(Z_1, Z_2\) of \(X_1 \to \Sigma\).
  \item
    If \(\Sigma\) is reducible, then it is a union of two disjoint sections \(Z_1, Z_2\) of \(X \to C\) (since \(Z_1, Z_2 \in \mathcal{H}\) are numerically proportional to \(D_+\) with \(D_+^2 = 0\), whence \(Z_1 \cdot Z_2 = 0\)).
  \end{itemize}

  Thus in either subcase, replacing \((X, C, f)\) by \((X_1, \Sigma, f_1)\) if necessary and then replacing \(f\) by \(f^2\) (Lemma 2.1(2)) so that \(f\) fixes \(Z_1\) and \(Z_2\) individually, we have two disjoint sections \(Z_1, Z_2\) of \(X = \mathbb{P}(\mathcal{E}) \to C\) satisfying \(Z_1^2 = Z_2^2 = 0\), \(f(Z_i) = Z_i\), and \(f^{-1}(Z_i) = Z_i\) (\(i = 1, 2\)). Because \(\operatorname{Supp}(f^* Z_i) = Z_i\) and \((f^* Z_i) \cdot F = d_\eta = d_\eta (Z_i \cdot F)\), we obtain the exact divisor identities \(f^* Z_1 = d_\eta Z_1\) and \(f^* Z_2 = d_\eta Z_2\). Under the quotient convention \(\mathbb{P}(\mathcal{E}) = \operatorname{Proj}(\operatorname{Sym}^\bullet \mathcal{E})\), a section \(Z_1\) corresponds to an exact sequence \(0 \to \mathcal{A} \to \mathcal{E} \to \mathcal{B} \to 0\) with normal bundle \(\mathcal{N}_{Z_1 / X} \cong \mathcal{A}^\vee \otimes \mathcal{B}\); because \(Z_2\) is a disjoint section, the sequence splits as \(\mathcal{E} \cong \mathcal{A} \oplus \mathcal{B}\). Replacing \(\mathcal{E}\) by \(\mathcal{E} \otimes \mathcal{A}^{-1}\) (which leaves \(\mathbb{P}(\mathcal{E})\) unchanged) and setting \(\mathcal{L} := \mathcal{N}_{Z_1 / X} \in \operatorname{Pic}^0(C)\) (since \(\deg \mathcal{L} = Z_1^2 = 0\)), we obtain \(\mathcal{E} \cong \mathcal{O}_C \oplus \mathcal{L}\). Pulling back \(f^* Z_1 = d_\eta Z_1\) to \(Z_1 \cong C\) gives
  \[f_C^* \mathcal{L} \cong \mathcal{L}^{\otimes d_\eta} \qquad \text{in } \operatorname{Pic}^0(C).\]
  Because every eigenvalue of \(f_C^*\) on \(\operatorname{Jac}(C)\) has absolute value \(\sqrt{d_C}\) (by Rosati positivity on \(\operatorname{Jac}(C)\)) and \(d_\eta > d_C \ge \sqrt{d_C}\), the endomorphism \(f_C^* - [d_\eta]\) of \(\operatorname{Jac}(C)\) has finite kernel; hence \(\mathcal{L}\) is torsion in \(\operatorname{Pic}^0(C)\), of some finite order \(m = p^b m'\) (\(b \ge 0\), \(p \nmid m'\)). The prime-to-\(p\) part \(\mathcal{L}_1 := \mathcal{L}^{\otimes p^b} \in \operatorname{Pic}^0(C)[m']\) satisfies \(f_C^* \mathcal{L}_1 \cong \mathcal{L}_1^{\otimes d_\eta} \in \langle \mathcal{L}_1 \rangle\), so \(f_C\) lifts to the finite \'etale cyclic cover \(\tau_1 : C_1 \to C\) of degree \(m'\) trivializing \(\mathcal{L}_1\). Pulling back \((X, f)\) along \(\tau_1\) and then along the \(b\)-th relative Frobenius base change \(C_2 := C_1^{(1/p^b)} \to C_1\) (which kills the \(p^b\)-torsion bundle \(\tau_1^* \mathcal{L}\) and lifts \(f\), preserving \(\lambda_1\), \(\alpha_f\), and Zariski density by Lemma 2.1(3)) trivializes \(\mathcal{L}\) completely, yielding \(X_2 := X \times_C C_2 \cong \mathbb{P}(\mathcal{O}_{C_2} \oplus \mathcal{O}_{C_2}) \cong \mathbb{P}^1 \times C_2\). By the rigidity lemma applied to \(\mathrm{pr}_1 : \mathbb{P}^1 \times C_2 \to \mathbb{P}^1\) (whose fibers are proportional to \(D_+\)), the lifted endomorphism \(f_2\) is a split product \((f_{\mathbb{P}^1}, f_{C_2})\) with \(\deg(f_{\mathbb{P}^1}) = d_\eta = \lambda_1(f) > d_C\), so Lemma 2.1(3)--(4) gives \(\alpha_f(P) = d_\eta = \lambda_1(f)\).
\item
  \emph{Case 3 (\(N_{\mathrm{geom}} = 1\)):} Here \(\mathcal{H} = \{ \Sigma \}\) consists of a single irreducible horizontal curve meeting a general fiber in \(1\) geometric point (hence purely inseparable over \(C\)). After a relative Frobenius base change \(C' = C^{(1/p^a)} \to C\) (lifting \(f\) and preserving \(\lambda_1\), \(\alpha_f\), and Zariski density by Lemma 2.1(3)), the reduced preimage of \(\Sigma\) is a single section \(C_0\) of \(X = \mathbb{P}(\mathcal{E}) \to C\) with \(C_0^2 = 0\), \(f(C_0) = C_0\), \(f^{-1}(C_0) = C_0\), and hence \(f^* C_0 = d_\eta C_0\). Writing the exact sequence of \(C_0\) as \(0 \to \mathcal{A} \to \mathcal{E} \to \mathcal{B} \to 0\) (with \(\mathcal{N}_{C_0 / X} \cong \mathcal{A}^\vee \otimes \mathcal{B}\)) and normalizing \(\mathcal{E}\) by tensoring with \(\mathcal{A}^{-1}\), we obtain an exact sequence \(0 \to \mathcal{O}_C \to \mathcal{E} \to \mathcal{L} \to 0\) with \(\mathcal{L} := \mathcal{N}_{C_0 / X} \in \operatorname{Pic}^0(C)\) satisfying \(f_C^* \mathcal{L} \cong \mathcal{L}^{\otimes d_\eta}\). Exactly as in Case 2, \(\mathcal{L}\) is torsion in \(\operatorname{Pic}^0(C)\), and pulling back \((X, f)\) along the finite \'etale cyclic cover killing its prime-to-\(p\) part followed by a relative Frobenius base change killing its \(p\)-power part reduces us to the case \(\mathcal{L} \cong \mathcal{O}_C\).

  Thus \(0 \to \mathcal{O}_C \to \mathcal{E} \to \mathcal{O}_C \to 0\), so \(X \setminus C_0 \to C\) is a \(\mathbb{G}_a\)-torsor over \(C\) represented by a cohomology class \(\xi = \{ g_{ij} \} \in H^1(C, \mathcal{O}_C)\) with transition law \(x_i = x_j + g_{ij}\) on an affine open cover \(\{U_i\}\) of \(C\). Because \(H^1(C, \mathcal{O}_C)\) is a finite-dimensional \(\overline{K}\)-vector space (of dimension \(g(C)\)) and the Frobenius pullback \(F^*\) acts on \(H^1(C, \mathcal{O}_C)\), the \(g(C) + 1\) classes \(\xi, F^*(\xi), (F^*)^2(\xi), \dots, (F^*)^{g(C)}(\xi) \in H^1(C, \mathcal{O}_C)\) are linearly dependent over \(\overline{K}\). Hence there exists a nonzero additive polynomial \(\Psi(x) = \sum_{k=0}^s b_k x^{p^k} \in \overline{K}[x]\) (\(b_s \in \overline{K}^\times\), \(0 \le s \le g(C)\)) such that \(\Psi(\xi) = \sum_{k=0}^s b_k (F^*)^k(\xi) = 0\) in \(H^1(C, \mathcal{O}_C)\).

  Therefore the cocycle \(\{ \Psi(g_{ij}) \}\) is a coboundary: there exist regular functions \(h_i \in \mathcal{O}_C(U_i)\) with \(\Psi(g_{ij}) = h_j - h_i\) on \(U_i \cap U_j\). Consequently, the local functions \(u_i := \Psi(x_i) + h_i\) agree on overlaps (\(u_i - u_j = \Psi(x_i - x_j) + h_i - h_j = \Psi(g_{ij}) + h_i - h_j = 0\)) and glue to a global regular function \(u \in H^0(X \setminus C_0, \mathcal{O}_X)\). In the local coordinate \(w_i := x_i^{-1}\) near \(C_0 = \{ w_i = 0 \}\), we have \(u = b_s w_i^{-p^s} (1 + O(w_i))\) with \(b_s \in \overline{K}^\times\) constant, so \(u\) extends with no indeterminacy along \(C_0\) to a regular morphism \(\psi : X \to \mathbb{P}^1\) satisfying \(\psi^*(\infty) = p^s C_0 \equiv p^s D_+\). Taking the Stein factorization \(X \xrightarrow{\psi'} C'' \to \mathbb{P}^1\) (where \(C'' \cong \mathbb{P}^1\) by L\"uroth's theorem because \(C''\) is dominated by the \(\mathbb{P}^1\)-fibers of \(\pi : X \to C\)), every fiber of \(\psi'\) is numerically proportional to \(D_+\). Since \(f^* D_+ \equiv d_\eta D_+\), for every fiber \(Z\) of \(\psi'\) we have \(D_+ \cdot f_* Z = (f^* D_+) \cdot Z = d_\eta (D_+ \cdot Z) = 0\), so \(\psi'(f(Z))\) is a point. By the rigidity lemma, \(f\) descends to a morphism \(f_{\mathbb{P}^1} : \mathbb{P}^1 \to \mathbb{P}^1\) of degree \(d_\eta = \lambda_1(f) > 1\). Lemma 2.1(3)--(4) concludes \(\underline{\alpha}_f(P) \ge \alpha_{f_{\mathbb{P}^1}}(\psi'(P)) = d_\eta = \lambda_1(f)\), hence \(\alpha_f(P) = \lambda_1(f)\). \qedhere
\end{itemize}
\end{proof}

\subsection{Rational Surfaces: Negative-Curve Polarization Rigidity and Proofs of Theorems 1.2 and 1.3}

We now establish negative-curve finiteness and polarization rigidity for Frobenius-factorizable endomorphisms of rational surfaces with \(\deg(g) > 1\) (adapting \cite[Lemma 3.1 and Proposition 3.3]{Nakayama2010} to Frobenius-factorizable maps), completing the proof of Theorem 1.2 for \emph{all} smooth projective surfaces, and then prove Theorem 1.3.

\begin{stmt}{Proposition 6.3}[{KSC for Frobenius-Factorizable Endomorphisms of Arbitrary Rational Surfaces}]
\textit{Let \(X\) be any smooth projective rational surface over \(\overline{K}\), and let \(f = g \circ F^e : X \to X\) be a Frobenius-factorizable surjective endomorphism (with \(g : X^{(p^e)} \to X\) finite separable). Then \(\alpha_f(P) = \lambda_1(f)\) for every \(P \in X(\overline{K})\) with Zariski-dense forward orbit \(\mathcal{O}_f(P)\).}
\end{stmt}

\begin{proof}[Proof]
If \(\lambda_1(f) = 1\), apply Lemma 2.1(1). If \(\deg(g) = 1\), Theorem 4.1 gives the result. If \(\rho(X) \le 2\), then \(X \cong \mathbb{P}^2\) or a Hirzebruch surface \(\mathbb{F}_n\) (\(n \ge 0\)), which is proved unconditionally in Theorem 1.3(1) below (using only Theorem 2.5(1) and Lemma 2.1(2)--(4), independently of Proposition 6.3).

Assume henceforth that \(\rho(X) \ge 3\) and \(m := \deg(g) > 1\), and put \(q := p^e\) (so \(\deg(f) = q^2 m\)). Let \(\mathcal{N}(X) := \{ C \subset X : C \text{ irreducible curve with } C^2 < 0 \}\).

First, let \(C \in \mathcal{N}(X)\) and set \(C' := f(C)\), writing \(f_* C = \delta C'\) (\(\delta \ge 1\)). Because \(f_*\) scales intersection numbers by \(\deg(f)\), \(\delta^2 (C')^2 = (f_* C)^2 = (\deg f) C^2 < 0\), so \(C' \in \mathcal{N}(X)\). If \(B \subset f^{-1}(C')\) is any irreducible component, then \(f_* B = \delta_B C' = (\delta_B / \delta) f_* C\); since \(f_* : \operatorname{NS}(X)_{\mathbb{R}} \to \operatorname{NS}(X)_{\mathbb{R}}\) is an isomorphism (Lemma 2.2), we have \([B] = (\delta_B / \delta)[C]\) in \(\operatorname{NS}(X)_{\mathbb{R}}\). If \(B \neq C\), then \(0 \le B \cdot C = (\delta_B / \delta) C^2 < 0\), a contradiction. Therefore \(f^{-1}(C') = C\) set-theoretically, so the map \(C \mapsto f(C)\) is injective on \(\mathcal{N}(X)\).

Next, because \((F^e)^{-1}(C^{(q)}) = C\) and \(f^{-1}(C') = C\), we have \(g^{-1}(C') = C^{(q)}\) set-theoretically, so \(g^* C' = a_C C^{(q)}\) for an integer \(a_C \ge 1\). On the smooth surface \(X\), \((F^e)^*(C^{(q)}) = q C\) (locally \(h^{(q)} \circ F^e = h^q\) for a local defining equation \(h\) of \(C\)), whence \(f^* C' = q a_C C\). Let \(S := \{ C \in \mathcal{N}(X) : C^{(q)} \subset \operatorname{Supp}(R_g) \}\), which is a finite subset of \(\mathcal{N}(X)\). Whenever \(C \in \mathcal{N}(X) \setminus S\), \(g\) is unramified at the generic point of \(C^{(q)}\), so \(a_C = 1\) and \(f^* C' = q C\); taking self-intersections gives
\[q^2 m (C')^2 = (\deg f)(C')^2 = (f^* C')^2 = q^2 C^2 \implies \bigl|(C')^2\bigr| = \frac{|C^2|}{m} < |C^2| \qquad (\text{since } m \ge 2).\]
Because \(|C^2| \in \mathbb{Z}_{\ge 1}\) cannot decrease strictly forever, the forward orbit \(\{ f^n(C) : n \ge 0 \}\) of every \(C \in \mathcal{N}(X)\) meets the finite set \(S\) infinitely often and is therefore eventually periodic. Since \(C \mapsto f(C)\) is injective on \(\mathcal{N}(X)\), every eventually periodic orbit is purely periodic, so every \(C \in \mathcal{N}(X)\) lies in the periodic cycle of some element of \(S\). Hence \(\mathcal{N}(X)\) is \emph{finite} and permuted bijectively by \(f\).

We next verify that \(\mathcal{N}(X)\) spans \(\operatorname{NS}(X)_{\mathbb{R}}\) whenever \(X\) is a smooth rational surface with \(\rho(X) \ge 3\). Contract \((-1)\)-curves successively to obtain a birational morphism \(\mu : X \to X_0\) onto a minimal rational surface \(X_0 \in \{ \mathbb{P}^2, \mathbb{F}_0, \mathbb{F}_n \}\) (\(n \ge 2\)). The irreducible components \(E_1, \dots, E_r\) of \(\operatorname{Exc}(\mu)\) (\(r = \rho(X) - \rho(X_0) \ge 1\)) all lie in \(\mathcal{N}(X)\) and span \(\ker(\mu_*)\):

\begin{itemize}
\tightlist
\item
  If \(X_0 = \mathbb{P}^2\), then \(r = \rho(X) - 1 \ge 2\). If \(\mu\) blows up at least two distinct points \(p_1 \neq p_2 \in \mathbb{P}^2\), let \(L \subset \mathbb{P}^2\) be the line through \(p_1\) and \(p_2\); otherwise all blowups lie over a single point \(p_1 \in \mathbb{P}^2\), and letting \(p_2\) be the infinitely near center of the second blowup on the first exceptional curve, let \(L \subset \mathbb{P}^2\) be the unique line through \(p_1\) in the tangent direction \(p_2\). In both cases, the strict transform \(\widetilde{L} \subset X\) satisfies \(\widetilde{L}^2 \le 1 - 1 - 1 = -1 < 0\) (so \(\widetilde{L} \in \mathcal{N}(X)\)) and \(\mu_* \widetilde{L} = H\) generates \(\operatorname{NS}(\mathbb{P}^2)_{\mathbb{R}}\).
\item
  If \(X_0 = \mathbb{F}_n\) (\(n \ge 2\)), pick a blowup center \(p_1 \in \mathbb{F}_n\) of \(\mu\); the strict transform \(\widetilde{C}_0\) of the negative section \(C_0\) (\(\widetilde{C}_0^2 \le -n \le -2\)) and the strict transform \(\widetilde{F}_1\) of the ruling fiber \(F_1\) through \(p_1\) (\(\widetilde{F}_1^2 \le -1\)) both lie in \(\mathcal{N}(X)\) and their pushforwards span \(\operatorname{NS}(\mathbb{F}_n)_{\mathbb{R}}\).
\item
  If \(X_0 = \mathbb{F}_0 = \mathbb{P}^1 \times \mathbb{P}^1\), pick a blowup center \(p_1 \in \mathbb{F}_0\) of \(\mu\); the strict transforms \(\widetilde{F}_1, \widetilde{F}_2\) of the two ruling fibers through \(p_1\) both have self-intersection \(\le -1\) (hence lie in \(\mathcal{N}(X)\)) and their pushforwards span \(\operatorname{NS}(\mathbb{F}_0)_{\mathbb{R}}\).
\end{itemize}

Thus \(\mathcal{N}(X)\) spans \(\operatorname{NS}(X)_{\mathbb{R}}\) in every case. Choosing \(k \ge 1\) so that \(f^k(C) = C\) for every \(C \in \mathcal{N}(X)\), we have \((f^k)^* C = \alpha_C C\) (\(\alpha_C \ge 1\)) for each \(C \in \mathcal{N}(X)\), and \(\alpha_C^2 C^2 = ((f^k)^* C)^2 = (\deg f)^k C^2\) forces \(\alpha_C = (\deg f)^{k/2}\). Therefore \((f^k)^* = (\deg f)^{k/2} \mathrm{id}_{\operatorname{NS}(X)_{\mathbb{R}}}\), so \(T = (\deg f)^{-1/2} f^*\) has finite order dividing \(k\) and is \emph{elliptic}. Theorem 2.5(1) then yields \(\alpha_f(P) = \lambda_1(f) = \sqrt{\deg f}\).
\end{proof}

\begin{proof}[Proof of Theorem 1.2]
Combine Proposition 5.2 (\(\kappa(X) \in \{2, 0\}\)), Proposition 5.3 (\(\kappa(X) = 1\)), Proposition 6.2 (\(\kappa(X) = -\infty\), \(q(X) \ge 1\)), and Proposition 6.3 (\(\kappa(X) = -\infty\), \(q(X) = 0\)).
\end{proof}

\begin{proof}[Proof of Theorem 1.3]
Let \(X\) be a smooth projective surface over \(\overline{K}\) and \(f : X \to X\) any surjective endomorphism with \(\lambda_1(f) > 1\) (if \(\lambda_1(f) = 1\), apply Lemma 2.1(1)).

(1) If \(X \cong \mathbb{P}^2\), then \(\rho(X) = 1\), so \(T\) is elliptic and Theorem 2.5(1) applies. If \(X \cong \mathbb{F}_0 = \mathbb{P}^1 \times \mathbb{P}^1\), then \(f^2\) is a split product of endomorphisms of \(\mathbb{P}^1\), so Lemma 2.1(2) and (4) apply. If \(X \cong \mathbb{F}_n\) (\(n \ge 1\)), then \(\operatorname{Nef}(\mathbb{F}_n)_{\mathbb{R}} = \mathbb{R}_{\ge 0} F + \mathbb{R}_{\ge 0}(C_0 + n F)\) has unique isotropic boundary ray \(\mathbb{R}_{\ge 0} F\), so \(f^* F \equiv d_{\mathbb{P}^1} F\) and \(f\) preserves the ruling \(\pi : \mathbb{F}_n \to \mathbb{P}^1\) (covering \(f_{\mathbb{P}^1} : \mathbb{P}^1 \to \mathbb{P}^1\) of degree \(d_{\mathbb{P}^1}\)); moreover, \(\mathbb{F}_n\) has a unique irreducible curve \(C_0\) of negative self-intersection (\(C_0^2 = -n < 0\), a section of \(\pi\)), so \((f_* C_0)^2 = (\deg f)(-n) < 0\) forces \(f(C_0) = C_0\) and \(f_* C_0 = d_{\mathbb{P}^1} C_0\) (as \(f|_{C_0} \cong f_{\mathbb{P}^1}\) has degree \(d_{\mathbb{P}^1}\)); taking self-intersections gives \(d_{\mathbb{P}^1}^2 (-n) = (\deg f)(-n) = d_{\mathbb{P}^1} d_\eta (-n)\), whence \(d_\eta = d_{\mathbb{P}^1} = \sqrt{\deg f} = \lambda_1(f)\), and Lemma 2.1(3)--(4) applied to \(\mathbb{F}_n \to \mathbb{P}^1\) gives \(\alpha_f(P) = \lambda_1(f)\).

(2)--(3) Proved in Theorem 4.1 and Theorem 2.5.

(4) Suppose \(X\) is rational and \(D_+ \in \operatorname{Nef}(X)_{\mathbb{R}}\) is a nonzero nef \(\lambda_1(f)\)-eigendivisor with \(K_X \cdot D_+ < 0\). By (3), we may assume \(T\) is parabolic or hyperbolic with \(\lambda_1(f) \ge \lambda_2'(f) \ge 1\), so \(D_+^2 = 0\).

We first prove by induction on \(\rho(X)\) that \emph{any} nonzero nef isotropic class \(D \in \operatorname{Nef}(X)_{\mathbb{R}}\) (\(D^2 = 0\)) with \(K_X \cdot D < 0\) on a smooth projective rational surface \(X\) spans a rational ray (\(D \in \mathbb{R}_{>0} \operatorname{NS}(X)_{\mathbb{Q}}\)). When \(\rho(X) \le 2\), \(X\) is \(\mathbb{P}^2\) (which has no nonzero isotropic class) or \(\mathbb{F}_n\) (whose two nef boundary rays are rational). For \(\rho(X) \ge 3\), fix an ample divisor \(H\) and choose \(\varepsilon > 0\) small enough that \((K_X + \varepsilon H) \cdot D < 0\). By Mori's Cone Theorem for smooth projective surfaces in arbitrary characteristic \cite[Theorems 1.5 and 2.1]{Mori1982}, there are finitely many extremal rays \(R_1, \dots, R_t\) of \(\overline{\operatorname{NE}}(X)\) with \((K_X + \varepsilon H) \cdot R_j < 0\), each spanned by a smooth rational curve \(C_j\) with \(C_j^2 \in \{-1, 0, 1\}\), and \(D = \sum_{j=1}^t a_j R_j + M\) with \(a_j \ge 0\) and \(M \in \overline{\operatorname{NE}}(X)_{(K_X + \varepsilon H) \ge 0}\). Since \((K_X + \varepsilon H) \cdot D < 0\), some \(a_{j_0} > 0\); dotting with \(D\) (using \(D^2 = 0\) and nefness of \(D\)) forces \(D \cdot C_{j_0} = 0\). By the Hodge Index Theorem, \(C_{j_0}^2 \le 0\). If \(C_{j_0}^2 = 0\), the Hodge Index Theorem forces \(D \in \mathbb{R}_{>0} C_{j_0}\), so \(D\) is rational. If \(C_{j_0}^2 = -1\), let \(\nu : X \to X_1\) be the (non-equivariant) contraction of the \((-1)\)-curve \(C_{j_0}\). Since \(D \cdot C_{j_0} = 0\), we have \(D = \nu^* D_1\) for a unique nonzero nef isotropic class \(D_1 \in \operatorname{Nef}(X_1)_{\mathbb{R}}\) satisfying \(K_{X_1} \cdot D_1 = (\nu^* K_{X_1}) \cdot (\nu^* D_1) = (K_X - C_{j_0}) \cdot D = K_X \cdot D < 0\). By induction on \(\rho(X_1) = \rho(X) - 1\), \(D_1\) is rational, and therefore \(D = \nu^* D_1\) is rational.

Applying this to \(D_+\) and rescaling, we may assume \(D_+\) is a nonzero integral nef Cartier divisor on \(X\) with \(D_+^2 = 0\) and \(K_X \cdot D_+ < 0\). Because \(X\) is rational (\(\chi(\mathcal{O}_X) = 1\)) and \(h^2(X, m D_+) = h^0(X, K_X - m D_+) = 0\) for \(m \gg 1\), Riemann--Roch gives
\[h^0(X, m D_+) \ge 1 + \frac{m D_+ \cdot (m D_+ - K_X)}{2} = 1 + \frac{m}{2}(-K_X \cdot D_+) \longrightarrow \infty \qquad (m \to \infty).\]
Fix \(m \gg 1\) with \(h^0(X, m D_+) \ge 2\), and write \(|m D_+| = |M_m| + F_m\) where \(|M_m|\) has no fixed components and \(F_m \ge 0\) is effective. Because \(D_+\) is nef with \(D_+^2 = 0\), we have \(0 = D_+ \cdot (M_m + F_m)\), forcing \(D_+ \cdot M_m = 0\). Since \(M_m\) is moving, \(M_m^2 \ge 0\), so the Hodge Index Theorem forces \(M_m^2 = 0\) and \(M_m \in \mathbb{R}_{>0} D_+\). Two general members of \(|M_m|\) therefore have zero intersection and span a basepoint-free pencil, defining a morphism \(X \to \mathbb{P}^1\); taking its Stein factorization \(X \xrightarrow{\pi_+} C' \to \mathbb{P}^1\) (where \(C' \cong \mathbb{P}^1\) since \(q(X) = 0\), or equivalently because \(C'\) is dominated by a general rational curve in the rational surface \(X\)) yields a fibration \(\pi_+ : X \to \mathbb{P}^1\) with connected fibers, every fiber of which is numerically proportional to \(D_+\). Since \(f^* D_+ \equiv \lambda_1(f) D_+\), for every fiber \(Z\) of \(\pi_+\) we have \(D_+ \cdot f_* Z = (f^* D_+) \cdot Z = \lambda_1(f)(D_+ \cdot Z) = 0\), so by the rigidity lemma \(f\) descends to a morphism \(f_{\mathbb{P}^1} : \mathbb{P}^1 \to \mathbb{P}^1\) of degree \(\lambda_1(f) > 1\). Lemma 2.1(3)--(4) then yields \(\alpha_f(P) = \lambda_1(f)\).
\end{proof}

\emph{Remark.} The results above cover every Frobenius-factorizable surjective endomorphism of a smooth projective surface over a global function field. Any case outside Theorems 1.1--1.3 must have residual generic differential rank one (after extracting the maximal relative Frobenius factor) and must have \(T = (\deg f)^{-1/2} f^*\) parabolic or hyperbolic with \(\lambda_2'(f) \ge 1\), subject to the additional surface-type restrictions of Theorems 1.2 and 1.3 (excluding abelian surfaces, surfaces with hyperelliptic or quasi-hyperelliptic minimal model, \(\mathbb{P}^2\), all Hirzebruch surfaces \(\mathbb{F}_n\), rational surfaces with \(K_X \cdot D_+ < 0\), and irrational ruled surfaces whose generic fiber map is not purely inseparable or has \(d_\eta \le d_C\)). These conditions are necessary only; further cases are covered whenever an equivariant projection (possibly after the reductions of Lemma 2.1) realizes \(\lambda_1(f)\) on a curve (as in Lemma 2.1(4) or Iitaka-base projection when \(d_C \ge d_\eta\)).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}